\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.82in,top=0.80in,bottom=0.75in,headheight=14pt,headsep=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{libertine}
\usepackage[libertine,altnu]{newtxmath}
\usepackage{microtype,needspace,enumitem,xcolor,tikz,etoolbox}
\usepackage[round,authoryear,sort]{natbib}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\definecolor{link}{RGB}{27,65,112}

\hypersetup{
  colorlinks=true,
  allcolors=link,
  pdfauthor={Mengfan Ma and Bo Peng},
  pdftitle={Tight Approximation Ratio of Anonymous Reserves}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\crefname{equation}{eq.}{eqs.}
\Crefname{equation}{Eq.}{Eqs.}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\AtBeginEnvironment{lemma}{\crefalias{theorem}{lemma}}
\AtBeginEnvironment{proposition}{\crefalias{theorem}{proposition}}
\AtBeginEnvironment{corollary}{\crefalias{theorem}{corollary}}
\AtBeginEnvironment{example}{\crefalias{theorem}{example}}

\numberwithin{equation}{section}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {1.55ex plus .35ex minus .2ex}{-.65em}{\normalfont\normalsize\bfseries}}
\makeatother

\newcommand{\expectation}{\mathbb{E}}
\newcommand{\probability}{\mathbb{P}}
\newcommand{\indicator}{\mathbf{1}}
\newcommand{\eulernum}{\mathrm{e}}
\newcommand{\supportop}{\operatorname{supp}}
\newcommand{\bigO}{O}
\newcommand{\littleo}{o}
\newcommand{\namefont}{\mathsf}
\newcommand{\marketfamily}{\mathcal{F}}
\newcommand{\aprev}{\namefont{AP}}
\newcommand{\arrev}{\namefont{AR}}
\newcommand{\eprrev}{\namefont{EPR}}
\newcommand{\spprev}{\namefont{SPP}}
\newcommand{\optrev}{\namefont{OPT}}
\newcommand{\tridist}{\namefont{TRI}}
\newcommand{\tightratio}{\Gamma}

\newcommand{\numbidders}{n}
\newcommand{\bidderidx}{i}
\newcommand{\otheridx}{j}
\newcommand{\price}{p}
\newcommand{\intprice}{t}
\newcommand{\auxprice}{x}
\newcommand{\highestbid}{V_{(1)}}
\newcommand{\secondbid}{V_{(2)}}
\newcommand{\bidrv}{V}
\newcommand{\quantile}{q}
\newcommand{\altquantile}{s}
\newcommand{\invdemand}{b}
\newcommand{\revcurve}{r}
\newcommand{\unifquantile}{Q}
\newcommand{\virtval}{\phi}
\newcommand{\outsideopt}{w}
\newcommand{\payofffunc}{\Pi}
\newcommand{\capval}{v}
\newcommand{\hitprob}{q}
\newcommand{\odds}{a}
\newcommand{\caplevel}{c}
\newcommand{\capfactor}{\alpha}
\newcommand{\survfunc}{S_1}
\newcommand{\survtwo}{S_2}
\newcommand{\survcount}{S}
\newcommand{\highbidcount}{k}

\newcommand{\certainbid}{d}
\newcommand{\rejectfunc}{F}
\newcommand{\truncdepth}{m}
\newcommand{\hitprobvec}{\boldsymbol{q}}
\newcommand{\missprod}{P}
\newcommand{\gridsize}{N}
\newcommand{\gridopt}{\Gamma}
\newcommand{\tailmean}{y}

\newcommand{\secondodds}{b}
\newcommand{\monrev}{R}
\newcommand{\cappedmean}{\nu}
\newcommand{\spillodds}{a'}
\newcommand{\newordmean}{\nu'}
\newcommand{\maxordbid}{M}
\newcommand{\indivsurv}{s}
\newcommand{\poissonmeas}{\Lambda}

\newcommand{\totalodds}{A}
\newcommand{\expcount}{\lambda}
\newcommand{\remmean}{\mu}
\newcommand{\topcap}{B}
\newcommand{\rivalmax}{W}
\newcommand{\normreject}{\widetilde{F}}
\newcommand{\compexcess}{I}
\newcommand{\fixedsub}{\mathrm{f}}
\newcommand{\excessfunc}{C}
\newcommand{\normexcess}{\Delta}
\newcommand{\slackfunc}{\sigma_{\mathrm{f}}}
\newcommand{\topcontrib}{u}
\newcommand{\paircontrib}{u_{12}}
\newcommand{\fullzero}{\rho_0}
\newcommand{\fullone}{\rho_1}
\newcommand{\reserveslack}{\sigma}
\newcommand{\scalecoeff}{K}
\newcommand{\scalefactor}{s}
\newcommand{\testres}{r}
\newcommand{\scaleder}{D}
\newcommand{\clipint}{\ell(c)}
\newcommand{\rightslope}{\beta}
\newcommand{\slopekernel}{\psi}
\newcommand{\dispstep}{\varepsilon}
\newcommand{\clipratio}{\gamma}

\newcommand{\nextmean}{y}
\newcommand{\scaledexcess}{\delta}
\newcommand{\upperthresh}{\overline{\delta}}
\newcommand{\lowerthresh}{\underline{\delta}}
\newcommand{\excessbound}{\overline{\Delta}}
\newcommand{\invcap}{\xi}

\newcommand{\servefrac}{s}

\newcommand{\priceratio}{s}
\newcommand{\rejectprob}{F}
\newcommand{\virtprob}{\theta}
\newcommand{\sumexcess}{x}
\newcommand{\weightpoly}{f}
\newcommand{\logenv}{\ell_*}
\newcommand{\oddsratio}{z}
\newcommand{\scaledcomp}{\widetilde{I}}
\newcommand{\logmargin}{\ell}
\newcommand{\monheight}{r}
\newcommand{\lowerrevparam}{\alpha}
\newcommand{\domsurv}{w}
\newcommand{\dualweight}{\omega}
\newcommand{\pairsalerate}{\dot{S}_1}
\newcommand{\paircomprate}{\dot{S}_2}
\newcommand{\initodds}{\underline{b}}
\newcommand{\denomfactor}{d(x)}
\newcommand{\normpricevar}{y}
\newcommand{\rivaltop}{\alpha}
\newcommand{\rivalsec}{\beta}

\newcommand{\poissloss}{\eta_{\caplevel}}
\newcommand{\singprob}{\pi}
\newcommand{\smalltol}{\varepsilon}
\newcommand{\poisslabel}{\mathrm{P}}

\newcommand{\rightquantile}{\alpha}
\newcommand{\delquantile}{z}
\newcommand{\joinprice}{\capval_{\rightquantile}}
\newcommand{\outsiderej}{F_{-\bidderidx}}
\newcommand{\splitprice}{s}
\newcommand{\invcapgap}{\eta}
\newcommand{\delweight}{\omega}
\newcommand{\relmeanloss}{\eta_i}
\newcommand{\delsaving}{J}
\newcommand{\missprob}{\bar{q}}
\newcommand{\invreject}{U}

\newcommand{\ratioeA}{\rho}
\newcommand{\inve}{w}
\newcommand{\scaledgap}{x}
\newcommand{\invupper}{H}
\newcommand{\fixedsurv}{s}
\newcommand{\scaleddrop}{z}
\newcommand{\oddsgrowth}{r_A}
\newcommand{\lossint}{L}
\newcommand{\countgrowth}{\underline{r}_{\lambda}}

\newcommand{\allowlower}{\underline{u}}
\newcommand{\allowupper}{\overline{u}}

\newcommand{\deq}{\mathrel{\vcentcolon=}}
\newcommand{\diff}{\mathop{}\!\mathrm{d}}

\newcommand{\coderepo}{\url{https://github.com/mengfan-ma/anonymous-reserves}}

\title{Tight Approximation Ratio of Anonymous Reserves}
\author{%
  \begin{tabular}{@{}c@{\hspace{6em}}c@{}}
    \Large Mengfan Ma & \Large Bo Peng \\[0.3em]
    Central China Normal University & Tel Aviv University \\[0.1em]
    \normalsize\href{mailto:mengfanma1@gmail.com}{mengfanma1@gmail.com} &
    \normalsize\href{mailto:ahqspbo@gmail.com}{ahqspbo@gmail.com}
  \end{tabular}%
}
\date{}

\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\thispagestyle{plain}
\makeatletter
\begin{center}
  {\LARGE\bfseries \@title\par}
  \bigskip
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}
\makeatother

\begin{abstract}
We study the sale of one item to independent, asymmetric bidders with regular
valuation distributions. It is well known that Myerson's optimal auction can
discriminate among bidders by setting personalized reserves and ranking bidders
by virtual value rather than by bid. A second-price auction with an anonymous
reserve, by contrast, treats all bidders alike. How much revenue can a seller
lose through this uniform treatment, compared with Myerson's auction, and what
does it take to recover the loss? First, we determine the exact share of the
optimal revenue that the best anonymous reserve guarantees. It is about
$46.2\%$, corresponding to a tight approximation ratio of about $2.164$ given by
an infinite series. This share is roughly eight percentage points above the one
that Jin, Lu, Qi, Tang, and Xiao (STOC~2019) proved for a single posted price. A
market with just six bidders nearly attains this bound. Second, in the very
markets we construct to approach the worst case, a second-price auction with
eager personalized reserves recovers the entire loss. Since it never earns more
than Myerson's auction, the same bound is tight even against this benchmark. Our
proof also confirms the conjecture of Jin, Lu, Tang, and Xiao (SICOMP~2020) that
bidders with triangular revenue curves suffice to approach the worst case.
\end{abstract}

\section{Introduction}
\label{sec:introduction}
How much revenue does a seller sacrifice by replacing Myerson's optimal auction
\citep{Myerson81} with a simple auction that treats all bidders identically? We
study this question for a single indivisible item and independent bidders with
regular valuation distributions: for each bidder, the revenue from a posted
price is a concave function of the probability of sale. We write $\optrev$ for
the optimal expected revenue. Two simple ways to sell the item are
\emph{anonymous pricing}, which posts a single take-it-or-leave-it price
$\price$ to all bidders, and the \emph{second-price auction with an anonymous
reserve}, which uses $\price$ as a common reserve price. Once $\price$ is fixed,
neither mechanism depends on which bidder has which distribution. We write
$\aprev$ and $\arrev$ for their respective expected revenues under the best
choice of $\price$.

Both mechanisms sell the item exactly when at least one bidder values it at
$\price$ or more. Under anonymous pricing, the buyer pays $\price$ and need
not have the highest valuation. The auction awards the item to the highest
bidder, who pays the larger of $\price$ and the second-highest bid. It
collects strictly more whenever at least two bids exceed $\price$. To
separate the two sources of revenue, write $\highestbid \ge \secondbid$ for the
highest and second-highest bids and
$\aprev(\price) \deq \price \cdot \probability(\highestbid \ge \price)$ for the
expected revenue from posting the price $\price$. The expected revenue
$\arrev(\price)$ of the second-price auction with anonymous reserve
$\price \ge 0$ decomposes as
\begin{align}
  \arrev(\price)
  = \aprev(\price) + \expectation\bigl[(\secondbid - \price)_+\bigr]
  = \aprev(\price)
    + \int_{\price}^{\infty} \probability(\secondbid \ge \intprice)
      \diff\intprice .
  \label{eq:ar}
\end{align}
The second term in \cref{eq:ar} is the expected payment above the reserve
due to competition between the two highest bids. The best posted-price
revenue $\aprev = \sup_{\price \ge 0} \aprev(\price)$ guarantees about
$38.17\%$ of the optimal revenue \citep{JLQTX19}. How much does competition
improve this guarantee?

Previous work placed the worst-case ratio of optimal revenue to the best
anonymous-reserve revenue between approximately $2.1596$ and $2.6202$
\citep{JLTX20,JLQTX19}. Equivalently, the guaranteed share of the optimal
revenue was known to lie between about $38.17\%$ and $46.30\%$.
\citet[full version, Section~1.1]{FJ25} highlight
the exact value of this ratio as an open question.

\subsection{Our contribution and techniques}
\label{subsec:contribution}

We determine this worst-case ratio, denoted by $\tightratio$, over finite
markets $\marketfamily$ of independent regular bidders. The worst-case ratio is
unchanged if we replace optimal revenue by the best revenue $\eprrev$ of a
second-price auction with \emph{eager personalized reserves}. This auction
first eliminates every bidder whose bid falls below her own reserve and then
runs a second-price auction among the survivors (\Cref{subsec:triangular}).
Bidders of a simple form suffice to approach the ratio. A \emph{triangular}
bidder has a revenue curve consisting of two line segments, and she bids her
highest possible valuation, her \emph{cap}, with positive probability.

\begin{theorem}
\label{thm:main}
For a single indivisible item and finite markets $\marketfamily$ of independent
regular bidders with positive finite anonymous-reserve revenue and finite
optimal revenue,
\begin{align*}
  \sup_{\marketfamily} \frac{\optrev(\marketfamily)}{\arrev(\marketfamily)}
  = \sup_{\marketfamily} \frac{\eprrev(\marketfamily)}{\arrev(\marketfamily)}
  = \tightratio,
  \qquad 2.1636 < \tightratio < 2.164 .
\end{align*}
Here $\optrev$
is the optimal revenue, $\arrev$ the best revenue with a common reserve, and
$\eprrev$ the best revenue with eager personalized reserves. Restricting all
bidders to bounded triangular distributions (\Cref{subsec:triangular}) leaves
both suprema unchanged. The exact value of $\tightratio$ is the maximum of an
infinite series,
\begin{align}
  \tightratio
  = \max_{\hitprob_1, \hitprob_2, \ldots \in [1/5, 1)}
    \biggl\{1 + \sum_{\bidderidx = 1}^{\infty}
      \hitprob_{\bidderidx} \cdot \capval_{\bidderidx} \cdot
      \prod_{\otheridx = 1}^{\bidderidx - 1} (1 - \hitprob_{\otheridx})\biggr\} .
  \label{eq:main-series}
\end{align}
The probabilities $\hitprob_1, \hitprob_2, \ldots$ determine the caps
$\capval_1 > \capval_2 > \cdots$ successively. Set $\capval_0 \deq \infty$ and
$\odds_0 \deq 1$. For $\otheridx = 0, 1, 2, \ldots$, the cap
$\capval_{\otheridx + 1}$ is the unique root
$\capval \in (0, \capval_{\otheridx})$ of
\begin{align*}
  \int_{\capval}^{\capval_{\otheridx}}
    \rejectfunc_{\le\otheridx}(\price) \cdot
    \sum_{\bidderidx=0}^{\otheridx}
      \frac{\odds_{\bidderidx}^2}{\price \cdot (\price+\odds_{\bidderidx})}\diff\price
  = \hitprob_{\otheridx + 1} \cdot \capval \cdot \rejectfunc_{\le\otheridx}(\capval),
  \qquad
  \rejectfunc_{\le\otheridx}(\price)
  \deq \prod_{\bidderidx=0}^{\otheridx} \frac{\price}{\price+\odds_{\bidderidx}},
\end{align*}
and $\odds_{\otheridx + 1} \deq \capval_{\otheridx + 1} \cdot
\hitprob_{\otheridx + 1} / (1 - \hitprob_{\otheridx + 1})$.
\end{theorem}

\paragraph{Where the loss comes from.}
Two bidders already give the ratio $2$. One bids exactly one. The other is
unbounded, and a posted price earns almost one from her only when the price is
very high and a sale is very unlikely. The optimal auction first offers her such
a price and otherwise sells to the other bidder at price one, so it collects
nearly one from each. Every common reserve earns at most one: above one,
only the unbounded bidder can buy, and up to one, the winner never pays more
than one. The markets that approach $\tightratio$ add triangular bidders between
these two extremes.

\paragraph{Reading the series.}
The series in \cref{eq:main-series} is the optimal revenue of such a market with
infinitely many triangular bidders, scaled so that the best common reserve earns
one. The term $1$ comes from the unbounded bidder. Bidder $\bidderidx$ bids her
cap $\capval_{\bidderidx}$ with probability $\hitprob_{\bidderidx}$. If she does
and all bidders with higher caps miss theirs, the optimal auction collects
$\capval_{\bidderidx}$ from her. The equation for $\capval_{\otheridx + 1}$ says
that the common reserves $\capval_{\otheridx}$ and $\capval_{\otheridx + 1}$ earn
the same revenue. For example, it gives $\capval_1 = 1 / \sqrt{\hitprob_1}$. The
maximizing probabilities describe a limiting market that attains the worst case
(\Cref{thm:extremal}), and markets with finitely many bidders approach it
(\Cref{thm:formula}).

\paragraph{The value of competition.}
Competition between the two highest bids raises the worst-case share of
optimal revenue from about $38.17\%$ under anonymous pricing to exactly
$1 / \tightratio$ under the best anonymous reserve. This tight bound, given by an
infinite series, lies between $46.21\%$ and $46.22\%$, and a market of six
bounded triangular bidders nearly attains it (\Cref{ex:six}). Compared with
earlier work, the upper bound on the ratio drops from $2.6202$ to below $2.164$,
while the lower bound of \citet{JLTX20} was already within $0.005$ of
$\tightratio$.

\paragraph{The value of eager personalized reserves.}
Eager personalized reserves can earn strictly less than the optimal revenue
in individual markets. The highest bidder who clears her reserve need not
have the highest virtual value. Why, then, do the two worst-case ratios in
\Cref{thm:main} coincide? In the finite markets of bounded triangular bidders
that approach the worst case, eager personalized reserves recover the entire loss.
Set each bidder's reserve to her cap.
Only bidders who attain their caps remain, and each survivor's virtual value
equals her bid. The winner pays the highest cap attained, exactly what the
seller would collect by offering the caps sequentially in decreasing order
(\Cref{lem:cap-offers}). In these markets, the entire loss therefore comes from
using one reserve for all bidders, and none of it from ranking bidders by bid
instead of virtual value.

\paragraph{Structure of the worst case.}
\citet[Theorem~3 and Remark~4]{JLTX20} constructed a market of four triangular
bidders with $\optrev / \arrev \approx 2.1596$ and conjectured that triangular
distributions suffice to approach the worst case. In their example, the
seller earns nearly the same expected revenue at each finite cap. We prove
their conjecture and show that the indifference becomes exact in an extremal
limiting market. Every finite cap is an optimal common reserve
(\Cref{thm:extremal}).

Optimality suggests this indifference. If a cap earned strictly less than the
best reserve, raising it would increase the optimal revenue. The difficulty is
that a higher cap also raises the second-highest bid at every lower reserve. We
show that whenever a cap earns strictly less, the market can be changed so that
the optimal revenue increases while every common reserve still earns at most the
previous maximum. In an extremal market, every finite cap must therefore earn
this maximum.

\paragraph{Why the second bid matters.}
The revenue of anonymous pricing depends only on the distribution of the
highest bid. Under an anonymous reserve, by contrast, a losing bid can
determine the winner's payment. This makes the reduction to triangular bidders
delicate. \Cref{ex:split} shows that splitting a single regular bidder into
independent triangular bidders can leave both $\optrev$ and $\aprev$ unchanged
while strictly increasing $\arrev$: high bids that were mutually exclusive for
the original bidder can now occur simultaneously and raise the second-highest
bid.

\paragraph{Anonymous pricing versus anonymous reserves.}
The two revenue formulas differ only by the competition term in \cref{eq:ar},
yet the worst-case constructions differ sharply in how often bidders hit
their caps. Order the bidders with finite caps from highest to lowest.
In the construction for anonymous pricing \citep{JLTX20,JLQTX19}, the
probability of a hit at each fixed rank tends to zero as the market grows.
For any fixed number of bidders at the top of the list, the probability
that they all miss their caps therefore tends to one.

Intuitively, a posted price earns nothing extra when several bidders hit similar
caps together. In an auction, the second of these bids raises the payment. Many
bidders who rarely hit their caps are therefore a worst case for a posted price,
but not for an anonymous reserve.

In our extremal limiting market for anonymous reserves, the probability
of a hit tends to one as we move down the list. For the bidder of rank
$\bidderidx$, let $\hitprob_{\bidderidx}$ denote the probability of hitting
her cap. By \Cref{thm:extremal}, her miss probability satisfies
$1 - \hitprob_{\bidderidx} < 2 / \bidderidx$ for every rank $\bidderidx \ge 3$.
For any truncation depth $\truncdepth \ge 2$, it follows by independence
that the probability of missing all of the first $\truncdepth$ caps satisfies
\begin{align*}
  \prod_{\bidderidx = 1}^{\truncdepth} (1 - \hitprob_{\bidderidx})
  \le \frac{2^{\truncdepth - 1}}{\truncdepth!} .
\end{align*}
Only on this event can a later bidder determine the maximum virtual value.
Since that contribution is bounded by the highest finite cap, the truncation
error decays factorially (\Cref{thm:formula}).

\subsubsection*{Overview of techniques}

Normalize $\arrev = 1$. The \emph{reserve constraints}
then require every common reserve to earn at most one, and a reserve
\emph{binds} if it earns exactly one. The proof has three parts. We first
construct markets in which every finite cap binds. We then show that some
limiting market attains $\tightratio$. Finally, we show that this limiting
market must have the constructed form, by identifying its bidders one at a time.

\paragraph{Part 1: recovering the caps from indifference
(\Cref{sec:indifference}).}
Start with a single unbounded bidder, the \emph{unit bidder}, whose valuation
exceeds price $\price$ with probability $1 / (1 + \price)$. Alone, she earns
$\price / (1 + \price)$ at reserve $\price$, and this revenue tends to one as
$\price \to \infty$. Now add bounded triangular bidders in decreasing order of
their caps. Lowering the reserve from the previous cap $\capval_{\otheridx}$ to
a lower cap $\capval_{\otheridx + 1}$ has two effects:
\begin{itemize}
\item it reduces the expected revenue collected from the earlier bidders;
\item it generates an additional sale to the new bidder, precisely when she bids
$\capval_{\otheridx + 1}$ and all earlier bidders reject.
\end{itemize}
Let $\hitprob_{\otheridx + 1}$ be the probability that the new bidder bids her
cap (her cap-hit probability). Given $\hitprob_{\otheridx + 1}$, exactly one
value of $\capval_{\otheridx + 1}$ balances the two effects, and no intermediate
reserve earns strictly more. A cap-hit probability of one yields a deterministic
bid, the \emph{floor bid}, which ends the construction.

\paragraph{Part 2: constructing an extremal limiting market
(\Cref{sec:extremal}).}
We first concentrate high-price revenue in a single unit bidder.
At prices where two bidders are both on their final chords, shifting
odds from the weaker to the stronger reduces the chances of both
a sale and competition. To finish the transfer we also need to
compare different prices. The loss of competition at high prices
pays for a possible increase in revenue at low reserves
(\Cref{app:transfer}). The unit bidder yields a uniform tail bound
on the other bids. We can then take a limit, keeping track of
bidders who individually win with vanishing probability through a
Poisson process. The resulting market attains the supremum, so we
can use first-order optimality conditions.

\paragraph{Part 3: identifying the bidders one at a time
(\Cref{sec:local,sec:repeat}).}
We identify the bidders of the extremal market in decreasing order of their
caps, and we call the bidders not yet identified the \emph{remaining bidders}.
At each step, we must show that the highest remaining bidder is triangular and
that her cap binds. Two ingredients combine to do so.

The first ingredient is a set of \emph{local comparisons}. \emph{Clipping} the
highest remaining bids, that is, lowering every remaining bid above some price to
that price, lowers the expected payment above the reserve at lower reserves.
This creates slack in the reserve constraints, and we test whether that slack
pays for a profitable upward rescaling of all remaining bids. \Cref{lem:cap}
bounds the \emph{virtual surplus}, that is, the expected maximum virtual value,
lost by clipping, uniformly over the virtual values
of the other bidders, and \Cref{lem:scale} bounds the \emph{scale derivative},
the rate at which rescaling raises revenue, at every affected reserve. Two
further comparisons split off the lowest positive slopes of a revenue curve and
delete a small probability mass at the highest cap. Together, these inequalities
restrict the shape of the highest remaining bidder above the floor bid.

The second ingredient tracks how tight the reserve constraints become from one
step to the next. When a triangular bidder misses her cap, her virtual value is
negative and she drops out of the objective, yet her bid can still set the price
at lower reserves. We therefore condition the objective on a miss while keeping
her unconditional bid distribution in every reserve constraint. Replacing all
remaining bidders by a single deterministic bid equal to their expected maximum
virtual value preserves the objective, but the revenue at a reserve equal to
this bid may then exceed one. Let $\normexcess$ be the normalized excess of this
revenue over one. If $\normexcess \le 0$, the deterministic bid is feasible. If
$\normexcess > 0$, all remaining bids must fall below it with probability at
least $\normexcess$. We bound $\normexcess$ from both sides:
\begin{itemize}
\item If $\normexcess$ reaches its upper threshold, the excess above that
threshold grows strictly after every miss and eventually contradicts an
optimality condition derived from clipping (\Cref{lem:uniform}).
\item If $\normexcess$ falls to its lower threshold, we can strictly improve
the objective by replacing the remaining bidders with a sequence of triangular
bidders that satisfy the reserve constraints, followed by a deterministic bid
(\Cref{lem:force}).
\end{itemize}

Between the two thresholds, the local comparisons force every ordinary bidder,
that is, every bidder other than the unit bidder, to be triangular, and they
force every successive cap to bind. This induction starts after the first two
ordinary bidders. We identify those two separately, starting from the lower bound
$\tightratio > 2.1636$ of \Cref{ex:six}.

Some steps of the proof are verified by computer\footnote{Our code is available at
\coderepo}. Each is an explicit inequality in at most four variables.

\subsection{Related work}
\label{subsec:related}

Our work is related to several lines of research. The closest one compares the
revenue of simple mechanisms with that of the optimal auction. The others study
personalized reserves, anonymity and discrimination, additional bidders as an
alternative to a reserve, and reserves set from data.

\paragraph{Simple versus optimal mechanisms.}
\citet{HR09} initiated the worst-case comparison of simple and optimal
mechanisms for independent regular bidders and showed that the worst-case
ratio $\optrev / \arrev$ lies between $2$ and $4$. Because
$\arrev \ge \aprev$, every upper bound on $\optrev / \aprev$ also bounds
$\optrev / \arrev$: \citet{AHNPY19} proved an upper bound of $\eulernum$, and
\citet{JLQTX19} established the tight ratio of approximately $2.6202$ for
anonymous pricing. Similar comparisons cover bidders with budgets or risk
aversion \citep{FHL19} and distributions beyond regularity \citep{FJ25}. With
several identical items and unit demand, the worst-case revenue ratio between
discriminatory and anonymous mechanisms grows logarithmically in the number of
items \citep{JJLZ22}. \citet{RT19} survey approximately optimal mechanisms.

\paragraph{Personalized reserves.}
Personalized reserves are \emph{lazy} if they are applied after the highest
bidder is selected, and \emph{eager} if they are applied to every bidder before
the selection. With independent bidders, the best eager reserves earn at least
as much as the best lazy ones \citep{PLPV16}, so we study eager reserves. They
also earn at least as much as sequential posted prices \citep{CHMS10}, whose
guarantees are equivalent to prophet inequalities in which the order can be
chosen \citep{CFPV19}. The tight constant for this problem, proved in three
recent preprints \citep{Li26,PT26,Singhal26}, therefore guarantees eager
personalized reserves at least $74.5\%$ of the optimal revenue in every market
with independent bidders, improving on the earlier guarantees of
\citet{BGPPS21}. Without regularity, no guarantee above $77.8\%$ is possible,
even for identically distributed bidders \citep{MS20}. \citet{Kotowski18}
studies personalized reserves in first-price auctions. We show that, relative to
an anonymous reserve, eager personalized reserves have the same worst-case gain
as the optimal auction (\Cref{thm:main}).

\paragraph{Anonymity and discrimination.}
Anonymous rules need not prevent discrimination: \citet{DP17} show that a seller
restricted to anonymous sealed-bid auctions can still discriminate almost
without limit. \citet{CK26} require the outcome itself to be free of
discrimination. The optimal auction is then a second-price auction whose reserve
depends on the losing bids, and with asymmetric bidders it strictly outperforms
every fixed anonymous reserve. We measure how much the best fixed anonymous
reserve loses relative to the optimal auction. When supply is unlimited, the
worst-case ratio of the optimal revenue to that of the best anonymous mechanism
grows logarithmically in the number of regular bidders \citep{TW14}. For a
single item, it is bounded by a constant. For posted prices without a supply
constraint, \citet{BCW22} show that one uniform price earns at least half of the
profit from third-degree price discrimination if profits are concave in price
and all segments have a common support.

\paragraph{Reserves versus additional bidders.}
With identically distributed regular bidders, a second-price auction with an
anonymous reserve is optimal \citep{Myerson81}, and one additional bidder is
worth at least as much as this reserve \citep{BK96}. With asymmetric regular
bidders, a second-price auction without a reserve earns at least half of the
original optimal revenue once a duplicate of every bidder joins \citep{HR09}, and
a constant fraction of it once a duplicate of one suitable bidder joins
\citep{FLR19}. We keep the set of bidders fixed and optimize the reserve.

\paragraph{Setting reserves from data.}
In a field experiment on sponsored-search auctions, reserves guided by auction
theory raised revenue substantially \citep{OS23}. An anonymous reserve is easy to
learn: the number of samples needed to find a near-optimal one does not grow with
the number of bidders \citep{JLX23}, whereas for the optimal auction it grows
almost linearly \citep{GHZ19}. Personalized reserves are harder to compute:
finding the best eager ones for a given data set is APX-hard \citep{RW19},
although a polynomial-time algorithm earns at least $68.4\%$ of their revenue
\citep{DGP22}. Our result determines how much revenue a seller can lose by
choosing the simpler anonymous reserve.

\section{Preliminaries}
\label{sec:preliminaries}

We study the sale of a single indivisible item to independent bidders whose
valuation distributions are regular but may differ. We first define the optimal
revenue and its worst-case ratio to the revenue of the best anonymous reserve.
\Cref{subsec:triangular} then introduces eager personalized reserves and
triangular bidders, and \Cref{subsec:capping} bounds the virtual surplus lost
when bids are clipped.

\paragraph{Bidders and bids.}
In a market
$\marketfamily = (\rejectfunc_1, \ldots, \rejectfunc_{\numbidders})$,
$\numbidders \ge 1$ independent, risk-neutral bidders compete for a single
indivisible item. Bidder $\bidderidx \in \{1, \ldots, \numbidders\}$ has a
nonnegative valuation $\bidrv_{\bidderidx}$. Every auction we consider is
dominant-strategy incentive compatible, so we identify bids with valuations.
The seller's value for retaining the item is zero unless an explicit outside
option is specified.

Following \citet{JLQTX19}, we use the left-continuous convention
$\rejectfunc_{\bidderidx}(\price) \deq \probability(\bidrv_{\bidderidx} < \price)$
for the distribution functions, so a bid equal to $\price$ \emph{qualifies} at
$\price$, that is, counts as accepting it. Write
$\bidrv_{(\highbidcount)}$ for the $\highbidcount$-th highest bid (zero if
$\highbidcount > \numbidders$) and $\survcount_{\highbidcount}(\price)$ for the
probability that at least $\highbidcount$ bids reach $\price$. For
$\price > 0$,
$\survcount_{\highbidcount}(\price) = \probability(\bidrv_{(\highbidcount)} \ge \price)$.
In particular,
$\survfunc(\price) = 1 - \prod_{\bidderidx} \rejectfunc_{\bidderidx}(\price)$.
We use the same notation for any specified group of bidders. Ties among
qualifying bids are broken by a fixed priority order.

\paragraph{Revenue curves and regularity.}
Bidder $\bidderidx$'s inverse demand (or bid) function and
revenue curve at the upper-tail quantile $\quantile \in (0, 1)$ are
\begin{align*}
  \invdemand_{\bidderidx}(\quantile)
  &\deq \sup\{\price \ge 0 :
        \rejectfunc_{\bidderidx}(\price) \le 1 - \quantile\},
  & \revcurve_{\bidderidx}(\quantile)
  &\deq \quantile \cdot \invdemand_{\bidderidx}(\quantile) .
\end{align*}
In words, $\invdemand_{\bidderidx}(\quantile)$ is the highest price that she
accepts with probability at least $\quantile$, and
$\revcurve_{\bidderidx}(\quantile)$ is the expected revenue from selling to her
at that price with probability $\quantile$. If a mass point straddles the
quantile, this description of the revenue curve accepts all higher
bids and randomizes at the price to obtain sale probability exactly
$q$. An anonymous reserve still accepts every tie.

A valuation distribution is \emph{regular} if its revenue curve
$\revcurve_{\bidderidx}$ is concave on $(0, 1)$; this definition allows
atoms, deterministic valuations, and unbounded supports. We extend
$\revcurve_{\bidderidx}$ to $[0, 1]$ by one-sided limits; the boundary value
$\revcurve_{\bidderidx}(0)$ can be positive only if the support is unbounded.
Drawing independent uniform quantiles $\unifquantile_{\bidderidx}$ on
$[0, 1]$, we realize the valuations as
$\invdemand_{\bidderidx}(\unifquantile_{\bidderidx})$, and Myerson's virtual
values $\virtval_{\bidderidx} \deq \revcurve_{\bidderidx}'(\unifquantile_{\bidderidx})$
exist almost surely.

\paragraph{Optimal revenue.}
The optimal revenue is taken over dominant-strategy incentive-compatible, ex
post individually rational auctions with no positive transfers from the seller
to bidders; for randomized auctions, these conditions hold in expectation over
the internal randomness. Suppose that the seller receives an outside option
$\outsideopt \ge 0$ when the item is not sold, and define the seller's
\emph{expected payoff} as the expected revenue plus $\outsideopt$ times the
probability that the item is not sold. The revenue identity of
\citet{Myerson81} gives the supremum of the seller's expected payoff as
\begin{align}
  \payofffunc(\outsideopt)
  = \sum_{\bidderidx = 1}^{\numbidders} \revcurve_{\bidderidx}(0)
    + \expectation\bigl[\max\{\outsideopt, \virtval_1, \ldots,
      \virtval_{\numbidders}\}\bigr],
  \qquad \optrev \deq \payofffunc(0) .
  \label{eq:virtual}
\end{align}
The boundary terms $\revcurve_{\bidderidx}(0)$ capture revenue approached at
arbitrarily high prices; \Cref{app:basics} proves \cref{eq:virtual} without any
moment assumption on bids.

\paragraph{The worst-case ratio.}
With $\arrev(\price)$ from \cref{eq:ar}, the best common reserve earns
$\arrev = \sup_{\price \ge 0} \arrev(\price)$. We write $\optrev(\marketfamily)$
and $\arrev(\marketfamily)$ to make the market explicit. The
tight worst-case ratio is
$\tightratio \deq \sup_{\marketfamily} \optrev(\marketfamily) / \arrev(\marketfamily)$,
where the supremum is over finite regular markets $\marketfamily$ with
$0 < \arrev(\marketfamily) < \infty$ and $\optrev(\marketfamily) < \infty$.
Because rescaling all valuations scales every mechanism's revenue
proportionally, we often normalize monetary units so that $\arrev = 1$.

\subsection{Eager personalized reserves and triangular bidders}
\label{subsec:triangular}

A second-price auction with \emph{eager personalized reserves} first
eliminates every bidder whose bid falls strictly below her own reserve. If at
least one bidder survives, the highest surviving bidder wins and pays the
greater of her reserve and the highest other surviving bid; a sole survivor
pays her reserve. A mechanism with \emph{sequential posted prices} offers
bidder-specific prices in a fixed order until a bidder accepts. Denote the
revenue supremum with eager personalized reserves by $\eprrev$ and the
revenue supremum with sequential posted prices by $\spprev$. These benchmarks
satisfy $\spprev \le \eprrev \le \optrev$. For the first inequality, use the
sequential posted prices as eager personalized reserves
\citep[Theorem~32]{CHMS10}. If no bidder accepts, both mechanisms earn zero.
Otherwise, consider the first bidder who accepts her posted price. If she
wins the auction, she pays at least her reserve. If she loses, her bid
sets a lower bound on the winner's payment because she cleared her reserve.
In either case, the auction earns at least her posted price.

\paragraph{Triangular distributions and cap offers.}
For $\capval_{\bidderidx} > 0$ and $\hitprob_{\bidderidx} \in (0, 1)$, the
\emph{triangular distribution}
$\tridist(\capval_{\bidderidx}, \hitprob_{\bidderidx})$ is the regular
distribution whose revenue curve is piecewise linear with vertices $(0, 0)$,
$(\hitprob_{\bidderidx}, \hitprob_{\bidderidx} \cdot \capval_{\bidderidx})$, and
$(1, 0)$ (\Cref{fig:moves}(a)). A \emph{triangular bidder} with this distribution has monopoly price
$\capval_{\bidderidx}$ and monopoly quantile $\hitprob_{\bidderidx}$
\citep{JLTX20}. She bids her upper endpoint $\capval_{\bidderidx}$, which we
call her \emph{cap}, with probability $\hitprob_{\bidderidx}$, her \emph{cap-hit
probability}. In this event we say that she \emph{hits} her cap, and otherwise
that she \emph{misses} it. Setting
$\odds_{\bidderidx} \deq \capval_{\bidderidx} \cdot \hitprob_{\bidderidx} / (1 - \hitprob_{\bidderidx})$
gives
\begin{align*}
  \revcurve_{\bidderidx}(\quantile)
  &= \min\{\capval_{\bidderidx} \cdot \quantile,\;
           \odds_{\bidderidx} \cdot (1 - \quantile)\},
  & \rejectfunc_{\bidderidx}(\price)
  &= \begin{cases}
       \price / (\price + \odds_{\bidderidx}),
         & 0 \le \price \le \capval_{\bidderidx}, \\
       1, & \price > \capval_{\bidderidx} .
     \end{cases}
\end{align*}
In particular,
$1 - \rejectfunc_{\bidderidx}(\capval_{\bidderidx}) = \hitprob_{\bidderidx}$. At
every price $0 < \price \le \capval_{\bidderidx}$, the odds that she accepts are
$(1 - \rejectfunc_{\bidderidx}(\price)) / \rejectfunc_{\bidderidx}(\price) = \odds_{\bidderidx} / \price$.
We therefore call $\odds_{\bidderidx}$ her \emph{odds parameter}, or simply her
odds. Her virtual value equals $\capval_{\bidderidx}$ on a cap hit and
$-\odds_{\bidderidx}$ on a miss. We also include the degenerate case
$\hitprob_{\bidderidx} = 1$, representing a deterministic bid of
$\capval_{\bidderidx}$ with constant virtual value $\capval_{\bidderidx}$.

The gap between bids and virtual values drives the whole analysis. After a miss,
a triangular bidder is worthless to the optimal auction, yet her bid can still
set the price in the second-price auction.

The \emph{unit bidder} $\tridist(\infty)$ has
$F_0(\price)=\price/(1+\price)$ for $\price\ge0$, that is, odds one and no cap.
A posted price $\caplevel$ earns $\caplevel/(1+\caplevel)$ from her. As
$\caplevel\to\infty$, this revenue tends to one while the probability of a sale
vanishes. She therefore adds one to the optimal revenue but almost never takes
the item from the other bidders. In \cref{eq:virtual}, this revenue is the
boundary term $\revcurve_0(0)=1$ of her revenue curve
$\revcurve_0(\quantile)=1-\quantile$, whose slope gives the constant virtual
value $-1$. We call all other bidders \emph{ordinary}.

\begin{lemma}[{\citealp[Lemma~1]{JLTX20}}]
\label{lem:cap-offers}
In a finite market of bounded triangular bidders ordered by
$\capval_1 \ge \cdots \ge \capval_{\numbidders}$,
\begin{align*}
  \optrev = \eprrev = \spprev
  = \sum_{\bidderidx = 1}^{\numbidders}
    \capval_{\bidderidx} \cdot \hitprob_{\bidderidx}
    \cdot \prod_{\otheridx < \bidderidx} (1 - \hitprob_{\otheridx}) .
\end{align*}
\end{lemma}
\begin{proof}
By \cref{eq:virtual}, $\optrev$ is the expected maximum of zero and the virtual
values. This maximum equals the highest cap that is hit, or zero if every
bidder misses her cap. Offering the caps sequentially in nonincreasing order
collects exactly this payment, as does the second-price auction with eager
personalized reserves when each bidder $\bidderidx$ faces her cap
$\capval_{\bidderidx}$ as her reserve. Thus
the chain $\spprev \le \eprrev \le \optrev$ holds with equality.
\end{proof}

\paragraph{Why the reduction to triangular bidders is not immediate.}
Two natural ways to replace a regular bidder by triangular ones do not settle
the worst case.

The first is to keep a single pair of chords. For a fixed posted price,
replacing a regular revenue curve by the two chords
that meet at the quantile of that price preserves the acceptance probability
at that price while weakly lowering all bids \citep[Lemma~2]{JLTX20}. Under the
optimal auction, however, a bidder's winning threshold depends on the other
bidders' virtual values, so a single pair of chords need not preserve the
optimal revenue.

The second is to split the curve. For a polygonal curve with $r_i(0)=0$,
replace each maximal segment of slope $v>0$ on $[s,t]$ by an independent
$\tridist(v,(t-s)/(1-s))$ bidder. Since all higher caps are missed with
probability $1-s$, the highest cap hit (zero if none) has the same law as
$\max\{0,\phi_i\}$. But the new bidders
compete against one another and can raise $\arrev$, as the following example
shows.

\begin{example}
\label{ex:split}
One bidder bids $3$ for sure. The other's revenue curve starts at $(0,0)$
and has slopes $8,4,-6$ on successive intervals of lengths $1/4,1/4,1/2$.
At reserves up to $3$ the payment never exceeds $3$. Higher reserves
act as posted prices to the second bidder, whose monopoly revenue is $3$.
Thus $\aprev=\arrev=3$.

Replace the second bidder by independent draws from $\tridist(8,1/4)$
and $\tridist(4,1/3)$. The maximum virtual value still takes values
$8,4,3$ with probabilities $1/4,1/4,1/2$, so $\optrev=9/2$ is unchanged.
Posting $3$ still earns $3$. For $3<\price\le4$, both individual posted-price
revenues increase with $\price$, so a union bound gives
\begin{align*}
  \aprev(\price)
  &\le \price \cdot \left(\frac{8}{3 \cdot \price + 8}
       + \frac{2}{\price + 2}\right)
   \le 4 \cdot \left(\frac{2}{5} + \frac{1}{3}\right)
   = \frac{44}{15} < 3 .
\end{align*}
Above $4$ only $\tridist(8,1/4)$ can buy, yielding at most $2$.
Thus $\aprev=3$. Both caps are hit with probability $1/12$, in which
case the second bid is $4$. Reserve $3$ therefore earns at least $3+1/12$.

Splitting thus lowers $\optrev/\arrev$ from $3/2$ to at most $54/37<1.46$. The
split market is less extreme than the original one, so this replacement cannot
show that triangular bidders suffice.
\end{example}

\subsection{Clipping bids and the seller's outside option}
\label{subsec:capping}

Our proofs repeatedly clip the valuations of a group of bidders at a level
$\caplevel > 0$ and need to know how much virtual surplus is lost. The answer
depends on the seller's outside option $\outsideopt$, which represents the
maximum of zero and the virtual values of the bidders outside the group. Write
$\payofffunc(\outsideopt)$ for the optimal expected payoff in
\cref{eq:virtual} restricted to this group. Write
$\widehat{\payofffunc}(\outsideopt)$ for the corresponding payoff after each
valuation $\bidrv_{\bidderidx}$ in the group is replaced by
$\min\{\bidrv_{\bidderidx}, \caplevel\}$, whose revenue curve is the clipped
curve
$\widehat{\revcurve}_{\bidderidx}(\quantile) \deq \min\{\revcurve_{\bidderidx}(\quantile),\, \caplevel \cdot \quantile\}$.

\begin{lemma}
\label{lem:cap}
For every cap level $\caplevel > 0$, the largest proportional loss in optimal
payoff over outside options $0 \le \outsideopt \le \caplevel$ occurs at
$\outsideopt = \caplevel$. In particular,
\begin{align}
  \widehat{\payofffunc}(\outsideopt)
  \ge \frac{\caplevel}{\payofffunc(\caplevel)} \cdot \payofffunc(\outsideopt)
  \qquad (0 \le \outsideopt \le \caplevel),
  \qquad \widehat{\payofffunc}(\caplevel) = \caplevel .
  \label{eq:cap-bound}
\end{align}
\end{lemma}
\begin{proof}
We prove the bound for one bidder, restate it as a bound on the shortfall below
$\caplevel$, and then clip the bidders of the group one at a time.

\emph{One bidder.} Integrating bidder $\bidderidx$'s revenue-curve slope gives
\begin{align*}
  \payofffunc_{\bidderidx}(\outsideopt)
  = \max_{0 \le \quantile \le 1}
    \{\revcurve_{\bidderidx}(\quantile) + (1 - \quantile) \cdot \outsideopt\} .
\end{align*}
Fix a maximizer $\quantile$ and set
$\capfactor_{\bidderidx} \deq \caplevel / \payofffunc_{\bidderidx}(\caplevel)$.
Choosing quantile zero in the maximum gives
$\payofffunc_{\bidderidx}(\caplevel) \ge \caplevel$, so
$\capfactor_{\bidderidx} \le 1$.
Define a quantile $\altquantile \in [0, 1]$ by
$1 - \altquantile \deq \capfactor_{\bidderidx} \cdot (1 - \quantile)$, so that
the outside-option payoff is scaled by $\capfactor_{\bidderidx}$. We claim that
the clipped curve satisfies
$\widehat{\revcurve}_{\bidderidx}(\altquantile) \ge \capfactor_{\bidderidx} \cdot \revcurve_{\bidderidx}(\quantile)$,
and check the two terms of its minimum in turn. First,
$\altquantile = (1 - \capfactor_{\bidderidx}) \cdot 1 + \capfactor_{\bidderidx} \cdot \quantile$
is a convex combination of $1$ and $\quantile$, and $\revcurve_{\bidderidx}$
is concave with $\revcurve_{\bidderidx}(1) \ge 0$, so
$\revcurve_{\bidderidx}(\altquantile) \ge \capfactor_{\bidderidx} \cdot \revcurve_{\bidderidx}(\quantile)$.
Second, the definition of $\payofffunc_{\bidderidx}(\caplevel)$ as a maximum
gives
\begin{align*}
  \caplevel \cdot \altquantile
  = \capfactor_{\bidderidx} \cdot
    [\payofffunc_{\bidderidx}(\caplevel) - (1 - \quantile) \cdot \caplevel]
  \ge \capfactor_{\bidderidx} \cdot \revcurve_{\bidderidx}(\quantile) .
\end{align*}
Therefore
\begin{align*}
  \widehat{\payofffunc}_{\bidderidx}(\outsideopt)
  \ge \widehat{\revcurve}_{\bidderidx}(\altquantile)
      + (1 - \altquantile) \cdot \outsideopt
  \ge \capfactor_{\bidderidx} \cdot \payofffunc_{\bidderidx}(\outsideopt),
\end{align*}
which also holds when $\quantile = 0$.

\emph{The shortfall below $\caplevel$.} For $\outsideopt \le \caplevel$,
\cref{eq:virtual} gives
$\payofffunc_{\bidderidx}(\caplevel) - \payofffunc_{\bidderidx}(\outsideopt)
= \expectation[(\caplevel - \max\{\outsideopt, \virtval_{\bidderidx}\})_+]$,
because raising the outside option to $\caplevel$ helps exactly when the better
of the two alternatives is worth less than $\caplevel$. The same identity holds
for the clipped valuation. Subtracting the
single-bidder inequality from
$\widehat{\payofffunc}_{\bidderidx}(\caplevel) = \capfactor_{\bidderidx} \cdot \payofffunc_{\bidderidx}(\caplevel) = \caplevel$
yields
\begin{align}
  \expectation\bigl[(\caplevel - \max\{\outsideopt, \widehat{\virtval}_{\bidderidx}\})_+\bigr]
  \le \capfactor_{\bidderidx} \cdot
      \expectation\bigl[(\caplevel - \max\{\outsideopt, \virtval_{\bidderidx}\})_+\bigr] .
  \label{eq:shortfall}
\end{align}
Both sides vanish for $\outsideopt > \caplevel$.

\emph{Several bidders.} Clip one bidder at a time, treating the maximum of
$\outsideopt$ and the current virtual values of all other bidders in the group
as the outside option. Independence across bidders then yields
\begin{align*}
  \caplevel - \widehat{\payofffunc}(\outsideopt)
  &\overset{\text{(a)}}{\le}
     \left(\prod_{\bidderidx} \capfactor_{\bidderidx}\right)
     \cdot \bigl[\payofffunc(\caplevel) - \payofffunc(\outsideopt)\bigr], \\
  \frac{\payofffunc(\caplevel)}{\caplevel}
  &\overset{\text{(b)}}{\le}
     1 + \sum_{\bidderidx} \left(\frac{\payofffunc_{\bidderidx}(\caplevel)}{\caplevel} - 1\right)
   \overset{\text{(c)}}{\le}
     \prod_{\bidderidx} \frac{1}{\capfactor_{\bidderidx}} .
\end{align*}
Step (a) iterates \cref{eq:shortfall} sequentially across the bidders in the
group. Step (b) bounds the expected maximum excess above $\caplevel$ by the sum
of the individual expected excesses. Step (c) expands the product of factors
$1 / \capfactor_{\bidderidx} \ge 1$. Steps (b) and (c) give
$\prod_{\bidderidx} \capfactor_{\bidderidx} \le \caplevel / \payofffunc(\caplevel)$,
so step (a) yields
\begin{align*}
  \caplevel - \widehat{\payofffunc}(\outsideopt)
  \le \frac{\caplevel}{\payofffunc(\caplevel)}
      \cdot [\payofffunc(\caplevel) - \payofffunc(\outsideopt)],
\end{align*}
which rearranges to the inequality in \cref{eq:cap-bound}. The equality
$\widehat{\payofffunc}(\caplevel) = \caplevel$ holds because every clipped
virtual value is at most $\caplevel$ and every clipped curve vanishes at
$\quantile = 0$.
\end{proof}

The unit bidder attains equality in \cref{eq:cap-bound} for
\emph{every} outside option $\outsideopt \le \caplevel$. Before clipping, she
yields $1 + \outsideopt$. After clipping, she hits $\caplevel$ with
probability $1 / (1 + \caplevel)$ and otherwise leaves $\outsideopt$, yielding
$\caplevel \cdot (1 + \outsideopt) / (1 + \caplevel)$.

\paragraph{From virtual values to bid survival.}
\Cref{lem:cap} also shows that a group with a large payoff must bid high often.
As in \Cref{sec:preliminaries}, $\survfunc(\price)$ is the probability that at
least one bid of the group reaches $\price$.

\begin{corollary}
\label{cor:survival}
For all $\intprice \ge \price > 0$,
\begin{align}
  1 - \survfunc(\price)
  = \widehat{\payofffunc}'_-(\price)
  \le \frac{\price \cdot \payofffunc'_-(\price)}{\payofffunc(\price)},
  \qquad
  \int_{\price}^{\intprice} \survfunc(\auxprice) \cdot \frac{\diff\auxprice}{\auxprice}
  \ge \log\frac{\intprice \cdot \payofffunc(\price)}{\price \cdot \payofffunc(\intprice)} .
  \label{eq:survival-bound}
\end{align}
In particular, the whole group rejects the price $\price$ with probability at
most $\price / \payofffunc(\price)$.
\end{corollary}
\begin{proof}
Set $\caplevel \deq \price$ in
\cref{eq:cap-bound}. The gap between the two sides of \cref{eq:cap-bound} is
nonnegative for $\outsideopt \le \price$ and vanishes at $\outsideopt = \price$,
so its left derivative at $\outsideopt = \price$ is nonpositive. This is the
inequality in the first bound. The equality
$\widehat{\payofffunc}'_-(\price) = 1 - \survfunc(\price)$ holds because, almost
surely, a clipped virtual value equals $\price$ precisely when the corresponding
bid reaches $\price$. For the integral bound, rewrite the first bound as
$\survfunc(\auxprice) / \auxprice \ge 1 / \auxprice - \payofffunc'_-(\auxprice) / \payofffunc(\auxprice)$
and integrate from $\price$ to $\intprice$. The last claim follows from
$\payofffunc'_- \le 1$.
\end{proof}

\section{Reserve-Indifferent Markets and the Exact Ratio}
\label{sec:indifference}
We first show how to choose the caps of triangular bidders so that the seller
earns the same revenue at each one. \Cref{sec:extremal,sec:local,sec:repeat}
then show why such markets suffice to approach the worst case. The construction
takes a sequence of cap-hit
probabilities as input and returns the caps. It proceeds in three steps.
\begin{itemize}
\item \Cref{subsec:tradeoff} shows that only the finite caps, and the limit at
infinity, need to be checked as reserves. Between consecutive caps, the revenue
increases with the reserve.
\item \Cref{subsec:recovering} balances the revenue lost by lowering the reserve
against the payment from the new bidder's additional sale. The resulting
indifference equation \cref{eq:root} determines each successive cap uniquely
from its cap-hit probability, and the resulting markets have anonymous-reserve
revenue one (\Cref{lem:root}).
\item \Cref{subsec:exact-ratio} optimizes over the cap-hit probabilities.
\Cref{thm:formula} characterizes the tight worst-case ratio $\tightratio$ as the
limit, as the number of triangular bidders grows, of the largest optimal revenue
of these markets, with an explicit factorial bound on the truncation error.
\Cref{ex:six} exhibits a six-bidder market proving
$\tightratio > 2.1636$.
\end{itemize}

These results settle the constructive half of \Cref{thm:main} and provide the
numerical lower bound needed to start the structural upper-bound proof in
\Cref{sec:extremal,sec:local,sec:repeat}. The upper bound in \Cref{thm:formula}
relies on the structure of the extremal limiting market (\Cref{thm:extremal})
and is therefore proved in \Cref{sec:repeat}. Once established, it reduces an
infinite-dimensional problem over general regular distributions to an explicit
finite-dimensional optimization over cap-hit probabilities.

\subsection{The tradeoff between reserve prices and competition}
\label{subsec:tradeoff}

Consider the unit bidder, a bidder with distribution $\tridist(2, 1/4)$, and a deterministic bid $\certainbid < 1$. We choose
$\certainbid$ so that the reserves $\certainbid$ and $2$ earn the same revenue.

At reserve $2$, the sale probability is $1 - (2/3) \cdot (3/4) = 1/2$, and every
sale earns exactly $2$ because at most one bid exceeds $2$. The revenue at
reserve $2$ is therefore one.

At reserve $\certainbid$, the item is always sold, so the
expected payment above the reserve must equal $1 - \certainbid$ for the
revenue to match. For the second-highest bid to reach a price
$\price > \certainbid$, both random bids must reach $\price$. Consequently,
$\arrev(\certainbid) = \arrev(2) = 1$ holds precisely when
\begin{align*}
  \certainbid
  + \int_{\certainbid}^{2}
    \frac{1}{1 + \price} \cdot \frac{2}{3 \cdot \price + 2} \diff\price
  = 1 .
\end{align*}
Even when the triangular bidder misses her cap, she can still set the price:
whenever she bids between $\certainbid$ and $2$ while the unit bidder bids
higher, her bid determines the winner's payment at reserve $\certainbid$
despite her negative virtual value.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.35cm,y=4.45cm,font=\small]
\foreach \h/\t in {0.4/{0.4},0.6/{0.6},0.8/{0.8},1/{1}}{
  \draw[black!17] (0.35,\h)--(3.42,\h);
  \node[left] at (0.35,\h) {$\t$};}
\draw[black!60] (0.35,1.045)--(0.35,0.33)--(3.42,0.33);
\foreach \p/\t in {0.5/{0.5},0.834509643283/{\certainbid},1.5/{1.5},2/{2},2.5/{2.5},3/{3}}{
  \draw[black!55] (\p,0.33)--(\p,0.311) node[below] {$\t$};}
\draw[black!32,densely dotted] (0.834509643283,0.33)--(0.834509643283,1) (2,0.33)--(2,1);
\node[anchor=south west,inner sep=0pt] at (0.35,1.06) {Expected payment};
\node[anchor=north east,inner sep=0pt] at (3.42,0.171) {Reserve $\price$};
\draw[link,line width=1.05pt] plot[domain=0.35:0.834509643283,samples=42]
  (\x,{1-(0.834509643283-\x)+3*ln((1+0.834509643283)/(1+\x))-(4/3)*ln((0.834509643283+2/3)/(\x+2/3))});
\draw[link,line width=1.05pt] plot[domain=0.834509643283:2,samples=62]
  (\x,{\x*(1-\x*\x/((1+\x)*(\x+2/3)))+2*ln(8*(1+\x)/(9*(\x+2/3)))});
\draw[dashed,thick] (0.35,0.35)--(0.834509643283,0.834509643283);
\draw[dashed,thick] plot[domain=0.834509643283:2,samples=62]
  (\x,{\x*(1-\x*\x/((1+\x)*(\x+2/3)))});
\draw[link,line width=1.05pt] plot[domain=2:3.42,samples=42] (\x,{\x/(1+\x)});
\foreach \p in {0.834509643283,2}{\fill[link] (\p,1) circle[radius=1.65pt];}
\draw[link,fill=white,thick] (0.834509643283,0.78897089) circle[radius=1.6pt]
  (2,0.66666667) circle[radius=1.6pt];
\fill (0.834509643283,0.834509643283) circle[radius=1.5pt];
\draw[fill=white,thick] (0.834509643283,0.62348053) circle[radius=1.6pt];
\draw[link,line width=1pt] (1.22,0.54)--(1.49,0.54)
  node[right,black,fill=white] {$\arrev(\price)$};
\draw[dashed,thick] (1.22,0.426)--(1.49,0.426)
  node[right,black,fill=white] {$\aprev(\price)$};
\end{tikzpicture}
\caption{The gap $\arrev(\price)-\aprev(\price)$ is $1-\certainbid$
at $\certainbid$ and zero at $2$. Filled points include bids equal to
the reserve. Open points give right limits. Here $d\approx0.83451$.}
\label{fig:tradeoff}
\end{figure}

\Cref{fig:tradeoff} displays two revenue peaks of equal height at
$\certainbid$ and $2$. We now explain why no intermediate reserve earns strictly
more, in this example and in general.

\paragraph{Where to check the reserve constraint.}
Consider any market of triangular bidders (possibly including the unit bidder
and a deterministic bid).
Fix an open interval between consecutive caps that lies strictly above every
deterministic bid. For a price $\price$ in this interval, call a bidder
\emph{active} if her cap exceeds $\price$. The unit bidder, if present, is
always active. With $\bidderidx$ ranging over the active bidders, the
probability of no sale is
$\rejectfunc(\price)=\prod_{\bidderidx}\price/(\price+\odds_{\bidderidx})$.
The probability that bidder $\bidderidx$ alone qualifies is
$\rejectfunc(\price)\odds_{\bidderidx}/\price$.
Thus, per unit increase in the reserve, the seller gains
$\rejectfunc(\price)\sum_{\bidderidx}\odds_{\bidderidx}/\price$
on sales with a single qualifying bid and loses
$\price\rejectfunc'(\price)$ from forgone sales.
Since $pF'(p)/F(p)=\sum_i a_i/(p+a_i)$, differentiating
\cref{eq:ar} gives
\begin{align}
  \arrev'(\price)
  &= \rejectfunc(\price)\sum_{\bidderidx}
     \left(\frac{\odds_{\bidderidx}}{\price}
       -\frac{\odds_{\bidderidx}}{\price+\odds_{\bidderidx}}\right)
   = \rejectfunc(\price)\sum_{\bidderidx}
       \frac{\odds_{\bidderidx}^2}{\price(\price+\odds_{\bidderidx})}.
  \label{eq:derivative}
\end{align}
The gain exceeds the loss for each active bidder, so revenue increases
between consecutive caps whenever at least one bidder is active.

At reserves below a deterministic bid, a sale is certain, so raising the reserve
up to that bid can only increase payments. Hence, to verify the reserve
constraint
$\arrev(\price) \le 1$ at every reserve $\price \ge 0$, it suffices to check
every finite cap and the limit $\price \to \infty$ \citep[Lemma~9]{JLTX20}. Here
a deterministic bid counts as a finite cap.

\subsection{Constructing the caps recursively}
\label{subsec:recovering}

Start with the unit bidder, viewed as a triangular bidder with odds parameter
$\odds_0 \deq 1$ and cap $\capval_0 \deq \infty$, and add triangular bidders in
decreasing order of their caps. For bidders $0, \ldots, \otheridx$, let
$\rejectfunc_{\le\otheridx}(\price)=\prod_{\bidderidx=0}^{\otheridx}\rejectfunc_{\bidderidx}(\price)$
be their joint rejection probability.

By construction, the bidders already present earn exactly one at reserve
$\capval_{\otheridx}$ (in the limit $\price \to \infty$ if $\otheridx = 0$).
Suppose we lower the reserve from $\capval_{\otheridx}$ to a smaller price
$\capval < \capval_{\otheridx}$. The revenue from these bidders
falls by the integral of $\arrev'$ over $[\capval, \capval_{\otheridx}]$. Now
add a new bidder with cap $\capval$ and cap-hit probability
$\hitprob \in (0, 1]$. She never bids above $\capval$, so at reserve $\capval$
she changes the payment only when she hits her cap and all earlier bidders
reject. The seller then collects $\capval$ from an additional sale. She does not
affect revenue at any higher reserve. By \cref{eq:derivative}, the extra payment
at $\capval$ exactly offsets the revenue loss when
\begin{align}
  \int_{\capval}^{\capval_{\otheridx}}
    \rejectfunc_{\le\otheridx}(\price)
    \sum_{\bidderidx=0}^{\otheridx}
      \frac{\odds_{\bidderidx}^2}{\price(\price+\odds_{\bidderidx})}\diff\price
  = \hitprob\capval\,\rejectfunc_{\le\otheridx}(\capval).
  \label{eq:root}
\end{align}
If $\hitprob < 1$, we set $\capval_{\otheridx + 1} \deq \capval$ and
$\odds_{\otheridx + 1} \deq \capval \cdot \hitprob / (1 - \hitprob)$; if
$\hitprob = 1$, we terminate with the deterministic bid $\capval$.

The first step ($\otheridx = 0$) has a closed form. The unit bidder alone earns
$\capval / (1 + \capval)$, so the revenue loss is $1 / (1 + \capval)$, while the
additional sale contributes $\hitprob_1 \cdot \capval^2 / (1 + \capval)$. Hence
$\capval_1 = 1 / \sqrt{\hitprob_1}$, which matches $\capval_1 = 2$ when
$\hitprob_1 = 1/4$ in \Cref{subsec:tradeoff}.

\begin{lemma}
\label{lem:root}
For every $\hitprob \in (0, 1]$, \cref{eq:root} has a unique root
$\capval \in (0, \capval_{\otheridx})$, which is nondecreasing in
$\capval_{\otheridx}$ and in each inherited odds parameter $\odds_{\bidderidx}$
($0 \le \bidderidx \le \otheridx$). Multiplying $\capval_{\otheridx}$ and all
these odds by a common factor $\scalefactor > 0$ multiplies the root by
$\scalefactor$. Every sequence terminating in a
deterministic bid satisfies $\arrev = 1$, attained at every finite cap.
\end{lemma}
\begin{proof}
As $\capval$ increases from zero to $\capval_{\otheridx}$, the left side of
\cref{eq:root} decreases strictly to zero and the right side increases strictly
from zero. Increasing $\capval_{\otheridx}$ increases the integral at fixed
$\capval$. For monotonicity in the odds, divide by $\rejectfunc_{\le\otheridx}(\capval)$.
For $\price\ge\capval$, increasing $\odds_{\bidderidx}$ weakly increases both
$\rejectfunc_{\le\otheridx}(\price)/\rejectfunc_{\le\otheridx}(\capval)$
and the summand $\odds_{\bidderidx}^2/[\price(\price+\odds_{\bidderidx})]$.
Each of these changes raises the left side relative to the right side at every
$\capval$, so the root moves to the right. Scaling all odds and all prices by
$\scalefactor$ leaves $\rejectfunc_{\le\otheridx}$ and the summands unchanged and
multiplies both sides of \cref{eq:root} by $\scalefactor$, which proves the
scaling claim.

Starting from revenue one in the limit at infinity, each addition restores
revenue one at the new cap without affecting higher reserves. The claim
follows from \cref{eq:derivative} and monotonicity below the deterministic bid.
\end{proof}

\subsection{The exact approximation ratio}
\label{subsec:exact-ratio}

Fix an integer truncation depth $\truncdepth \ge 2$ and a vector of cap-hit
probabilities
$\hitprobvec \deq (\hitprob_1, \ldots, \hitprob_{\truncdepth}) \in [1/5, 1)^{\truncdepth}$.
Restricting the probabilities to $[1/5, 1)$ loses nothing, because every
cap-hit probability of the extremal limiting market exceeds $1/5$
(\Cref{thm:extremal}). Apply \cref{eq:root} successively with
$\hitprob_1, \ldots, \hitprob_{\truncdepth}$ and finally
$\hitprob_{\truncdepth + 1} \deq 1$ to obtain caps
$\capval_1 > \cdots > \capval_{\truncdepth}$ and the deterministic floor bid
$\certainbid_{\truncdepth} \deq \capval_{\truncdepth + 1}$. Set
$\missprod_0 \deq 1$ and
$\missprod_{\bidderidx} \deq \prod_{\otheridx = 1}^{\bidderidx} (1 - \hitprob_{\otheridx})$
for the joint miss probability of the first $\bidderidx$ ordinary bidders. The
optimal expected revenue for $\hitprobvec$ and its depth-$\truncdepth$ supremum
are
\begin{align}
  \optrev_{\truncdepth}(\hitprobvec)
  &\deq 1 + \sum_{\bidderidx = 1}^{\truncdepth}
          \missprod_{\bidderidx - 1} \cdot \hitprob_{\bidderidx} \cdot \capval_{\bidderidx}
        + \missprod_{\truncdepth} \cdot \certainbid_{\truncdepth},
  & \tightratio_{\truncdepth}
  &\deq \sup_{\hitprobvec \in [1/5, 1)^{\truncdepth}}
        \optrev_{\truncdepth}(\hitprobvec) .
  \label{eq:objective}
\end{align}
Here the unit bidder contributes $1$, bidder $\bidderidx$ is the first to hit
her cap with probability
$\missprod_{\bidderidx - 1} \cdot \hitprob_{\bidderidx}$, and the deterministic
bid $\certainbid_{\truncdepth}$ is collected when all $\truncdepth$ ordinary
triangular bidders miss.

\begin{theorem}
\label{thm:formula}
The tight ratio is the maximum of an infinite series over all sequences of
cap-hit probabilities in $[1/5, 1)$,
\begin{align}
  \tightratio
  = \max_{\hitprob_1, \hitprob_2, \ldots \in [1/5, 1)}
    \biggl\{1 + \sum_{\bidderidx = 1}^{\infty}
      \missprod_{\bidderidx - 1} \cdot \hitprob_{\bidderidx}
      \cdot \capval_{\bidderidx}\biggr\},
  \label{eq:series}
\end{align}
where \cref{eq:root} determines the caps $\capval_1 > \capval_2 > \cdots$
successively. Moreover, the depth-$\truncdepth$ suprema converge to this value,
$\tightratio = \lim_{\truncdepth \to \infty} \tightratio_{\truncdepth}$, and
for every integer $\truncdepth \ge 2$,
\begin{align*}
  0 \le \tightratio - \tightratio_{\truncdepth}
  \le \sqrt{5} \cdot \frac{2^{\truncdepth - 1}}{\truncdepth!} .
\end{align*}
\end{theorem}

Truncation changes the payoff only if all $\truncdepth$ bidders miss.
\Cref{subsec:proof-main} bounds this probability along the extremal sequence.
For every sequence it is at most $(4/5)^{\truncdepth}$, so the contribution of
the deterministic bid in \cref{eq:objective} vanishes as
$\truncdepth \to \infty$ and does not appear in \cref{eq:series}.
For $\gridsize$ divisible by five, a grid of mesh $1/\gridsize$ incurs an
additional loss of at most $25\sqrt{5}/\gridsize$, uniformly in $\truncdepth$
(\Cref{lem:sensitivity}).

\paragraph{From the unit bidder to bounded markets.}
To convert the market into $\truncdepth + 2$ bounded triangular bidders,
counting the deterministic bid as a degenerate triangular bidder, clip the unit
bidder at a finite level $\caplevel > \capval_1$. This leaves all payments
unchanged at reserves up to $\capval_1$, because the second-highest bid never
exceeds $\capval_1$, while every reserve above $\capval_1$ earns at most $1$.
Since all other virtual values are at most $\capval_1$, the equality case of
\Cref{lem:cap} for the unit bidder, together with \Cref{lem:cap-offers}, gives
\begin{align}
  \arrev = 1,
  \qquad
  \optrev = \eprrev = \spprev
  = \frac{\caplevel}{1 + \caplevel} \cdot \optrev_{\truncdepth}(\hitprobvec) .
  \label{eq:bounded}
\end{align}
\begin{example}
\label{ex:six}
Take $\truncdepth=4$ and
$(q_1,q_2,q_3,q_4)=(0.27,0.53,0.70,0.82)$,
with $q_5=1$ for the deterministic bid.
Substituting $t=1/p$ in \cref{eq:root} gives
\[
  \int_{1/v_j}^{1/v}
  \left(\sum_{i=0}^{j}\frac{a_i^2}{1+a_i t}\right)
  \prod_{i=0}^{j}\frac{1}{1+a_i t}\,\diff t
  = q_{j+1}v\rejectfunc_{\le j}(v).
\]
The integrand is convex as a sum of products of positive,
decreasing convex functions. Hence every midpoint sum gives
a lower bound on the integral. If this lower bound exceeds
the right-hand side at $v$, then $v<v_{j+1}$.
By \Cref{lem:root}, we may use the resulting lower bounds
on the caps in subsequent steps.
Substituting these bounds into \cref{eq:objective} gives
$\optrev_4(\hitprobvec)>2.1636$ (see the code repository).
Thus, for all sufficiently large $\caplevel$, \cref{eq:bounded}
gives a market of six bounded triangular bidders with
$\arrev=1$ and $\optrev>2.1636$.
\end{example}

\section{An Extremal Limiting Market}
\label{sec:extremal}
Call a market \emph{feasible} if it satisfies the \emph{reserve constraint}
$\arrev(\price) \le 1$ at every reserve $\price \ge 0$. A reserve constraint
\emph{binds} if it holds with equality and is \emph{slack} otherwise; in
particular, a cap binds if it earns revenue one as a common reserve.

This section shows that some feasible \emph{limiting} market attains
$\tightratio$, and it states the structure of that market. We call a feasible
limiting market \emph{extremal} if its objective value is $\tightratio$;
\Cref{subsec:rarely-win} defines limiting markets and their objective value.
Attainment matters
for the rest of the proof: with an exact maximizer, we no longer track
approximate maximizers across arbitrarily many bidders, and we can use exact
first-order variational arguments in \Cref{sec:local,sec:repeat}. Two obstacles
arise in passing to a limit.
\begin{itemize}
\item \emph{A single bidder can generate revenue at arbitrarily high prices.}
\Cref{lem:unit} concentrates the high-price odds into the unit bidder, using the
two auxiliary estimates in \Cref{lem:high-monopoly,lem:transfer}. The supremum
over finite regular
markets thereby reduces to markets with the unit bidder and finitely many
bounded ordinary bidders. In these markets, the uniform tail bound \cref{eq:tail}
on ordinary bids provides the tightness, in the sense of weak convergence, needed
to pass to limits.
\item \emph{Many bidders who individually win with vanishing probability can
collectively sustain competition.} \Cref{lem:attain} ranks the ordinary bidders
by their probability of submitting the highest ordinary bid, takes individual
limits for the top-ranked bidders, and captures the residual tail by a Poisson
process (\Cref{app:limit}).
\end{itemize}

\Cref{thm:extremal}, proved in \Cref{sec:local,sec:repeat}, says that in the
end no Poisson component remains: the extremal limiting market consists solely
of the unit bidder, a strictly positive deterministic bid, and a sequence of
triangular bidders whose caps strictly decrease to that bid and all bind.

\begin{theorem}
\label{thm:extremal}
There exists an extremal limiting market consisting of the unit bidder, a
deterministic bid $\certainbid > 0$, and an infinite sequence of
triangular bidders with caps $\capval_{\bidderidx}$ strictly decreasing to
$\certainbid$. Every finite cap $\capval_{\bidderidx}$ and the floor bid
$\certainbid$ earn expected revenue $1$ as common reserves. Ordered by
decreasing caps, the cap-hit probabilities satisfy
\begin{align*}
  \hitprob_1 > \frac{1}{5},
  \qquad
  \hitprob_2 > \frac{1}{3},
  \qquad
  1 - \hitprob_{\bidderidx}
  < \min\left\{\frac{1}{2},\, \frac{2}{\bidderidx}\right\}
  \qquad (\bidderidx \ge 3) .
\end{align*}
\end{theorem}

\subsection{Concentrating the high bids}
\label{subsec:concentrating}

\begin{lemma}
\label{lem:unit}
The supremum $\tightratio$ is unchanged if we restrict attention to feasible
markets that consist of the unit bidder and finitely many bounded regular
ordinary bidders. Every such market has $\arrev = 1$.
\end{lemma}
\begin{proof}
We introduce the unit bidder without lowering optimal revenue. Throughout
this proof, maxima of virtual values include the seller's outside option of zero.

\emph{Outline.} We select one bidder who earns a large revenue at a high price,
move the high-price odds of the other bidders to her as far as possible, and
finally raise her odds to one. A comparison of two bidders explains why this
concentration relaxes the reserve constraints. The rest of the proof shows that
the optimal revenue does not fall.

\emph{Comparing two bidders.} If a bidder's revenue curve
ends with a linear chord of slope $-\odds$ to $(1, 0)$, then at every price
below the bid at the left endpoint of this chord, which we call the chord join,
she accepts with probability $\odds / (\price + \odds)$, as a triangular bidder
with odds parameter $\odds$ does. We call $\odds$ the odds of her final
chord. Consider two bidders on their final chords with odds parameters $\odds$
and $\secondodds$. At any price $\price$ below both chord joins, the
probabilities of zero and two acceptances are
$p^2/[(p+a)(p+b)]$ and $ab/[(p+a)(p+b)]$, respectively.
Transferring odds from the smaller to the larger while holding
$\odds + \secondodds$ fixed decreases $\odds \cdot \secondodds$, so both the
sale probability and the probability that both bidders accept weakly
decrease, even conditionally on all other bids.

\emph{Two estimates.} By \Cref{subsec:polygonal} and \Cref{ex:six}, we may start
from a feasible
bounded polygonal market of optimal revenue $\optrev > 2.1636$ whose decreasing
revenue-curve segments are final chords to $(1, 0)$. We use two estimates for
such markets, proved in \Cref{app:existence}.
\begin{enumerate}
\item Some bidder earns monopoly revenue $\monrev > 0.70$ at a monopoly price
$\capval > 7/3$. The same calculation shows that in a feasible market containing
the unit bidder, the expected maximum virtual value of the ordinary bidders is
at most $1.31$ (\Cref{lem:high-monopoly}).
\item Suppose that a feasible market has $\optrev > 1$ and contains an unbounded
bidder with survival function $\secondodds / (\price + \secondodds)$ for
$0.70 \le \secondodds \le 1$. Then we can raise her odds $\secondodds$ to $1$
without decreasing $\optrev$ or violating feasibility, offsetting the higher
bids by clipping the highest virtual values of the other bidders
(\Cref{lem:transfer}).
\end{enumerate}

\emph{Bounding the optimal revenue.} Select a bidder as in the first
estimate. Among her rivals, index those with monopoly price above $v$
by $i$ and write $a_i$ for their final-chord odds. Write $\Pi$ for the
joint payoff function of the other rivals. By \Cref{cor:survival},
the latter group rejects $v$ with probability at most $v/\Pi(v)$.
Since each bidder $i$ is on her final chord at $v$ and $\Pi(v)\ge v$, the
probability that all rivals reject $v$ is at most
\begin{align*}
 \frac{v}{\Pi(v)}\cdot\prod_i\frac{v}{v+a_i}
 \le \frac{v}{\Pi(v)+\sum_i a_i}.
\end{align*}
The selected bidder accepts $v$ with probability $\monrev/v$. Hence reserve $v$
sells with probability at least
$1-(1-\monrev/v)\cdot v/(\Pi(v)+\sum_i a_i)$, and feasibility requires $v$ times
this probability to be at most one. Rearranging gives the \emph{posted-price
bound}
\begin{align}
 \Pi(v)-v+\sum_i a_i \le \frac{(1-\monrev)\cdot v}{v-1}.
 \label{eq:posted-price-bound}
\end{align}
Clip the group with payoff function $\Pi$ at $v$ and let
$\cappedmean\deq\widehat\Pi(0)$. By \Cref{lem:cap},
$\Pi(0)\le\cappedmean\cdot\Pi(v)/v$.
Each bidder $i$ contributes at most her monopoly revenue, which is at
most $a_i$. Thus
$\optrev\le \monrev+\sum_i a_i+\cappedmean\cdot\Pi(v)/v$.

\emph{Creating one unbounded bidder.} Replace the selected bidder by an
unbounded bidder with odds
$b\deq\min\{1,\monrev\cdot v/(v-\monrev)\}$, at most her original
final-chord odds. Since $\monrev\le1$, we have $b\ge\monrev>0.70$. Pool the odds
$\sum_i a_i$ in one triangular bidder at
$v$, then transfer as much as possible to the unbounded bidder up to
one. The unbounded and triangular bidders now have respective odds
\begin{align*}
 b'\deq\min\Bigl\{1,b+\sum_i a_i\Bigr\},
 \qquad a'\deq b+\sum_i a_i-b'.
\end{align*}
Omit the triangular bidder if $a'=0$. Since $\Pi(v)\ge v$ and
$\monrev\cdot v>1$, \cref{eq:posted-price-bound} gives
$\sum_i a_i\le (1-\monrev)\cdot v/(v-1)<1$.
Thus $b'\ge\max\{b,\sum_i a_i\}$. By the two-bidder comparison, pooling
and transferring odds cannot increase the probabilities of sale or
competition at any price up to $v$. Above $v$ only the unbounded bidder
can qualify, so all reserves remain feasible.

\emph{The optimal revenue does not decrease.} In the new market, the triangular
bidder and the clipped group have expected
maximum virtual value
$\newordmean \deq \capval \cdot (\spillodds + \cappedmean) / (\capval + \spillodds) \ge \cappedmean$,
and the optimal revenue is $\secondodds' + \newordmean$. If
$\secondodds' + \newordmean > 1$, the second estimate applies, because
$\secondodds'\ge\secondodds>0.70$. Raising $\secondodds'$ to $1$ then does not
decrease the optimal revenue and produces a
market with the unit bidder, whose ordinary bidders have expected maximum
virtual value at most $1.31$ by the first estimate. Hence
$\secondodds'+\newordmean\le2.31$, that is,
$\newordmean \le 2.31 - \secondodds'$. This
bound holds trivially if $\secondodds'+\newordmean\le1$. Now
$a'+b'=b+\sum_i a_i$
and $\cappedmean-\newordmean=a'\cdot(\newordmean-v)/v$, so
\begin{align*}
 \optrev-(b'+\newordmean)
 &\le \monrev-b+\frac{\Pi(v)-v}{v}\cdot\cappedmean+\frac{a'}{v}\cdot\newordmean\\
 &\le \monrev-b+\frac{1-\monrev}{v-1}\cdot\newordmean
 \le \monrev-b+\frac{1-\monrev}{v-1}\cdot(2.31-b)
 \le 0 .
\end{align*}
The second inequality uses $\cappedmean\le\newordmean$, $a'\le\sum_i a_i$ and
\cref{eq:posted-price-bound}. The last is equivalent to
\begin{align*}
 \monrev\cdot(v-1)+2.31\cdot(1-\monrev)
 \le\min\{v-\monrev,\,\monrev\cdot v\}=b\cdot(v-\monrev).
\end{align*}
This is where the two constants in the first estimate come from: the comparison
with $v-\monrev$ needs $v\ge2.31$, and the comparison with $\monrev\cdot v$ needs
$\monrev\ge2.31/3.31$, which is below $0.70$.

Thus the new market has optimal revenue at least $\optrev$. Finally, raising
$\secondodds'$ to $1$ via \Cref{lem:transfer} turns the unbounded bidder into
the unit bidder without decreasing the optimal revenue, and the presence of
the unit bidder forces $\arrev = 1$.
\end{proof}

\subsection{Bidders who rarely win}
\label{subsec:rarely-win}

\paragraph{A tail bound.}
In a feasible market containing the unit bidder, let $\survfunc(\price)$
denote the probability that at least one ordinary bid reaches $\price$. The
posted-price term in \cref{eq:ar} gives
\begin{align}
  \price \cdot \left(1 - \frac{\price}{1 + \price} \cdot \bigl(1 - \survfunc(\price)\bigr)\right)
  \le 1
  \qquad \Longrightarrow \qquad
  \price^2 \cdot \survfunc(\price) \le 1 .
  \label{eq:tail}
\end{align}
Consider a sequence of markets as in \Cref{lem:unit}, indexed by
$\numbidders$, whose optimal revenues converge to $\tightratio$. By
\cref{eq:tail}, the highest ordinary bids $\maxordbid_{\numbidders}$ form a
tight sequence, so along a subsequence they converge in distribution to a
random variable $\maxordbid$. Define the lower support endpoint
$\certainbid \deq \inf \supportop \maxordbid \in [0,1]$. It is at most one because
\cref{eq:tail} gives $\survfunc(\price)\le1/\price^2<1$ for every $\price>1$. For
each $p>d$,
the probability $\probability(M_n<p)$ that all ordinary bidders reject $p$
is bounded away from zero for all sufficiently large $n$.

\paragraph{Ranking the bidders.}
In market $n$, rank the ordinary bidders by decreasing probability of
submitting the highest ordinary bid, breaking ties by the fixed priority
order and padding with zero bids. The bidder of rank $i$ wins this
comparison with probability at most $1/i$ and certainly wins if she alone
reaches $p$. By independence,
\[
 (1-F_i^{(n)}(p))\,\probability(M_n<p)\le\frac1i,
 \qquad
 \sum_i (1-F_i^{(n)}(p))\le-\log\probability(M_n<p).
\]
Hence each bidder ranked beyond $\otheridx$ clears $\price$ with probability
$\bigO(1 / \otheridx)$, even though the sum of the acceptance probabilities of
these bidders need not vanish (it is at most $2 / \price^2$ for $\price \ge 2$
by \cref{eq:tail}).

\paragraph{Two Poisson counts.}
Taking limits of the individual top-ranked bidders leaves a residual aggregate
of bidders who rarely win, which we represent by a Poisson process. At each
price, this process must track two counts: the number of virtual values
reaching the price and the number of bids reaching it. These counts differ even
for a single triangular bidder. At a price $0 < \price \le \capval$, a
triangular bidder with cap $\capval$ and small cap-hit probability $\hitprob$
contributes $\hitprob$ in expectation to the first count, but approximately
$\hitprob \cdot \capval / \price$ to the second. For example, take
$\numbidders$ bidders with the same cap $\capval$ and cap-hit probability
$\virtprob/\numbidders$ each. As $\numbidders\to\infty$, the number of cap hits
converges to a Poisson variable with mean $\virtprob$, while the number of bids
reaching $\price$ converges to a Poisson variable with the larger mean
$\virtprob\cdot\capval/\price$. Accordingly, a nonnegative
measure $\poissonmeas$ on
caps above a deterministic bid $\certainbid$ generates, at every price
$\price > \certainbid$, Poisson counts of the virtual values and of the bids
reaching $\price$, with respective means $\poissonmeas([\price, \infty))$ and
$\price^{-1} \cdot \int_{[\price, \infty)} \capval \diff\poissonmeas(\capval)$.

\paragraph{Limiting markets.}
A \emph{limiting market} consists of this Poisson component, the unit bidder, a
deterministic bid $\certainbid$, and countably many regular ordinary bidders
with $\revcurve_{\bidderidx}(0) = 0$, which we call \emph{indexed bidders}; all
of these components are mutually independent. We require that, at every price
$\price > \certainbid$, the expected number of ordinary bids reaching $\price$
and the expected number of ordinary virtual values reaching $\price$ are both
finite. The revenue $\arrev(\price)$ at each reserve is defined by
\cref{eq:ar}, and the \emph{objective value} of the market is $1$ plus the
expected maximum of $\certainbid$ and all ordinary virtual values, including
those of the Poisson component. For a finite market consisting of the unit
bidder, a deterministic bid, and bounded ordinary bidders, the objective value
equals $\optrev$ by \cref{eq:virtual}.

\begin{lemma}
\label{lem:attain}
There exists an extremal limiting market, that is, a feasible limiting market
with objective value $\tightratio$.
Its deterministic bid $\certainbid$ can be chosen in $[0, 1]$ such that
$\arrev(\certainbid) = 1$ and the probability of no sale is strictly
positive at every $\price > \certainbid$. Every indexed bidder with a finite
upper endpoint above $\certainbid$ has an atom at that upper endpoint,
and after her last positive slope above $\certainbid$, her revenue curve
follows a linear chord to $(1, 0)$.
\end{lemma}

\Cref{app:limit} proves the lemma. It constructs a feasible limiting market with
objective value at least $\tightratio$. Conversely, any feasible limiting market can be approximated in objective
value by feasible finite markets, by truncating the indexed bidders and
replacing bins of Poisson caps by triangular bidders. Hence no feasible
limiting market has objective value above $\tightratio$.

\section{The Highest Remaining Bidder}
\label{sec:local}
This section derives local optimality conditions that restrict the highest-cap
bidder among those not yet identified. \Cref{sec:repeat} applies these
conditions repeatedly to classify the bidders of the extremal market one at a
time. Fix an extremal limiting market as in \Cref{lem:attain}.
Suppose we have identified the $\otheridx\ge0$ highest-cap ordinary
bidders as triangular. Call them and the unit bidder \emph{fixed}.
The \emph{remaining bidders} include the Poisson component and the
deterministic bid $\certainbid$.

\paragraph{Strategy.}
A fixed triangular bidder who misses her cap still participates in setting the
second-highest bid. Any change to the remaining bidders that raises virtual
surplus must therefore be checked against the reserve constraints at every
reserve between the floor bid and the highest remaining cap. We proceed as
follows.
\begin{itemize}
\item We choose the monetary unit to be a positive lower bound on the expected
maximum virtual value of the remaining bidders, and we measure how tight the
reserve constraints are by a normalized reserve excess $\normexcess$
(\Cref{subsec:miss}).
\item We clip the highest remaining bids. This lowers the expected payment above
the reserve at lower reserves, and we ask whether the resulting slack suffices
to scale up all remaining bids. \Cref{lem:scale} computes the \emph{scale
derivative}, the rate at which this scaling raises reserve revenue, and proves
that it is largest at the deterministic floor bid $\certainbid$
(\cref{eq:scale-id,eq:scale-bound}).
\item Comparing the scale derivative with the clipping bound \cref{eq:clip}
yields the optimality inequality \cref{eq:clip-lower} and rules out an unbounded
supremum of remaining bids (\Cref{subsec:trading}). \Cref{app:ties} rules out
ties between triangular bidders.
\item Two further perturbations, developed in \Cref{app:variations}, complement
clipping: splitting off the lowest positive slopes (\cref{eq:split-bound}) and
deleting a small probability mass at the highest remaining cap
(\cref{eq:delete-bound}).
\end{itemize}
\Cref{fig:moves} illustrates clipping, splitting, and deletion.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.05cm,y=2.7cm,font=\footnotesize,
  axis/.style={->,>=stealth,gray},
  old/.style={thin},
  new/.style={link,very thick},
  guide/.style={gray,densely dotted}]
  \draw[axis] (0,0) -- (1.12,0);
  \draw[axis] (0,0) -- (0,1.15);
  \draw[guide] (.3,.9) -- (.3,0);
  \draw[link,very thick] (0,0) -- node[sloped,below,black] {slope $\capval$} (.3,.9)
    -- node[sloped,above,black] {slope $-\odds$} (1,0);
  \node[below] at (.3,0) {$\vphantom{1}\hitprob$};
  \node[below] at (1,0) {$1$};
  \node at (.53,-.36) {(a) Triangular bidder};
  \begin{scope}[xshift=4.03cm]
    \draw[axis] (0,0) -- (1.12,0);
    \draw[axis] (0,0) -- (0,1.15);
    \draw[old] (0,0) -- (.22,.66) -- (.55,.99) -- (1,0);
    \draw[new] (0,0) -- (.3667,.8067) -- (.55,.99) -- (1,0);
    \node[left] at (.14,.48) {$\topcap$};
    \node[right] at (.2,.4) {$\topcap-\dispstep$};
    \node[above] at (.36,.86) {$\rightslope$};
    \node[below] at (1,0) {$1$};
    \node at (.53,-.36) {(b) Clip};
  \end{scope}
  \begin{scope}[xshift=8.06cm]
    \draw[axis] (0,0) -- (1.12,0);
    \draw[axis] (0,0) -- (0,1.15);
    \draw[old] (0,0) -- (.22,.66) -- (.55,.99) -- (1,0);
    \draw[guide] (.4,.84) -- (1,.84);
    \draw[very thick,dashed] (0,0) -- (.22,.66) -- (.4,.84) -- (1,0);
    \draw[new] (.4,.84) -- (.55,.99) -- (1,.84);
    \node[right] at (.2,.3) {retained};
    \node[above] at (.86,.97) {new bidder};
    \node[below] at (1,0) {$1$};
    \node at (.53,-.36) {(c) Split};
  \end{scope}
  \begin{scope}[xshift=12.09cm]
    \draw[axis] (0,0) -- (1.12,0);
    \draw[axis] (0,0) -- (0,1.15);
    \draw[old] (0,0) -- (.22,.66) -- (.55,.99) -- (1,0);
    \draw[guide] (.1,0) -- (.1,1.1);
    \draw[guide] (.1,.3) -- (1.08,.3);
    \draw[new] (.1,.3) -- (.22,.66) -- (.55,.99) -- (1,.3);
    \node[below] at (.1,0) {$\vphantom{1}\dispstep$};
    \node[below] at (1,0) {$1$};
    \node at (.53,-.36) {(d) Delete};
  \end{scope}
\end{tikzpicture}
\caption{Revenue curves. (a) A triangular bidder with cap $\capval$ and odds
$\odds$. (b)--(d) Three perturbations, exaggerated, of a top bidder with positive
slopes $\topcap$ and $\rightslope$. The thin curve is the original one. Clipping
lowers the highest slope. Splitting moves the lowest positive slopes to a new
bidder, whose curve starts at the point of the split. Deletion removes the
first $\dispstep$ quantiles and rescales the rest.}
\label{fig:moves}
\end{figure}

\subsection{Conditioning on a miss and reserve excess}
\label{subsec:miss}

\paragraph{The remaining objective.}
Let $\remmean$ denote the expected maximum of all remaining virtual values
(including $\certainbid$), and let $\topcap$ denote the supremum of all
remaining bids (including Poisson caps). With $\missprod_{\bidderidx}$ the joint
miss probability of the first $\bidderidx$ fixed triangular bidders, as in
\Cref{subsec:exact-ratio}, the limiting market's objective value in original
monetary units is
$1 + \sum_{\bidderidx = 1}^{\otheridx} \missprod_{\bidderidx - 1} \cdot \hitprob_{\bidderidx} \cdot \capval_{\bidderidx} + \missprod_{\otheridx} \cdot \remmean$.
Every fixed triangular bidder misses her cap with positive probability, so
$\missprod_{\otheridx} > 0$, and any feasible perturbation of the remaining
bidders that strictly increases $\remmean$ contradicts optimality.

For a given
remaining bidder, write $\rivalmax$ for the maximum virtual value among the
other remaining bidders. If that bidder is a triangular bidder with cap
$\topcap$, cap-hit probability $\hitprob$, and odds
$\odds = \topcap \cdot \hitprob / (1 - \hitprob)$, then
\begin{align}
  \remmean
  = \hitprob \cdot \topcap + (1 - \hitprob) \cdot \expectation[\rivalmax]
  = \frac{\topcap \cdot (\odds + \expectation[\rivalmax])}{\topcap + \odds} .
  \label{eq:miss-mean}
\end{align}
On a miss her virtual value is negative, yet her bid can still set the winner's
payment (\Cref{fig:tradeoff}). We therefore condition the objective on a miss
while retaining her \emph{unconditional} bid distribution in every reserve
constraint.

\paragraph{Units and fixed-bidder quantities.}
Choose a positive lower bound on $\remmean$, which we call the \emph{target}, and
use it as the monetary unit, so that $\remmean\ge1$ in the rescaled units. We
work with a lower bound because $\remmean$ is not known in advance. For the first
two ordinary bidders, the targets come from the bound $1.1636$ in \Cref{ex:six}.
From \Cref{subsec:subsequent} on, the target is $\remmean$ itself.

The unit bidder's odds $\odds_0$ now equal the reciprocal of the target. Since
the original reserve budget was one, $\odds_0$ is also the \emph{reserve budget}
in these units, that is, $\arrev(\price)\le\odds_0$ for every reserve $\price$.
For prices up to the lowest fixed cap, write
$\rejectfunc(\price)=\rejectfunc_{\le\otheridx}(\price)$ for the probability that
all fixed bidders reject $\price$. Let $\totalodds$ be their total odds,
$\expcount(\price)$ the expected number of them who qualify at $\price$, and
$\normreject$ their rejection probability relative to that at price one:
\begin{align*}
  \totalodds \deq \sum_{\bidderidx=0}^{\otheridx} \odds_{\bidderidx},
  \qquad
  \expcount(\price) \deq \sum_{\bidderidx=0}^{\otheridx}
    \frac{\odds_{\bidderidx}}{\price+\odds_{\bidderidx}},
  \qquad
  \expcount \deq \expcount(1),
  \qquad
  \normreject(\price) \deq \frac{\rejectfunc(\price)}{\rejectfunc(1)} .
\end{align*}
A subscript $\fixedsub$ restricts a quantity to the fixed bidders. For
instance, $\compexcess(\price) \deq \expectation[(\secondbid - \price)_+]$ is
the revenue from competition in the full market, and
$\compexcess_{\fixedsub}(\price)$ counts only the competition among the fixed
bidders.

\paragraph{Replacing the remaining bidders by a deterministic bid.}
To measure how tight the reserve constraints are, we compare the remaining
bidders with a single deterministic bid. When $\remmean=1$, replacing them by a
deterministic bid of one preserves the objective but can violate the reserve
budget. A deterministic bid $\price$ yields
$\price+\compexcess_{\fixedsub}(\price)$ at reserve $\price$. We normalize its
excess over the budget, and the slack that the fixed bidders alone leave, by
$\rejectfunc(1)$, and call $\normexcess$ the \emph{reserve excess}:
\begin{align*}
  \excessfunc_{\fixedsub}(\price)
  &\deq \frac{\price + \compexcess_{\fixedsub}(\price) - \odds_0}{\rejectfunc(1)},
  & \normexcess
  &\deq \excessfunc_{\fixedsub}(1),
  & \slackfunc(\price)
  &\deq \frac{\odds_0-\arrev_{\fixedsub}(\price)}{\rejectfunc(1)}
   = \price \cdot \normreject(\price) - \excessfunc_{\fixedsub}(\price) .
\end{align*}
If $\normexcess\le0$, the deterministic bid of one is feasible. If
$\normexcess>0$, it is not, and $\normexcess$ bounds from below how often all
remaining bids must fall short of one. Indeed, at reserve $1$ the expected
payment above the reserve is at least $\compexcess_{\fixedsub}(1)$, so
feasibility requires a probability of no sale of at least
$1+\compexcess_{\fixedsub}(1)-\odds_0=\rejectfunc(1)\cdot\normexcess$. By
independence,
$\probability(\text{all remaining bids are below }1)\ge\normexcess$.

\paragraph{How much the top cap can contribute.}
With only the fixed bidders present, the unused reserve budget at price
$\price$ is $\rejectfunc(1) \cdot \slackfunc(\price)$. Suppose that exactly one
remaining bidder bids the top cap $\topcap$ with positive probability, namely
$\hitprob$. She adds $\hitprob \cdot \topcap \cdot \rejectfunc(\topcap)$ to the
expected revenue at reserve $\topcap$, so feasibility requires
\begin{align}
  \topcontrib \deq \hitprob \cdot \topcap
  \le \topcontrib_* \deq \frac{\slackfunc(\topcap)}{\normreject(\topcap)} .
  \label{eq:allow}
\end{align}
We call $\topcontrib_*$ the \emph{cap allowance}.
Since $\odds_0-\arrev(\topcap)
=\rejectfunc(\topcap)\cdot(\topcontrib_*-\topcontrib)$,
the cap binds exactly when $\topcontrib=\topcontrib_*$.

\begin{example}
\label{ex:unit-fixed}
At the first step, the unit bidder is the only fixed bidder. Thus
$\totalodds=\odds_0$, and $\compexcess_{\fixedsub}=0$ because she has no fixed
rival. The definitions above become
\begin{align*}
  \expcount(\price) &= \frac{\odds_0}{\price+\odds_0}, &
  \normreject(\price) &= \frac{(1+\odds_0)\cdot\price}{\price+\odds_0}, &
  \excessfunc_{\fixedsub}(\price) &= (1+\odds_0)\cdot(\price-\odds_0), \\
  \normexcess &= 1-\odds_0^2, &
  \slackfunc(\price) &= \frac{(1+\odds_0)\cdot\odds_0^2}{\price+\odds_0}, &
  \topcontrib_* &= \frac{\odds_0^2}{\topcap} .
\end{align*}
The target exceeds the original reserve budget of one, so $\odds_0<1$ and
$\normexcess>0$. A deterministic bid equal to the target is therefore
infeasible. In original units, the constraint
$\topcontrib\le\topcontrib_*$ reads $\hitprob_1\cdot\capval_1^2\le1$. It binds at
$\capval_1=1/\sqrt{\hitprob_1}$, which is the first cap in
\Cref{subsec:recovering}.
\end{example}

\subsection{Trading competition for virtual surplus}
\label{subsec:trading}

Clipping high bids creates slack in the reserve constraints at lower reserves,
and scaling up all remaining bids uses this slack. Because the reserve
constraint must continue to hold at \emph{every} affected reserve, we need a
uniform bound on the scale derivative. \Cref{lem:scale} shows that it is largest
at the deterministic floor bid $\certainbid$.

For $\certainbid \le \price \le \topcap$, let $\fullzero(\price)$ and
$\fullone(\price)$ denote the probabilities of exactly zero and exactly one
qualifying bid in the full market, divided by $\rejectfunc(1)$. The full-market
counterparts of $\excessfunc_{\fixedsub}$ and $\slackfunc$ are
\begin{align*}
  \excessfunc(\price)
  &\deq \frac{\bigl(\price + \compexcess(\price) - \odds_0\bigr)_+}{\rejectfunc(1)},
  & \reserveslack(\price)
  &\deq \price \cdot \fullzero(\price) - \excessfunc(\price) .
\end{align*}
The reserve constraint binds at $\certainbid$, where a sale is
certain, so
$\certainbid + \compexcess(\certainbid) = \odds_0$. Since
$\price + \compexcess(\price)$ is nondecreasing, the positive part matters only
below $\certainbid$, where it makes $\excessfunc$ vanish. Hence
$\excessfunc(\certainbid) = 0$,
$\excessfunc' = \fullzero + \fullone$ almost everywhere, and
$\reserveslack(\price) = (\odds_0 - \arrev(\price)) / \rejectfunc(1)\ge0$ is
the normalized slack in the reserve constraint at $\price$.

\paragraph{The scale coefficient.}
Our bound on the scale derivative uses the function
\begin{align*}
  \scalecoeff(\price)
  \deq (\price + \totalodds) \cdot \normreject(\price)
        - \bigl(1 + \expcount(\price)\bigr) \cdot \excessfunc_{\fixedsub}(\price),
\end{align*}
which depends only on the fixed bidders. It weighs two effects of scaling up the
remaining bids together with a reserve $\price$. If the remaining bidders bid
$\price$ for sure, the expected payment would rise at the normalized rate
$\price\cdot\excessfunc_{\fixedsub}'(\price)
=(\price+\totalodds)\cdot\normreject(\price)$, the first term. However, no sale
occurs with positive probability. The resulting normalized loss
$\price\cdot\fullzero(\price)$ is at least
$\excessfunc(\price)\ge\excessfunc_{\fixedsub}(\price)$ by feasibility, and it
grows at the relative rate $1+\expcount(\price)$. This gives the second term.
In \Cref{ex:unit-fixed}, $\scalecoeff(1)=2\cdot\odds_0^2$. For prices below the
lowest fixed cap, \cref{eq:derivative} and
$\price\cdot\normreject'(\price)=\expcount(\price)\cdot\normreject(\price)$ give
\begin{align}
  \scalecoeff(\price)
  = \bigl(1 + \expcount(\price)\bigr) \cdot \slackfunc(\price)
    - \price \cdot \slackfunc'(\price),
  \qquad
  -\scalecoeff'(\price)
  = \frac{\totalodds \cdot \normreject(\price)}{\price}
    + \expcount'(\price) \cdot \excessfunc_{\fixedsub}(\price) .
  \label{eq:scale-coeff}
\end{align}

We apply \Cref{lem:scale} only when $\normexcess > 0$. Then
$\certainbid < 1 < \topcap$. Indeed, all remaining bids, including $\certainbid$,
lie below one with probability at least $\normexcess>0$, so $\certainbid<1$. If
$\topcap\le1$, the maximum remaining virtual value would be at most one and
sometimes smaller, contradicting $\remmean\ge1$.

\begin{lemma}
\label{lem:scale}
Scale all remaining bids and a reserve $\testres \in [\certainbid, \topcap]$ by
a factor $\scalefactor > 0$, holding all fixed bids unchanged. Let
$\scaleder_{\testres}$ denote the scale derivative, that is, the derivative of
expected reserve revenue divided by $\rejectfunc(1)$ at $\scalefactor = 1$
(taking the left derivative when $\testres$ coincides with a fixed cap). Then
\begin{align}
  \scaleder_{\testres}
  = \scalecoeff(\topcap)
     - \bigl(1 + \expcount(\testres)\bigr) \cdot \reserveslack(\testres)
     + \int_{\testres}^{\topcap}
       \left[\frac{\totalodds \cdot \fullzero(\price)}{\price}
             + \expcount'(\price) \cdot \excessfunc(\price)\right] \diff\price .
  \label{eq:scale-id}
\end{align}
If $\normexcess>0$, then also
\begin{align}
  \scaleder_{\testres}
  \le \scaleder_{\certainbid}
   \le \scalecoeff(1)
   = \totalodds + 1 - (1 + \expcount) \cdot \normexcess .
  \label{eq:scale-bound}
\end{align}
\end{lemma}
\begin{proof}
\emph{The identity.}
As in \Cref{sec:preliminaries}, let $\survfunc(\price)$ and
$\survtwo(\price)$ denote the probabilities that
at least one and at least two remaining bids reach $\price$, respectively.
The remaining bidders add to the revenue at reserve $\testres$ in two ways.
First, they create a sale at the reserve when all fixed bidders reject it and at
least one remaining bidder accepts it. Second, they raise the second-highest bid
above a price $\price>\testres$ in two disjoint
cases: either exactly one fixed bidder qualifies and at least one remaining
bidder qualifies, or no fixed bidder qualifies and at least two remaining
bidders do. Exactly one fixed bidder qualifies at $\price$ with probability
$\totalodds\cdot\rejectfunc(\price)/\price$. The normalized difference between
the reserve revenue and the
budget $\odds_0$ at the scaled reserve $\scalefactor \cdot \testres$ is
therefore
\begin{align}
  -\slackfunc(\scalefactor \cdot \testres)
  + \scalefactor \cdot \testres \cdot \normreject(\scalefactor \cdot \testres)
    \cdot \survfunc(\testres)
  + \scalefactor \cdot \int_{\testres}^{\topcap}
    \normreject(\scalefactor \cdot \price) \cdot
    \left[\frac{\totalodds \cdot \survfunc(\price)}{\scalefactor \cdot \price}
          + \survtwo(\price)\right] \diff\price .
  \label{eq:scaled-revenue}
\end{align}
Differentiating at $\scalefactor=1$ and collecting terms by means of
\cref{eq:scale-coeff} gives \cref{eq:scale-id}. \Cref{app:scale-identity} carries
out this calculation and shows that the first-order expansion in $\scalefactor$ is
uniform over $\testres$.

\emph{The floor bid is the worst reserve.}
Above $\certainbid$, feasibility gives
$\excessfunc(\price) \le \price \cdot \fullzero(\price)$ with $\fullzero(\price)>0$.
Since $\expcount'\le0$ and
$-\price^2 \cdot \expcount'(\price)
=\sum_{\bidderidx}\odds_{\bidderidx}\cdot\price^2/(\price+\odds_{\bidderidx})^2
< \totalodds$, the
integrand in \cref{eq:scale-id} is at least
$[\totalodds+\price^2\cdot\expcount'(\price)]\cdot\fullzero(\price)/\price>0$.
Lowering $\testres$ to $\certainbid$ thus enlarges the integral. It also removes
the nonnegative slack term, so
$\scaleder_{\testres} \le \scaleder_{\certainbid}$. Intuitively, a sale is
certain at the floor bid, so scaling up raises the payment there without
increasing any loss from an unsold item.

\emph{Bounding the scale derivative at the floor bid.}
The payoff function of the remaining bidders satisfies
$\payofffunc(\intprice)\ge\payofffunc(\certainbid)=\remmean\ge1$ for
$\intprice\ge\certainbid$. Hence \cref{eq:survival-bound} gives
$\int_{\intprice}^{\topcap} \survfunc(\price) \diff\price / \price \ge \log(1 / \intprice)$
for every $\certainbid < \intprice < 1$. Because $\normreject$ is increasing,
integration by parts turns this into
$\int_{\certainbid}^{\topcap} \normreject(\price) \cdot \survfunc(\price) \diff\price / \price
\ge \int_{\certainbid}^{1} \normreject(\price) \diff\price / \price$.
Set $\testres=\certainbid$ in \cref{eq:scale-id}, where the slack term vanishes,
and substitute $\fullzero = \normreject \cdot (1 - \survfunc)$. By the last
bound, the terms with $\normreject$ contribute at most their integral over
$[1,\topcap]$. In the other term $\expcount'\le0$, and
$\excessfunc \ge 0$ below $1$ and $\excessfunc \ge \excessfunc_{\fixedsub}$
above $1$. Therefore
\begin{align*}
  \scaleder_{\certainbid}
  \le \scalecoeff(\topcap)
    + \int_{1}^{\topcap}
      \left[\frac{\totalodds \cdot \normreject(\price)}{\price}
            + \expcount'(\price) \cdot \excessfunc_{\fixedsub}(\price)\right]
      \diff\price
  = \scalecoeff(1),
\end{align*}
where the equality integrates the second identity in \cref{eq:scale-coeff}. The
value of $\scalecoeff(1)$ in \cref{eq:scale-bound} follows from
$\normreject(1)=1$ and $\excessfunc_{\fixedsub}(1)=\normexcess$.
\end{proof}

\paragraph{Clipping the top.}
We now compare two rates. Clip all remaining bids at a price $\caplevel$ slightly
below $\topcap$ and write
$\clipint \deq \int_{\caplevel}^{\topcap} \survfunc(\price) \diff\price/\price$.
Clipping keeps at least the fraction $\eulernum^{-\clipint}$ of $\remmean$ and saves
about $\totalodds\cdot\normreject(\topcap)\cdot\clipint$ of normalized reserve
revenue. Scaling up by $\eulernum^{\scalefactor\cdot\clipint}$ then adds at most
about $\scalefactor\cdot\scaleder_{\certainbid}\cdot\clipint$. If
$\totalodds\cdot\normreject(\topcap)>\scaleder_{\certainbid}$, the seller can afford
a rate $\scalefactor>1$ and gains, which is impossible in an extremal market.

To make this precise, let $\certainbid < \caplevel < \topcap$. \Cref{lem:cap} and
\cref{eq:survival-bound} extend to limiting markets (\Cref{lem:limit-clip}). Since
$\payofffunc(\certainbid) = \remmean$ for the remaining bidders, they yield
\begin{align}
  \widehat{\remmean}
  \ge \frac{\caplevel}{\payofffunc(\caplevel)} \cdot \remmean
  \ge \remmean \cdot \eulernum^{-\clipint},
  \label{eq:clip}
\end{align}
because $\payofffunc(\topcap) = \topcap$ for finite $\topcap$ and
$\payofffunc(\intprice) / \intprice \to 1$ as $\intprice \to \infty$. At every
reserve $\price \le \caplevel$, the number of acceptances at $\price$ is
unchanged, while above $\caplevel$ a single qualifying fixed bidder no longer
competes with any remaining bid. Clipping therefore lowers the normalized
revenue at every reserve $\price \le \caplevel$ by at least
$\totalodds \cdot \int_{\caplevel}^{\topcap} \normreject(\price) \cdot \survfunc(\price) \diff\price / \price \ge \totalodds \cdot \normreject(\caplevel) \cdot \clipint$.
As $\caplevel\uparrow \topcap$, this saving is at least
$(\totalodds\cdot\normreject(\topcap)-\littleo(1))\cdot\clipint$, where we take
the left limit if $\topcap$ coincides with a fixed cap.

\paragraph{Clipping against scaling.}
We claim that
\begin{align}
  \totalodds\cdot\normreject(\topcap)
  \le \scaleder_{\certainbid} \le \scalecoeff(1),
  \label{eq:clip-lower}
\end{align}
whether or not
$\topcap$ is \emph{attained}, that is, some remaining bidder bids $\topcap$ with
positive probability. The second inequality is \cref{eq:scale-bound}. Suppose
that the first fails. Choose a rate $\scalefactor > 1$
with $\scalefactor \cdot \scaleder_{\certainbid} <
\totalodds\cdot\normreject(\topcap)$ and, if
$\topcap$ is finite, also with $\scalefactor \cdot \survfunc(\topcap) < 1$. This
is possible because all remaining bidders reject $\topcap > \certainbid$ with
positive probability. Scale the clipped bids by
$\exp(\scalefactor \cdot \clipint)$. We check the reserve constraints and then
the objective.
\begin{itemize}
\item \emph{Affected reserves.} By \cref{eq:scale-bound}, the scaling adds at
most $(\scalefactor \cdot \scaleder_{\certainbid} + \littleo(1)) \cdot \clipint$
to the normalized revenue, uniformly across these reserves, because clipping
changes the scale derivative only by a vanishing tail integral. The clipping
saving covers this added reserve revenue.
\item \emph{Other reserves.} For finite $\topcap$ we have
$\clipint \le \survfunc(\caplevel) \cdot \log(\topcap / \caplevel)$. As
$\caplevel \uparrow \topcap$,
$\survfunc(\caplevel) \to \survfunc(\topcap)$, because only finitely many bids
exceed each price above $\certainbid$ almost surely. Hence
$\scalefactor \cdot \clipint < \log(\topcap / \caplevel)$ for $\caplevel$ close
to $\topcap$, so
the rescaled cap remains below $\topcap$. Reserves above the new cap encounter
only fixed bidders, while reserves below the rescaled deterministic bid are
dominated by it.
\item \emph{Objective.} By \cref{eq:clip}, the resulting expected maximum virtual
value is at least
$\remmean \cdot \exp((\scalefactor - 1) \cdot \clipint) > \remmean$,
contradicting optimality.
\end{itemize}

\emph{The supremum is finite.} If $\topcap=\infty$, only the unit bidder is fixed.
Take the ordinary
expected maximum virtual value $\tightratio-1>1$ (\Cref{ex:six}) as the
target, so that $\totalodds=\odds_0<1$ and $\normexcess>0$. By
\Cref{ex:unit-fixed}, $\normreject(\price)\to1+\totalodds$ as
$\price\to\infty$, so \cref{eq:clip-lower} would give
$\totalodds\cdot(1+\totalodds)\le\scalecoeff(1)=2\cdot\totalodds^2$,
which fails for $\totalodds<1$.

For finite $\topcap$, the same example shows what \cref{eq:clip-lower} means. It
becomes $(1-\odds_0)\cdot\topcap\le2\cdot\odds_0^2$. With the target
$\tightratio-1$, this reads $\capval_1\le2/(\tightratio-2)<12.3$ in original units.
A higher first cap would add too much competition for the virtual surplus that it
brings.

\paragraph{An attained cap.}
A finite supremum $\topcap$ that is not attained is excluded later, together with
nontriangular bidders, by the deletion argument of \Cref{app:delete}
(\Cref{app:second-slope,subsec:shape-proof}).

Now suppose that $\topcap$ is attained, counting any Poisson atom at $\topcap$
as a triangular bidder (\Cref{lem:limit-finite}). At each preceding step of \Cref{sec:repeat},
all bidders attaining the top cap were triangular, so only one attained
it (\Cref{app:ties}). Thus $\topcap$ lies strictly below every fixed cap,
leaving room to scale up the remaining bids.

Suppose that a nontriangular bidder $\bidderidx$ attains $\topcap$. By
\Cref{lem:limit-endpoints}, her revenue curve has slope $\topcap$ up to some quantile
$\hitprob > 0$ and right-hand slope $\rightslope \in [\certainbid, \topcap)$
there. For the maximum virtual value $\rivalmax \le \topcap$ of the other
remaining bidders, we claim that
\begin{align}
  \frac{\expectation\bigl[(\rivalmax - \rightslope)_+\bigr]}{\topcap - \rightslope}
  \ge \frac{\clipratio}{\topcap},
  \qquad
  \clipratio \deq \frac{\totalodds\cdot\normreject(\topcap)}{\scalecoeff(1)} .
  \label{eq:clip-nontri}
\end{align}
That is, the other remaining bidders must supply enough virtual surplus above
$\rightslope$. Otherwise bidder $\bidderidx$ could be clipped alone at almost no
loss.

To prove the claim, define
$\slopekernel_{\rightslope}(\rivalmax) \deq (\rivalmax - \rightslope)_+ / (\topcap - \rightslope)$.
Clip only bidder $\bidderidx$, at $\topcap - \dispstep$ for a small
$\dispstep > 0$, and then scale up all remaining bids.
\begin{itemize}
\item \emph{Virtual surplus.} If $\rivalmax = \topcap$, clipping leaves the
maximum virtual value unchanged. Otherwise, its conditional expectation falls by
$\hitprob \cdot \slopekernel_{\rightslope}(\rivalmax) \cdot \dispstep + \littleo(\dispstep)$.
To see this, note that against an outside value $\rivalmax$, bidder $\bidderidx$
adds
$\max_{\intprice}\{\revcurve_{\bidderidx}(\intprice) - \rivalmax \cdot \intprice\}$.
The clipped curve joins the original one at quantile
$\hitprob + \hitprob \cdot \dispstep / (\topcap - \rightslope) + \littleo(\dispstep)$.
For $\rightslope<\rivalmax<\topcap$, the maximizer moves from $\hitprob$ to this
join, and the maximum falls from $\hitprob\cdot(\topcap-\rivalmax)$ to
$(\topcap-\dispstep-\rivalmax)\cdot(\hitprob+\hitprob\cdot\dispstep/(\topcap-\rightslope))+\littleo(\dispstep)
=\hitprob\cdot(\topcap-\rivalmax)-\hitprob\cdot\slopekernel_{\rightslope}(\rivalmax)\cdot\dispstep+\littleo(\dispstep)$.
For
$\rivalmax < \rightslope$, a maximizer beyond the join persists, and for
$\rivalmax = \rightslope$ the join suffices to first order. Every pointwise loss
is at most $\dispstep$, so we may average over $\rivalmax$.
\item \emph{Reserves through $\topcap - \dispstep$.} At every price in
$(\topcap - \dispstep, \topcap]$, clipping removes an acceptance that has
probability at least $\hitprob$ and that creates competition when exactly one
fixed bidder and no other remaining bidder accepts. As $p\uparrow B$, the other remaining bidders' joint rejection probability
tends to $\probability(W<B)$ by local finiteness above $d$ and the
coincidence of bid and virtual hits at $B$. The normalized revenue
therefore falls by at least
$\hitprob \cdot \probability(\rivalmax < \topcap) \cdot \totalodds\cdot\normreject(\topcap) \cdot \dispstep / \topcap + \littleo(\dispstep)$.
By \cref{eq:scale-bound}, this saving covers any upward scaling rate per unit of
$\dispstep$ below
$\hitprob \cdot \probability(\rivalmax < \topcap) \cdot \totalodds\cdot\normreject(\topcap) / (\topcap \cdot \scaleder_{\certainbid})$.
\item \emph{Higher reserves.} Losing her acceptance lowers the posted-price
revenue by an amount bounded away from zero, because all other bidders reject
$\topcap$ with positive probability. The scaling adds only $\bigO(\dispstep)$.
\end{itemize}
By optimality, the loss of virtual surplus must cover the gain from every such
scaling rate. Since $\remmean \ge 1$ and
$\scaleder_{\certainbid} \le \scalecoeff(1)$, this gives
$\expectation[\slopekernel_{\rightslope}(\rivalmax) \cdot \indicator_{\{\rivalmax < \topcap\}}]
\ge \probability(\rivalmax < \topcap) \cdot \clipratio / \topcap$. If
$\rivalmax = \topcap$, then
$\slopekernel_{\rightslope}(\rivalmax) = 1 > \clipratio / \topcap$, since
\cref{eq:clip-lower} gives $\clipratio \le 1 < \topcap$. Adding the two cases
proves \cref{eq:clip-nontri}.

\paragraph{Two further comparisons.}
For a nontriangular bidder, \cref{eq:clip-nontri} does not bound the
probability mass at $\topcap$. Two
additional local comparisons close this gap.

\emph{Splitting.} Splitting off the lowest
positive slopes above $\certainbid$ into a separate independent bidder
preserves the distribution of the maximum virtual value. It lowers the top
bidder's odds, which reduces competition, while the new bidder adds reserve
revenue. If the reduction were larger, the seller could afford a strictly better
market. \Cref{app:split} makes this comparison precise and derives
\cref{eq:split-bound}, which implies
$\hitprob \cdot (\topcap - \rightslope) \le \rightslope^2 / \totalodds$ and
hence $\hitprob \cdot \topcap \le \rightslope + \rightslope^2 / \totalodds$.
Thus a small right slope $\rightslope$ tightly limits the revenue from bids at
$\topcap$.

\emph{Deletion.} Deleting a small fraction of the probability mass at
$\topcap$ lowers the expected payment above the reserve at lower reserves.
Optimality requires that the gain from the upward rescaling this permits not
exceed the loss from the deletion, which yields \cref{eq:delete-bound} in
\Cref{app:delete}.

\emph{How the comparisons combine.} If $\rightslope$ is small, splitting keeps the
top bidder's contribution small, so the other remaining bidders supply almost all
of the target. If $\rightslope$ is large, clipping makes
$\expectation[\max\{\rightslope,\rivalmax\}]$ large. In both cases the others bid
high often, so deleting some of the mass at $\topcap$ saves much
competition at a small loss of virtual surplus. \Cref{lem:triangularity} combines the
three comparisons into one inequality. \Cref{sec:repeat} uses it, together with
the two-sided bounds on $\normexcess$, to rule out any second positive slope above
$\certainbid$.

\section{Inductive Characterization of Binding Caps}
\label{sec:repeat}
A higher cap can raise virtual surplus even as it increases competition at lower
reserves. To decide when raising a slack cap is profitable, we track the
normalized reserve excess $\normexcess$ of \Cref{sec:local} after each miss.
This completes the structural classification of the extremal limiting market
and proves our main theorems. It also shows that seller indifference across caps
is not an isolated feature of finite examples but a necessary condition at every
step of an extremal limiting market.

\paragraph{Two thresholds.}
\Cref{eq:next} describes how $\normexcess$ changes after a miss. We bound the
scaled excess $\scaledexcess = \totalodds \cdot \normexcess$ between two explicit
thresholds.
\begin{itemize}
\item \emph{Above the upper threshold} $\upperthresh(\totalodds, \expcount)$,
the \emph{violation}, that is, the amount by which $\normexcess$ exceeds its
bound, grows upon conditioning on a miss (\cref{eq:propagate}, proved in
\Cref{app:propagate}). Repeating this step contradicts \cref{eq:clip-lower}.
\item \emph{Below the lower threshold} $\lowerthresh(\totalodds, \expcount)$, we
replace the remaining bidders by a sequence of feasible triangular bidders
chosen for this comparison, which we call \emph{trial triangular bidders}
(\cref{eq:trial-body}, proved in \Cref{app:trial}). This eventually drives
$\scaledexcess$ negative and allows a strictly higher deterministic bid.
\item \emph{Between the two thresholds}, the local comparisons of
\Cref{sec:local} force every successive bidder to be triangular with a binding
cap (\Cref{app:second-slope,app:first-two,app:binding}). We call the argument that
excludes a nontriangular highest remaining bidder the \emph{triangularity test}.
\end{itemize}
The constants in the two thresholds have no separate meaning. They are chosen so
that the one-step comparisons below hold for all admissible $\totalodds$ and
$\expcount$.

\Cref{lem:uniform} establishes the upper threshold. \Cref{lem:first-two}
identifies the first two ordinary bidders as triangular bidders with binding
caps and establishes the numerical upper bound $\tightratio < 2.164$.
\Cref{lem:force} proves by induction that every subsequent ordinary bidder is
triangular, has a binding cap, and misses it with rapidly shrinking probability.
The resulting bound $1 - \hitprob_{\bidderidx} < 2 / \bidderidx$ for
$\bidderidx \ge 3$ directly delivers the factorial truncation error in
\Cref{thm:formula}. \Cref{subsec:proof-main} combines these results to prove
\Cref{thm:extremal,thm:formula,thm:main}.

\subsection{Tracking reserve excess across misses}
\label{subsec:remaining-target}

Suppose the highest remaining bidder is a triangular bidder at cap
$\topcap > 1$ contributing $\topcontrib = \hitprob \cdot \topcap < 1$. When
$\normexcess>0$, feasibility guarantees this last inequality: $\slackfunc$ is
nonincreasing and $\normreject$ is increasing, so \cref{eq:allow} gives
$\topcontrib\le\topcontrib_*\le\slackfunc(1)=1-\normexcess$. Write
$\missprob \deq 1 - \hitprob$ for her miss probability. By
\cref{eq:miss-mean}, conditioning on a miss leaves a remaining target mean of
\begin{align}
  \nextmean
  \deq \frac{1 - \topcontrib}{\missprob}
  = 1 - \odds \cdot \left(1 - \frac{1}{\topcap}\right),
  \qquad
  \frac{\odds}{\nextmean + \odds} = \topcontrib .
  \label{eq:target}
\end{align}
That is, the remaining bidders have expected maximum virtual value at least
$1$ precisely when the other remaining bidders have expected maximum virtual
value at least $\nextmean$. When the true remaining mean is the monetary unit,
$\nextmean = \expectation[\rivalmax]$, and the triangular bidder's contribution
$\topcontrib$ to the old target equals her probability of accepting the new
target price $\nextmean$.

\paragraph{Updating the fixed bidders.}
Move this bidder into the fixed group and divide prices by $\nextmean$. A
superscript $+$ marks the updated quantities. At price one, the expected number
of qualifying bids is now $\expcount(\nextmean)$ from the old group plus
$\topcontrib$ from the new bidder. Thus
\begin{align}
  \totalodds^+ &= \frac{\totalodds + \odds}{\nextmean},
  \qquad
  \expcount^+ = \expcount(\nextmean) + \topcontrib \ge \expcount + \topcontrib, \notag \\
  \normexcess^+
  &= \frac{\excessfunc_{\fixedsub}(\nextmean)
           + \totalodds \cdot \odds \cdot \int_{\nextmean}^{\topcap}
             \normreject(\price) \cdot \frac{\diff\price}{\price \cdot (\price + \odds)}}
          {\nextmean \cdot (1 - \topcontrib) \cdot \normreject(\nextmean)} .
  \label{eq:next}
\end{align}
The integral counts the extra competition from the new bidder: at a price
$\price \in [\nextmean, \topcap]$, she accepts with probability
$\odds / (\price + \odds)$, and exactly one old fixed bidder accepts with
probability $\totalodds \cdot \rejectfunc(\price) / \price$. The new rejection
probability is
$\rejectfunc^+(1) = (1 - \topcontrib) \cdot \rejectfunc(\nextmean)$, which
explains the denominator
$\nextmean \cdot \rejectfunc^+(1) / \rejectfunc(1)$.

A miss thus has two opposing effects. The target falls from one to $\nextmean$,
which relaxes the reserve constraint, since
$\excessfunc_{\fixedsub}(\nextmean)<\excessfunc_{\fixedsub}(1)=\normexcess$. The bidder who
missed still bids, which adds competition. The two thresholds above compare these
effects.

\paragraph{An upper bound on the scaled excess.}
Define the scaled reserve excess $\scaledexcess \deq \totalodds \cdot \normexcess$.
We bound $\scaledexcess$ in terms of the total odds $\totalodds$ of the fixed
bidders and their expected number $\expcount$ of acceptances at price $1$; if
the bound fails, the excess over the threshold grows after every miss.

\begin{lemma}
\label{lem:uniform}
In an extremal limiting market, if $\totalodds \ge 1.4$, $\expcount \ge 0.8$,
and $\totalodds - \expcount \ge 0.6$, then
\begin{align*}
  \scaledexcess
  < \upperthresh(\totalodds, \expcount)
  \deq \left(1 + \frac{4.5 \cdot \expcount}{\totalodds + 1.8 \cdot \expcount}
             + \frac{1.7}{\totalodds}\right)^{-1} .
\end{align*}
\end{lemma}
\begin{proof}
Set $\excessbound(\totalodds, \expcount) \deq \upperthresh(\totalodds, \expcount) / \totalodds$
and suppose for contradiction that
$\normexcess \ge \excessbound(\totalodds, \expcount)$. We show that the
violation persists and grows after every miss, and that this is impossible.

\emph{One step.} The three local
comparisons of \Cref{sec:local} (clipping, splitting, and deletion) then force the
highest remaining bidder to be triangular (\Cref{app:second-slope}). Moreover,
her contribution $\topcontrib$ is uniformly bounded away from zero, and
\begin{align}
  \normexcess - \excessbound(\totalodds, \expcount)
  < \nextmean \cdot (1 - \topcontrib) \cdot \normreject(\nextmean)
    \cdot \bigl[\normexcess^+ - \excessbound(\totalodds^+, \expcount^+)\bigr],
  \label{eq:propagate}
\end{align}
which \Cref{app:propagate} proves by bounding the integral in \cref{eq:next}.
Since $\nextmean\le1$ and $\normreject(\nextmean)\le\normreject(1)=1$, the prefactor
$\nextmean \cdot (1 - \topcontrib) \cdot \normreject(\nextmean)$ lies in
$(0, 1]$. Hence every miss strictly increases the violation
$\normexcess - \excessbound(\totalodds, \expcount)$.

\emph{Iteration.} The hypotheses on
$\totalodds$, $\expcount$, and $\totalodds - \expcount$ persist because old
odds increase upon rescaling by $\nextmean < 1$ and the map
$\odds \mapsto \odds - \odds / (1 + \odds)$ is increasing, while the new
bidder increases $\expcount$ by at least $\topcontrib$ at every step. The argument therefore repeats
indefinitely, and $\expcount \to \infty$. Yet \cref{eq:clip-lower} implies
$\totalodds \le \totalodds \cdot \normreject(\topcap) \le \totalodds + 1 - (1 + \expcount) \cdot \normexcess$,
forcing $\normexcess \le 1 / (1 + \expcount) \to 0$. This is a contradiction,
because $\normexcess$ exceeds the violation, which is positive after the first miss
and increases from then on.
\end{proof}

\subsection{The first two bidders}
\label{subsec:first-two}

The first two ordinary bidders require a dedicated analysis because
\Cref{lem:uniform} need not apply to them. It requires $\totalodds\ge1.4$, but with
only the unit bidder fixed, $\totalodds\le1/1.1636<0.86$, and after one miss its
hypotheses can still fail. In exchange, every quantity in the analysis depends on
at most four parameters.

\begin{lemma}
\label{lem:first-two}
In an extremal limiting market, the two highest-cap ordinary bidders are
triangular bidders with binding caps and cap-hit probabilities
$\hitprob_1 > 1/5$ and $\hitprob_2 > 1/3$. Using the true remaining expected
maximum virtual value after both miss as the monetary unit, the three fixed
bidders satisfy $\expcount > 3/2$, $\totalodds - \expcount > 3/2$, and
$1 / \expcount - 1 / \totalodds < 1/2$. Moreover, the initial ordinary expected
maximum virtual value is strictly less than $1.164$.
\end{lemma}

We outline the proof, which \Cref{app:first-two} carries out.
In the original price units, write $\invcap_{\bidderidx} \deq 1 / \capval_{\bidderidx}$
and $\topcontrib_{\bidderidx} \deq \hitprob_{\bidderidx} \cdot \capval_{\bidderidx}$.
At reserve $\capval_1$, the unit bidder alone earns
$\capval_1 / (1 + \capval_1)$ and the additional sale from bidder $1$ adds
$\topcontrib_1 \cdot \capval_1 / (1 + \capval_1)$, so
$\topcontrib_1 \le \invcap_1$ with equality when the first cap binds.

To bound $\topcontrib_2$ from below when $\topcontrib_1$ is small, we increase
$\topcontrib_1$ while keeping the pair's total contribution
$\topcontrib_1+(1-\hitprob_1)\cdot\topcontrib_2$ and joint miss probability fixed.
If $\topcontrib_2$ were too small, this change would reduce competition above
$\capval_2$ and leave enough slack to raise the first cap, contradicting
optimality.

We start with the target $1.1636$ for the ordinary bidders (\Cref{ex:six}) and
apply \Cref{lem:uniform} after two misses. This rules out a slack cap among the
first two ordinary bidders, as well as a first cap $\capval_1\ge1/0.34$, which would
be hit with probability $\hitprob_1\le1/\capval_1^2<0.12$. Once both caps bind,
$\capval_1$ and $\capval_2$ determine the two bidders, and we repeat the argument
with the higher target $1.164$. If the ordinary expected maximum virtual value were
at least $1.164$, this target would be admissible, but then no choice of
$\capval_1$ and $\capval_2$ satisfies all constraints. Hence
$\tightratio - 1 < 1.164$.

\subsection{All subsequent bidders}
\label{subsec:subsequent}

At step $i\ge3$, the fixed bidders are the unit bidder and ordinary
bidders $1,\ldots,i-1$, so there are exactly $i$ of them.
We use the true remaining expected maximum virtual value as the monetary
unit. We assume inductively that all preceding ordinary caps bind,
$\lambda\ge i/2$ and $1/\lambda-1/A\le1/2$.

By concavity of $a\mapsto a/(1+a)$,
$\lambda\le iA/(i+A)$. Together with $\lambda\ge i/2$, this gives
$A\ge i$ and hence $A\ge2\lambda$.

\begin{lemma}
\label{lem:force}
Under the inductive hypotheses above, the next highest-cap ordinary bidder is a
triangular bidder, her cap binds, and her miss probability satisfies
$1 - \hitprob < \min\{1/2,\, 1 / \expcount\}$.
\end{lemma}
\begin{proof}
The proof has two steps: a lower bound on $\scaledexcess$, and then the
conclusions about the next bidder.

\emph{Step 1: a lower bound on $\scaledexcess$.}
We show that if
$\scaledexcess$ is too small, we can replace the remaining market with a
strictly more profitable feasible continuation. Define
\begin{align*}
  \lowerthresh(\totalodds, \expcount)
  \deq \left(1.2 + \sqrt{\frac{2 \cdot \expcount}{\totalodds}}
             + \frac{\expcount}{2 \cdot \totalodds}
             + \frac{1.6}{\totalodds}\right)^{-1} .
\end{align*}
Suppose for contradiction that $\scaledexcess \le \lowerthresh$. Discard all
remaining bidders and insert a feasible trial triangular bidder whose cap lies
close enough to $1$ that the reserve constraint at her cap permits a large
cap-hit probability. \Cref{app:trial} uses the cap allowance in
\cref{eq:allow} to select a feasible cap-hit probability satisfying
\begin{align}
  \totalodds \cdot \expcount \cdot \left(1 - \frac{1}{\topcap}\right)
  = \frac{1 + \sqrt{2 \cdot \expcount / \totalodds}}{7},
  \qquad
  \frac{1}{2} < \topcontrib = \hitprob \cdot \topcap < 1,
  \qquad
  \scaledexcess^+ < \frac{1}{3} - 2 \cdot (\lowerthresh - \scaledexcess) .
  \label{eq:trial-body}
\end{align}
The first equation fixes her cap, and the last inequality says that the scaled
excess is small again after she misses. The new cap lies strictly below the
preceding cap, even following a slack trial cap.

The trial step can be repeated. Indeed,
$\expcount^+\ge\expcount+\topcontrib>\expcount+1/2\ge(\bidderidx+1)/2$, so the lower
bound on $\expcount$ persists. As above, it implies
$\totalodds^+\ge2\cdot\expcount^+$, and $\expcount^+>2$ then gives
$\totalodds^+>4$. The four terms in the definition of $\lowerthresh^+$ are therefore
at most $1.2$, $1$, $0.25$, and $0.4$, so $\lowerthresh^+\ge 1/2.85>1/3$. Together
with \cref{eq:trial-body}, this shows that the shortfall
$\lowerthresh - \scaledexcess$ becomes strictly positive after one
step and more than doubles after every subsequent miss. Since $\lowerthresh < 1$,
finitely many trial steps reach $\scaledexcess < 0$, at which point continuity
permits replacing the remaining market by a deterministic bid strictly above
the current target mean. Intermediate reserves remain feasible by
\cref{eq:derivative}, and each trial triangular bidder preserves its target in
expectation by \cref{eq:target}. The strict gain occurs with positive
probability, contradicting optimality.

\emph{Step 2: the next bidder.}
Therefore $\scaledexcess > \lowerthresh$, and the triangularity test of
\Cref{app:second-slope} forces the next bidder to be triangular. It remains to
show that her cap binds and that her miss probability is small. Suppose instead
that her cap is slack or that
$1 - \hitprob \ge \min\{1/2,\, 1 / \expcount\}$. We derive
$\scaledexcess<\lowerthresh$, which contradicts Step 1.

The argument combines \cref{eq:next} with \Cref{lem:uniform}. The hypotheses of the
lemma hold, since $\expcount\ge3/2$, $\totalodds\ge3$, and
$\totalodds-\expcount\ge\expcount$, and they persist after a miss. The lemma
therefore bounds $\normexcess^+$ from above. Inserting this bound into
\cref{eq:next} bounds the excess $\normexcess$ before the miss, and
\Cref{app:binding} shows that the result is $\scaledexcess<\lowerthresh$ in both
cases. For a slack cap, it uses one more optimality condition. Raise the cap
slightly and offset the added competition at lower reserves by reducing her odds
and scaling down the remaining bids. This change is unprofitable only if
\cref{eq:slack-bound} holds, which requires in particular
$1 - \hitprob > 1 - \topcontrib_* / \topcap > 1 / (1 + \expcount(\topcap))$. Thus a
slack cap also forces a large miss probability.
\end{proof}

\subsection{Proof of the main theorems}
\label{subsec:proof-main}

\begin{proof}[Proof of \Cref{thm:extremal}]
\emph{The induction.}
\Cref{lem:unit,lem:attain} supply an extremal limiting market, and
\Cref{lem:first-two} gives the base case. At each step $i\ge3$,
$\lambda\ge i/2$, so \Cref{lem:force} gives a triangular bidder
with a binding cap and
$1 - \hitprob_{\bidderidx} < \min\{1/2,\, 1 / \expcount\} \le \min\{1/2,\, 2 / \bidderidx\}$,
hence $\hitprob_{\bidderidx} > 1/2$. Therefore
$\expcount^+ \ge \expcount + \hitprob_{\bidderidx} \cdot \topcap > \expcount + 1/2$
and $\expcount^+ > 2$, so $1/\expcount^+-1/\totalodds^+<1/2$. All inductive
hypotheses therefore hold at step $\bidderidx + 1$.

\emph{The caps decrease to the floor bid.}
The sequence of caps $\capval_{\bidderidx}$ must decrease strictly to the floor
bid $\certainbid$; otherwise some price strictly above $\certainbid$ would have
infinitely many expected acceptances, violating the definition of a limiting
market. This exhausts all indexed bidders with caps above $d$ and all Poisson mass.
The chord replacement in \Cref{lem:limit-endpoints} reduces all other
indexed bids to zero.

\emph{The floor bid is positive.}
We show that the remaining expected maximum virtual value stays bounded away
from zero in original units. After each miss, it is the previous one multiplied
by the current ratio $\nextmean$, so we need only bound the product from step
$\bidderidx=3$ onward. At every such step $\scaledexcess>\lowerthresh>0$, and the
linear bound after \cref{eq:tri-params} gives $\totalodds\cdot(1/\nextmean-1)<1$,
that is, $\nextmean>1-1/(\totalodds+1)$. Moreover,
$\totalodds^+ - \totalodds \ge \odds > \expcount - 1$, because
$1-\hitprob_{\bidderidx}<1/\expcount$. Since $\expcount$ grows at
least linearly in the number of steps, $\totalodds$ grows at least
quadratically, and the reciprocals
$1 / \totalodds$ are summable along the sequence. Hence the infinite product is
strictly positive. Since the remaining expected maximum virtual value lies below
the next cap and the caps decrease to $\certainbid$, it follows that
$\certainbid > 0$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:formula,thm:main}]
\emph{\Cref{thm:formula}.}
By \Cref{lem:root}, every finite-depth construction is feasible, so
$\tightratio_{\truncdepth} \le \tightratio$. Take the first $\truncdepth \ge 2$
cap-hit probabilities
$\hitprobvec = (\hitprob_1, \ldots, \hitprob_{\truncdepth})$ of the extremal
limiting market in \Cref{thm:extremal}. Because lower-cap bidders do not affect
higher reserve constraints, uniqueness of the root in \cref{eq:root} recovers
the exact same caps $\capval_1, \ldots, \capval_{\truncdepth}$. Truncating
after $\truncdepth$ ordinary triangular bidders replaces the remaining expected
maximum virtual value $\remmean_{\truncdepth}$ by the deterministic bid
$\certainbid_{\truncdepth}$ only on the event of $\truncdepth$ misses. Since
$\remmean_{\truncdepth} \le \capval_{\truncdepth} \le \capval_1 \le \sqrt{5}$,
we obtain
\begin{align*}
  0 \le \tightratio - \tightratio_{\truncdepth}
  \le \tightratio - \optrev_{\truncdepth}(\hitprobvec)
  = \missprod_{\truncdepth} \cdot (\remmean_{\truncdepth} - \certainbid_{\truncdepth})
  \le \sqrt{5} \cdot \prod_{\bidderidx = 3}^{\truncdepth} \frac{2}{\bidderidx}
  = \sqrt{5} \cdot \frac{2^{\truncdepth - 1}}{\truncdepth!} .
\end{align*}
It remains to prove \cref{eq:series}. Fix any sequence of cap-hit probabilities
in $[1/5, 1)$. By \cref{eq:objective}, the partial sum
$1 + \sum_{\bidderidx = 1}^{\truncdepth} \missprod_{\bidderidx - 1} \cdot
\hitprob_{\bidderidx} \cdot \capval_{\bidderidx}$, which is nondecreasing in
$\truncdepth$, equals
$\optrev_{\truncdepth}(\hitprob_1, \ldots, \hitprob_{\truncdepth})
- \missprod_{\truncdepth} \cdot \certainbid_{\truncdepth}$. The last term satisfies
$\missprod_{\truncdepth} \cdot \certainbid_{\truncdepth}
\le (4/5)^{\truncdepth} \cdot \sqrt{5} \to 0$, because
$\certainbid_{\truncdepth} \le \capval_1 = 1 / \sqrt{\hitprob_1} \le \sqrt{5}$.
Since $\optrev_{\truncdepth} \le \tightratio_{\truncdepth} \le \tightratio$ at
every depth, the series converges to the limit of
$\optrev_{\truncdepth}(\hitprob_1, \ldots, \hitprob_{\truncdepth})$, which is
at most $\tightratio$. For the cap-hit probabilities of the extremal limiting
market, the bound above shows that this limit equals $\tightratio$, so the
maximum is attained. This establishes \Cref{thm:formula}.

\emph{\Cref{thm:main}.}
Send $\caplevel \to \infty$ in \cref{eq:bounded} and optimize over $\hitprobvec$.
Over finite markets of bounded triangular bidders, this yields
$\sup_{\marketfamily} \spprev(\marketfamily) / \arrev(\marketfamily) \ge \tightratio_{\truncdepth}$.
Taking
$\truncdepth \to \infty$ and combining with
$\spprev \le \eprrev \le \optrev$ proves the equality of suprema and the
triangular sufficiency claim in \Cref{thm:main}. The formula \cref{eq:main-series}
is \cref{eq:series} with the miss probabilities written out, and the caps are the
roots of \cref{eq:root}. Finally, \Cref{ex:six} and
\Cref{lem:first-two} yield $2.1636 < \tightratio < 2.164$, because the unit
bidder contributes $1$ to $\optrev$.
\end{proof}

\section*{AI Disclosure}

We developed the worst-case construction and the proof of the matching upper
bound through a series of interactions with AI tools. We also used these tools
to check the mathematical arguments, to write the code for the computer-verified
steps, and to draft and revise parts of the manuscript. We take full
responsibility for the contents of this paper.

\begingroup
\small
\setlength{\bibsep}{4pt}
\raggedright

\endgroup

\appendix

\section{Revenue and Finite Approximations}
\label{app:finite}
\subsection{The revenue identity and polygonal approximation}
\label{app:basics}

We prove \cref{eq:virtual}. We first show that no auction earns more than its right
side, and then attain this bound.

Setting the common reserve $\invdemand_{\bidderidx}(\quantile)$ shows that
$\revcurve_{\bidderidx}(\quantile) \le \arrev$ for every quantile
$\quantile \in (0, 1)$, because bidder $\bidderidx$ alone accepts this reserve
with probability at least $\quantile$. Each revenue curve is therefore
bounded, and integrating $\revcurve_{\bidderidx}'$ on each monotone piece
recovers the revenue-curve increment up to the endpoints.

Fix the other reports. The support of bidder $\bidderidx$'s bid has no
internal gaps by continuity of $\invdemand_{\bidderidx}$, so incentive
compatibility gives the payment identity of \citet{Myerson81}: her
allocation probability is nondecreasing in her bid and determines her
payments up to a constant. By individual rationality, the auction therefore
earns at most as much from her as a random posted price that is independent
of her report and has her allocation probability as its distribution function.

A price at which she buys with probability $\servefrac>0$ earns
$\revcurve_{\bidderidx}(\servefrac)=\revcurve_{\bidderidx}(0)+
\int_0^{\servefrac}\revcurve_{\bidderidx}'(\quantile)\diff\quantile$,
where $\servefrac$ can be either endpoint of an atom's quantile interval.
A price at which she never buys earns $0\le\revcurve_{\bidderidx}(0)$.
Averaging over prices and the other reports and summing over bidders gives
the upper bound in \cref{eq:virtual}. Feasibility bounds the allocated
virtual value, including the outside option on no sale, by the pointwise
maximum.

\paragraph{Attaining the bound.}
For bounded bids all intercepts vanish. Allocate to a highest virtual
value above $\outsideopt$, break ties by fixed priority and charge the
critical bid. This attains equality since virtual values are nondecreasing
in bids and constant on atoms.

For unbounded bids, clip all reports at $\caplevel>\outsideopt$ and run
the bounded auction. Clipping replaces the virtual value by $\caplevel$
on $\{\bidrv_{\bidderidx}\ge\caplevel\}$ and leaves it unchanged elsewhere.
The resulting payoff is therefore
\[
 \caplevel\survfunc(\caplevel)+
 \expectation\bigl[\max\{\outsideopt,\virtval_1,\ldots,\virtval_{\numbidders}\}
                    \indicator_{\{\highestbid<\caplevel\}}\bigr].
\]
Since $\caplevel(1-\rejectfunc_{\bidderidx}(\caplevel))\to\revcurve_{\bidderidx}(0)$,
independence implies that the first term tends to $\sum_{\bidderidx}\revcurve_{\bidderidx}(0)$.
Monotone convergence for the second proves \cref{eq:virtual}.

\phantomsection
\label{subsec:polygonal}
\paragraph{Polygonal curves.}
For \Cref{lem:unit} we also need polygonal revenue curves. After clipping all
valuations at a finite level, interpolate each bidder's
concave revenue curve linearly on successively finer uniform quantile meshes.
Chords lie below the concave curve and therefore weakly lower bids, while the
piecewise-constant slopes converge almost everywhere with positive parts
bounded by the cap.

On each interpolated curve, retain the segments of positive
slope and join their right endpoint by a single linear chord to $(1, 0)$
(stopping strictly before quantile $1$ if necessary), discarding any bidder
without positive slopes. Every reserve revenue weakly decreases, whereas the
optimal revenue falls by an arbitrarily small amount. For each resulting bounded polygonal
bidder, the bid at the right endpoint of the increasing part of her revenue
curve is her monopoly price.

\subsection{Approximating the ratio on a finite grid}
\label{app:grid}

\begin{lemma}
\label{lem:sensitivity}
For every integer $\truncdepth \ge 2$ and every positive integer $\gridsize$
divisible by $5$, let $\gridopt_{\truncdepth, \gridsize}$ denote the maximum of
$\optrev_{\truncdepth}(\hitprobvec)$ over the finite grid
$\{\gridsize / 5, \ldots, \gridsize - 1\}^{\truncdepth} / \gridsize$. Then
\begin{align*}
  0 \le \tightratio - \gridopt_{\truncdepth, \gridsize}
  \le \sqrt{5} \cdot \frac{2^{\truncdepth - 1}}{\truncdepth!}
      + \frac{25 \cdot \sqrt{5}}{\gridsize} .
\end{align*}
\end{lemma}
\begin{proof}
Round one coordinate down from $\hitprob'$ to $\hitprob$.
Write $(\capval',\odds')$ and $(\capval,\odds)$ for the corresponding
caps and odds. By \cref{eq:root}, $\capval'\le\capval$. Dividing the
integral there by the joint rejection probability at the cap gives
$\hitprob'\capval'\ge\hitprob\capval$, so $\odds'\ge\odds$.

Let $\tailmean'$ and $\tailmean$ be the expected first accepted offers
among the subsequent bidders before and after rounding, respectively.
Every input to the next root before rounding is at most $\odds'/\odds$
times its value after rounding. By monotonicity and homogeneity
(\Cref{lem:root}), the same holds for all subsequent caps. Hence
$\tailmean'\le(\odds'/\odds)\tailmean$.

Conditional on reaching this bidder, the expected revenue before rounding is
$\hitprob'\capval'+(1-\hitprob')\tailmean'=\hitprob'\capval'(1+\tailmean'/\odds')$,
because $\hitprob'\capval'/\odds'=1-\hitprob'$. The same identity holds after
rounding. Since $\capval'\le\capval$ and $\tailmean'/\odds'\le\tailmean/\odds$,
\begin{align*}
 \hitprob'\cdot\capval'\cdot\Bigl(1+\frac{\tailmean'}{\odds'}\Bigr)
 \le \frac{\hitprob'}{\hitprob}\cdot
       \bigl[\hitprob\cdot\capval+(1-\hitprob)\cdot\tailmean\bigr].
\end{align*}
The bracket is at most $\capval\le\sqrt{5}$. Since $\hitprob\ge1/5$,
rounding coordinate $\bidderidx$ loses at most
$5\sqrt{5}\,\missprod_{\bidderidx-1}/\gridsize$.
Since $\sum_{\bidderidx}\missprod_{\bidderidx-1}\le
\sum_{\bidderidx}(4/5)^{\bidderidx-1}<5$, these losses total at most
$25\cdot\sqrt{5}/\gridsize$. Add the truncation error from \Cref{thm:formula}.
\end{proof}

At each grid point, start with $\capval_1=1/\sqrt{\hitprob_1}$.
The integrand in \cref{eq:root} is rational away from zero, and the two
sides are strictly monotone in opposite directions. Thus each successive
cap can be bracketed arbitrarily closely by rational prices.
The finite maximum and the error bound above then determine
$\tightratio$ to arbitrary precision.

\section{Existence of an Extremal Market}
\label{app:existence}
We prove the two estimates used in \Cref{lem:unit}, which are
\Cref{lem:high-monopoly,lem:transfer}, and then pass to the limit in
\Cref{app:limit}.

\subsection{Finding a bidder with a high monopoly price}
\label{subsec:high-monopoly}

\begin{lemma}
\label{lem:high-monopoly}
\begin{enumerate}[label=(\alph*)]
\item Consider a feasible market of finitely many bounded bidders whose polygonal
revenue curves end with chords from their monopoly quantiles to $(1,0)$. If
$\optrev>2.1636$, then some bidder has monopoly revenue above $0.70$ and monopoly
price above $7/3$.
\item Consider a feasible market of the unit bidder and finitely many bounded
ordinary bidders. The expected maximum virtual value of the ordinary bidders is at
most $1.31$.
\end{enumerate}
\end{lemma}

The rest of this subsection proves the lemma. For part (a), we first find a bidder
whose virtual values contribute more than $0.448$ above the level $0.70$. If there
were none, the reserve constraints would force enough competition to push the
optimal revenue below $2.1636$. We then show that a monopoly price of at most $7/3$
would also force $\optrev$ below this value.

For $p>0$ define $\virtprob_i=\probability(\phi_i\ge p)$ and
$x_i=\expectation[(\phi_i-p)_+]/p$. Since $r_i(\virtprob_i)=p(\virtprob_i+x_i)$,
$\Pi_i(p)=p(1+x_i)$ and $\Pi'_{i,-}(p)=1-\virtprob_i$, \cref{eq:survival-bound} gives
\begin{equation}\label{eq:single}
 1-F_i(p)\ge\frac{\virtprob_i+x_i}{1+x_i}.
\end{equation}
Set $\monrev_0=0.70$ and $\widehat{\virtprob}_i=\probability(\phi_i>\monrev_0)$.
Bidder $i$'s virtual values contribute
$\expectation[(\phi_i-\monrev_0)_+]=r_i(\widehat{\virtprob}_i)-\monrev_0\widehat{\virtprob}_i$
above $\monrev_0$.
We first show that some bidder has both $r_i(\widehat{\virtprob}_i)>\monrev_0$ and
$r_i(\widehat{\virtprob}_i)-\monrev_0\widehat{\virtprob}_i>0.448=0.70\cdot0.64$.
Suppose otherwise.

\paragraph{A bound on competition.}
For $p>\monrev_0$ write $\priceratio=\monrev_0/p$, $\rejectprob=1-S_1(p)$ and $\sumexcess=\sum_i x_i$.
To control $\logmargin=\log((\Pi(p)-\monrev_0)/p)$, subtract a multiple of
$\scaledcomp=\expectation[(\secondbid-p)_+]/\monrev_0$. Differentiating in $s$ gives $s\logmargin'=1-e^{-\logmargin}\Pi'_-(p)$ and
$s^2\scaledcomp'=S_2(p)$ almost everywhere. Set
\[
 \weightpoly(s)=\frac{(1-s^2)(7+s^2)}8,\qquad \logenv(0)=0,\qquad
 \logenv'=-1+\frac f{1+s}+\frac{1+s-f}{\monrev_0}.
\]
The weight $f$ is chosen so that $f'-f+1+s=(1-s)^4/8\ge0$. This makes the coefficient
of $\scaledcomp$ nonpositive in the differential inequality below. When
$\logmargin-f\scaledcomp\ge\logenv$, we claim
\begin{equation}\label{eq:comp-price}
 e^{-\logmargin}\Pi'_-(p)+\frac fs S_2(p)
 \ge (1+s-f)F+\frac f{1+s}.
\end{equation}
Since $\Pi(p)\le p(1+x)$, we have $1+x-s\ge e^\logmargin\ge e^{\logenv}$. By convexity, the tangent to $\logenv$ at $0.6$ gives
$e^{\logenv}\ge\exp(0.216+(711/875)(s-0.6))>s+0.64$. Thus
$x-x_i<s\implies\theta_i+x_i\le s$.
Otherwise $\theta_i+x_i>s$ and $x_i>e^{\logenv}-1$, so $r_i(\widehat\theta_i)\ge r_i(\theta_i)=p(\theta_i+x_i)>ps=\monrev_0$. As $\widehat\theta_i$ maximizes $r_i(q)-\monrev_0q$, also
\[
 r_i(\widehat\theta_i)-\monrev_0\widehat\theta_i
 \ge r_i(\theta_i)-\monrev_0\theta_i
 =p[(1-s)(\theta_i+x_i)+sx_i]>\monrev_0(e^{\logenv}-s)>0.448,
\]
contrary to our assumption.

Lowering each acceptance probability to the bound in \cref{eq:single} can only
decrease $S_2(p)$ and increase $F$. With odds $\oddsratio_i=(\theta_i+x_i)/(1-\theta_i)$,
we have $S_2(p)=1-(1+\sum_i z_i)F$ and \mbox{$\Pi'_-(p)=F\prod_i(1+x_i)$}.
Define $P_s(\mathbf y)=\prod_i(1+y_i)-(1+s)(1+\sum_i y_i-s)$.
With \mbox{$\lambda=(1+x-s)f(s)/[s(1+s)]$}, the gap in \cref{eq:comp-price}
times $(1+x-s)/F$ is at least
\[
 P_s(\mathbf x)+\lambda P_s(\mathbf z)\ge(1+\lambda)P_s(\mathbf y),
 \qquad \mathbf y=\frac{\mathbf x+\lambda\mathbf z}{1+\lambda}.
\]
The product is convex along the segment since $\mathbf z-\mathbf x\ge0$.
If $\theta_i=1$, take limits in the original inequality.

To see that $P_s(\mathbf y)\ge0$, suppose $\sum_{j\ne i}y_j<s$. Then $x-x_i<s$,
so $z_i\le s/(1-s+x_i)$. Since $f\le1-s^2$, we have
$\lambda s\le(1-s)(1+x_i)\le1-s+x_i$ and hence $y_i\le s$.
Thus if any $y_i>s$, expansion gives
$P_s(\mathbf y)\ge(y_i-s)(\sum_{j\ne i}y_j-s)\ge0$.
Otherwise transfer mass to a largest entry until it reaches $s$ or holds
all the mass. This can only lower the product, and the same bound applies.

Feasibility at reserve $p$ reads $p(1-F)+\monrev_0\scaledcomp\le1$, that is,
$F\ge1-s/\monrev_0+s\scaledcomp$. Substitution into
\cref{eq:comp-price} gives, wherever $\logmargin-f\scaledcomp\ge\logenv$,
\[
 (\logmargin-f\scaledcomp)'\le\logenv'-(1+s-f+f')\scaledcomp
 =\logenv'-(1-s)^4\scaledcomp/8\le\logenv'.
\]
Since $\logmargin-f\scaledcomp$ and $\logenv$ vanish at zero, absolute continuity gives
$\logmargin-f\scaledcomp\le\logenv$ on $[0,1]$. At $s=1$ we have $p=\monrev_0$ and
$f=0$. Since $\optrev=\Pi(0)\le\Pi(\monrev_0)$, this gives
$\log((\optrev-\monrev_0)/\monrev_0)\le\logenv(1)=493/672$, contradicting $\optrev>2.1636$.

\paragraph{Locating the monopoly price.}
Fix such a bidder, let $\monheight=r_i(\widehat\theta_i)$, and let $t=r/\widehat\theta_i$
be the price that she accepts with probability $\widehat\theta_i$.
Then $\monrev_0<r\le1$, and $r-\monrev_0\widehat\theta_i>0.448$ gives
$t>\monrev_0 r/(r-0.448)>1$. Suppose her monopoly price
is at most $p_0=7/3$. For $\lowerrevparam\in[\monrev_0,r]$ set $a=\lowerrevparam/(1-\lowerrevparam/p_0)$.
On $[\monrev_0,t]$ her acceptance probability dominates $\domsurv(p)=a/(p+a)$ for
$p\le p_0$ and $\domsurv(p)=\lowerrevparam/p$ above $p_0$, by the final chord below
her monopoly price and posted-price revenue at least $r$ from there to $t$.

Restrict $S_1,\Pi$ to the other bidders. Reserve $t$ earns at least
$t[1-(1-r/t)(1-S_1(t))]=r+(t-r)S_1(t)$, so feasibility gives
$1-S_1(t)\ge(t-1)/(t-r)$. By \cref{eq:survival-bound},
$\Pi(t)/t\le1/(1-S_1(t))\le1+(1-r)/(t-1)$ and
$\Pi(\monrev_0)\le\monrev_0e^T\,\Pi(t)/t$ with $T$ as below.
Bidder $i$ adds at most $r-\monrev_0\widehat\theta_i=r(1-\monrev_0/t)$ above
$\monrev_0$. Together, these bounds give
\begin{equation}\label{eq:monopoly-bound}
 \optrev\le r(1-\monrev_0/t)+\monrev_0 e^T\left(1+\frac{1-r}{t-1}\right),
 \qquad T=\int_{\monrev_0}^t S_1(p)\frac{\diff p}{p}.
\end{equation}
\paragraph{Weighting the reserve constraints.}
It remains to bound $T$. Sales at $p\in[\monrev_0,t]$ and competition with bidder $i$ give
$p(1-w(p))S_1(p)+\int_p^t w(x)S_1(x)\diff x\le1-pw(p)$.
Let $u=1/\monrev_0-1/p$, $U=1/\monrev_0-1/t$ and $d=1+1/\lowerrevparam$.
Since $p_0$ corresponds to $u=1$, we have $p\domsurv(p)=1/(d-v)$ with
$v=\min\{u,1\}$. Writing $H(u)=p^2\domsurv(p)S_1(p)$, the constraint becomes
\[
 (1/a+u-v)H(u)+\int_u^U H(r)\diff r\le1-\frac1{d-v}.
\]
To recover the coefficient $d-v$ in $T$, take
$\dualweight(u)=[(1+ad)e^{-av}-1]_+/[1+a(u-v)]^2$.
Integrating on either side of $u=1$, we obtain
\[
 (1/a+u-v)\dualweight(u)+\int_0^u\dualweight(r)\diff r
 =d-\min\{v,\log(1+ad)/a\}\ge d-v.
\]
Weighting the constraints by $\dualweight$ and exchanging integrals gives
\[
 T=\int_0^U(d-v)H(u)\diff u
 \le\int_0^U\left(1-\frac1{d-v}\right)\dualweight(u)\diff u.
\]
Since $U\le10/7$, integrating to $10/7$ with $1/(d-v)\ge\sum_{j=0}^3v^j/d^{j+1}$ gives
$\monrev_0 e^T\le1.307,1.20,1.16$ for $\lowerrevparam=0.70,0.85,0.96$, respectively
(see the code repository).
For $\alpha=0.70$ the integrand decreases to a value above $0.038$, so
stopping at $U$ gives $\monrev_0 e^T\le1.307e^{-0.038/t}\le1.307-0.048/t$.
With the largest applicable $\alpha$, the bound in \cref{eq:monopoly-bound}
is convex in $1/t$ and at most $2.16$ at zero. At $t=\monrev_0 r/(r-0.448)$
using $1.307-0.048/t$ for all $r$ gives less than $2.1636$. The gap has a
quadratic numerator with positive leading coefficient and negative discriminant.
Thus the monopoly price exceeds $7/3$, which proves part (a).

For part (b), let the unit bidder take the place of bidder $i$. For $\alpha=0.70$ we
have $a=1$, so her acceptance probability dominates $\domsurv$ at every price above
$\monrev_0$, and the bound on $T$ applies for every $t$. Letting
$t\to\infty$ in \cref{eq:survival-bound} gives
$\Pi(\monrev_0)\le\monrev_0e^T\le1.31$ for the ordinary bidders.

\subsection{Raising the unbounded bidder's odds to one}
\label{app:transfer}

\begin{lemma}
\label{lem:transfer}
Consider a feasible market with $\optrev>1$ that consists of an unbounded bidder
with survival function $b'/(p+b')$, where $b'\in[0.70,1]$, and of finitely many bounded
bidders with polygonal revenue curves whose decreasing segments are final chords.
Raising the unbounded bidder's odds to one, while clipping the highest virtual
values of the bounded bidders as described below, preserves feasibility and does not
decrease $\optrev$.
\end{lemma}

The rest of this subsection describes the transfer and proves the lemma. Clip the
positive slopes of the bounded bidders at $c$, keeping the quantile intervals fixed,
redraw each final
chord to $(1,0)$ and transfer the lost monopoly revenue to the unbounded
bidder. Her odds become
\[
 \secondodds(\caplevel)=\secondodds'+
 \sum_{\bidderidx}\expectation[(\virtval_{\bidderidx}-\caplevel)_+],
\]
where the $\phi_i$ are the original ordinary virtual values.
The sum covers the drop in their expected maximum against zero, so
$\optrev$ never decreases. As $c$ falls, $b(c)$ reaches one at some
$c_0>0$ since $b(0)\ge\optrev>1$. Above $c_0$ only the unbounded bidder
can accept, so those reserves are feasible. If $c_0\le1$, payments at reserves
through $c_0$ are at most one. It remains to consider $c_0>1$ and reserves
$r\le c_0$. The unbounded bidder's higher odds can increase the acceptance
probabilities below a bounded bidder's monopoly price, and the clipped bids reduce
competition above it. We show that the reduction covers the increase.

\paragraph{Derivatives along the transfer.}
Fix $r\le c_0$ with $c_0>1$. At $c>c_0$ differentiate per unit of
monopoly revenue transferred from one affected bidder to the unbounded
bidder with current odds $b=b(c)$. Write $\monrev,q,s(x)$ for the ordinary bidder's
monopoly revenue, positive-slope mass and survival function, and set
$\bar q=1-q$, $v=\monrev/q$. Let $\pairsalerate,\paircomprate$ denote the
derivatives of the pair's probabilities of at least one and two acceptances,
respectively. The reduced bids remain feasible against odds $\initodds=0.70$, so
\begin{align}
  \auxprice \indivsurv(\auxprice)
  \le 1 - \initodds + \frac{\initodds}{\auxprice},
  \qquad
  \int_{\capval}^{\caplevel}
    \frac{\initodds \indivsurv(\auxprice)}{\auxprice + \initodds} \diff\auxprice
  \le 1 - \monrev - \frac{\initodds (\capval - \monrev)}{\capval + \initodds} .
  \label{eq:transfer-bounds}
\end{align}
For $\capval < \auxprice < \caplevel$, moving the intersection of the revenue
curve with the price line reduces acceptance at rate
$1 / (\auxprice - \virtval) \ge 1 / \auxprice$, where $\virtval$ is the
intersected slope. Hence $\pairsalerate \le 0$ and
$\paircomprate \le \auxprice \indivsurv(\auxprice) / (\auxprice + \secondodds)^2 - \secondodds / [\auxprice (\auxprice + \secondodds)] \le 0$,
using $\auxprice \indivsurv(\auxprice) \le \monrev$ when
$\monrev \le \secondodds$ and \cref{eq:transfer-bounds} with
$\auxprice > \initodds$ otherwise. Moreover, the moving cutoff removes
$\secondodds / (\caplevel + \secondodds)$ from integrated competition per
unit transferred. Below $\capval$, differentiating
$\indivsurv(\auxprice) = \monrev / (\monrev + \missprob \auxprice)$ as
$\monrev$ decreases at unit rate gives, with
$\denomfactor \deq (\auxprice + \secondodds)^2 (\monrev + \missprob \auxprice)^2$,
\begin{align*}
  \denomfactor \pairsalerate
  &= \auxprice^2 \missprob (\monrev - \secondodds - \hitprob \auxprice),
  & \denomfactor \paircomprate
  &= \auxprice \, \bigl[\monrev^2 - \secondodds^2 \missprob
     + \missprob (\monrev - \secondodds) \auxprice\bigr] .
\end{align*}

\paragraph{Feasibility at each reserve.}
Fix one affected bidder, and let $\rivaltop\ge\rivalsec$ be the two highest other bids, padding with zeros.
Conditional on these bids, the posted-price derivative is $r\pairsalerate(r)$
if $r>\alpha$ and zero otherwise. Above $r$, the competition derivative is
zero below $\beta$, $\pairsalerate$ between $\beta$ and $\alpha$, and
$\paircomprate$ above $\alpha$. For $r\ge v$ all terms are nonpositive.

If $r<v\le\alpha$, only $\pairsalerate$ can contribute below $v$.
It is nonpositive for $\monrev\le b$. For $\monrev>b$, \cref{eq:transfer-bounds}
gives $v\le\initodds/(\monrev+\initodds-1)$, so $\pairsalerate$ changes sign at
$x_0=(\monrev-b)/q\le\initodds(\monrev-\initodds)/[\monrev(\monrev+\initodds-1)]\le0.30$.
On $[0,2x_0]$ we have $b\monrev>\bar q x^2$, so $x^2/\denomfactor$ increases.
Pairing points about $x_0$ thus gives $\int_h^v\pairsalerate(x)\diff x\le0$
for $0\le h\le v$, since $2x_0<v$.

Suppose $\max\{r,\alpha\}<v$, so the entire saving above $v$ counts. Write
$M=\monrev/\initodds$, $\normpricevar=v/(v+\initodds)$ and $z=c/(c+\initodds)$.
If $M^2\le\bar q$, both rates are nonpositive. Otherwise, for $0<x<v$,
\[
 \monrev\max\{\pairsalerate,\paircomprate\}
 \le \bigl[\tfrac14+(M-1)y^2\bigr]s(x)^2 .
\]
To see this, use $x/(x+b)^2\le1/(4\initodds)$. For $M\ge1$, the bound on $v$
gives $(\monrev-b)x\le0.30<b^2$, so $M/4$ suffices and $y\ge1/2$.
For $M<1$, $\pairsalerate\le0$ and $\monrev\paircomprate\le(M-\bar q/M)s(x)^2/4$.
Substituting $q=M(1-y)/y$ shows that $1+4(M-1)y^2-M+\bar q/M$ is concave
in $y$ and nonnegative at both endpoints of $[M/(1+M),1]$.
Since $s$ decreases,
$rs(r)^2+\int_r^v s(x)^2\diff x\le\int_0^v s(x)^2\diff x=\monrev$.
Thus the increase below $v$ is at most $1/4+(M-1)y^2$.

Above $v$, use the weaker bound with $b=\initodds$. Under $t=x/(x+\initodds)$,
$s(x)\diff x/(x+\initodds)$ has nonincreasing density $xs(x)/(\initodds t)$,
so its mean is at most $(y+z)/2$. By \cref{eq:transfer-bounds},
\[
 \int_v^c\frac{xs(x)}{(x+\initodds)^2}\diff x
 \le\frac{y+z}{2}\int_v^c\frac{s(x)}{x+\initodds}\diff x
 \le\frac{y+z}{2}D,\qquad D=10/7-(1+M)y.
\]
Including the cutoff, the saving is at least $1-z+\log(z/y)-\tfrac{y+z}{2}D\ge 1-y-yD$,
where $1-y-yD=\tfrac14+(M-1)y^2+2(y-17/28)^2+5/392$.
Indeed, $M^2>\bar q$ gives $4\le4M+1/M<5M+1/y-1$, hence
$D\le57/35-2y\le2(1-y)/(1+y)$. Now use $\log(z/y)\ge2(z-y)/(1+y)$.

Sum over the affected bidders, weighting by their moving top masses.
Counting the cutoff term only when $\alpha<c$ charges disjoint events
with a single bounded top hit alongside the unbounded bidder. Between slope levels the intersections are piecewise rational
with locally bounded derivatives, since later segments have positive
intercepts. At slope changes competition is continuous by bounded
convergence. At fixed $r$, including $c_0$, the unbounded bidder's
acceptance is continuous and ordinary bidders can only lose acceptances.
Thus feasibility is preserved, which proves \Cref{lem:transfer}.

\subsection{Passing to the limit}
\label{app:limit}

This subsection proves \Cref{lem:attain}. \Cref{lem:limit-exists} constructs a
feasible limiting market with objective value at least $\tightratio$, and
\Cref{lem:limit-finite} shows that no feasible limiting market does better.
\Cref{lem:limit-endpoints} then gives the remaining properties of an extremal
limiting market. We also extend \Cref{lem:cap} to limiting markets
(\Cref{lem:limit-clip}).

\begin{lemma}
\label{lem:limit-exists}
There is a feasible limiting market with objective value at least $\tightratio$ and
a positive probability of no sale at every price above its deterministic bid.
\end{lemma}
\begin{proof}
\emph{Limits of the bidders.}
Take markets as in \Cref{lem:unit} whose optimal revenues converge to $\tightratio$,
and rank their bidders as in \Cref{subsec:rarely-win}. By \cref{eq:tail},
$r_i^{(n)}(q)\le\sqrt q$. Along a common subsequence, concavity gives
locally uniform convergence on $(0,1)$ to $r_i$ with $r_i(0)=0$,
and secant bounds give slope convergence almost everywhere. Let $\mathcal L(\phi)$
denote the distribution of $\phi$. By diagonal
selection we may also assume $\sum_i\mathcal L(\phi_i^{(n)})\to
\sum_i\mathcal L(\phi_i)+\Lambda$ vaguely on $(d,\infty)$, that is, for integrals of
continuous functions with compact support. The measure $\Lambda$ collects the
virtual values of bidders whose rank grows without bound.
The limit dominates each finite partial sum, so $\Lambda\ge0$.
The $2/p^2$ tail bound gives convergence of upper first moments at
continuity prices.

\emph{The Poisson component.}
For almost every $p>d$, common quantiles give almost sure convergence
of bid and virtual hit indicators at each fixed rank. For the bidders ranked beyond
$j$, let $N_\phi$ and $N_V$ be the numbers of virtual values and of bids that reach
$p$, and let $\theta_i=\probability(\phi_i\ge p)$. By \cref{eq:single}, the odds that
bidder $i$'s bid reaches $p$ are at least
$h_i=\expectation[\phi_i\indicator_{\{\phi_i\ge p\}}]/p$, and we lower them to $h_i$.
Then $\probability(N_V=1)=\probability(N_V=0)\sum_{i>j}h_i$.
Since $\theta_i\le h_i$ and $\sum_{i>j}h_i^2\le(\max_{i>j}h_i)\sum_{i>j}h_i=O(1/j)$
by \Cref{subsec:rarely-win}, independence gives
\[
 -\bigl(\log\probability(N_\phi=0),\log\probability(N_V=0)\bigr)
 =\sum_{i>j}\bigl(-\log(1-\theta_i),\log(1+h_i)\bigr)
 =\sum_{i>j}(\theta_i,h_i)+O(1/j).
\]
As $n\to\infty$ and then $j\to\infty$, the last sum tends to
$\int_{[p,\infty)}(1,v/p)\diff\Lambda(v)$, giving the Poisson probabilities with these means.
Both counts come from one independent Poisson process of intensity $\diff\Lambda(v)\diff u$
on $v>d$, $u>0$, in which each point bids $v\min\{1,1/u\}$ and has virtual hit $v$ if
$u\le1$. Indeed, such a bid reaches $p$ when $v\ge p$ and $u\le v/p$.

\emph{Feasibility and objective value.}
Add the bid $d$. For almost every $p>d$, lowering only bid odds gives
$S_k(p)\le\liminf_n S_k^{(n)}(p)$ for $k=1,2$.
Fatou's lemma in \cref{eq:ar} and left continuity give feasibility above
$d$, with positive no-sale probability by \Cref{subsec:rarely-win}.
For $r<d$, $S_1^{(n)}(r)\to1$, so Fatou gives
$r+\expectation[(V_{(2)}-d)_+]\le1$. Let $r\uparrow d$ (use $r=0$ if $d=0$).
Restrict $\Pi$ to ordinary bidders. Their virtual maximum has convergent tails
almost everywhere above $d$, so \cref{eq:tail} and dominated convergence give
$1+\Pi(d)=\lim_n(1+\Pi_n(d))\ge\Gamma$.
\end{proof}

\begin{lemma}
\label{lem:limit-finite}
Consider a feasible limiting market with deterministic bid $d$.
\begin{enumerate}[label=(\alph*)]
\item Let $\zeta>0$ be the Poisson mass of a bounded interval of caps with lower
endpoint $v>d$. Replacing this part of the Poisson component by an independent bidder
with distribution $\tridist(v,1-e^{-\zeta})$ preserves feasibility and rounds the
highest virtual value in the interval down to $v$. In particular, replacing an atom
at $v$ preserves the distribution of the maximum virtual value.
\item The objective value is at most $\tightratio$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $V$ be the largest bid from the interval and let $V'\sim\tridist(v,1-e^{-\zeta})$.
For $0<p\le v$,
$\probability(V<p)\le e^{-\zeta v/p}\le[1+(e^\zeta-1)v/p]^{-1}=\probability(V'<p)$.
The second inequality holds because $e^{\zeta x}$ is convex in $x$ and equals
$1+(e^\zeta-1)x$ at $x=0$ and $x=1$, while $v/p\ge1$. Hence the number of
acceptances weakly decreases in distribution at every price, which preserves
feasibility. The interval still has a virtual hit with probability $1-e^{-\zeta}$.

(b) Keep the unit bidder, the deterministic bid and finitely many indexed bidders
with truncated bids. Partition a compact interval above $d$ into bins and apply part
(a) to each bin. The resulting finite market is feasible, so its optimal revenue is
at most $\tightratio$. By \cref{eq:tail}, the objective values converge as we include
more bidders, lift the truncation, exhaust the support of $\Lambda$ and refine the
bins.
\end{proof}

The market in \Cref{lem:limit-exists} is therefore extremal. The next lemma turns
slack in the reserve constraints into a higher objective value. We use it repeatedly
to contradict optimality.

\begin{lemma}
\label{lem:limit-slack}
Consider a limiting market with deterministic bid $d$, a positive probability of no
sale above $d$ and, if $d=0$, at least one ordinary bidder. Let $S_k(p)$ be the
probability that at least $k$ of all bids reach $p$, and fix $t>d$. Adding a
triangular bidder with cap $t$ and odds $a$ has the following effects.
\begin{enumerate}[label=(\alph*)]
\item The objective value increases by at least
$\frac{a}{t+a}\int_d^t(1-S_1(p))\diff p>0$.
\item The revenue at reserves above $t$ does not change, and the revenue at each
reserve in $[d,t]$ increases by at most
$a\bigl[1+\int_d^t(S_1(p)-S_2(p))\diff p/p\bigr]<\infty$.
\end{enumerate}
Hence, if the slack in the reserve constraints through $t$ is at least a positive
constant, some triangular bidder with cap $t$ can be added at a gain without
violating a constraint.
\end{lemma}
\begin{proof}
(a) The new bidder hits $t$ with probability $a/(t+a)$, independently of the others.
She then raises the maximum virtual value from its previous value, call it $W$, to at
least $t$. The gain is
$\frac{a}{t+a}\expectation[(t-W)_+]=\frac{a}{t+a}\int_d^t\probability(W<p)\diff p$,
and $W<p$ whenever no bid reaches $p$.

(b) At a reserve $r\in[d,t]$, she adds a sale at price $r$ with probability at most
$a/(r+a)$. She adds competition at $p\in(r,t]$ when she accepts $p$ and exactly one
other bidder does, which has probability $\frac{a}{p+a}(S_1(p)-S_2(p))$. This gives the
bound. For $d=0$ the integral is finite near zero: if exactly one bidder accepts $p$,
then the unit bidder or some ordinary bidder $i$ rejects it, so
$S_1(p)-S_2(p)\le p/(1+p)+F_i(p)=O(p)$. Reserves below $d$ earn at most as much as $d$,
since a sale is certain there.
\end{proof}

\begin{lemma}
\label{lem:limit-endpoints}
Let an extremal limiting market have a positive probability of no sale above its
deterministic bid $d$. It remains extremal if we replace each indexed bidder's
revenue curve beyond her last positive slope above $d$ by a chord to $(1,0)$. After
this change, $\arrev(d)=1$. Moreover, if an indexed bidder has a finite upper endpoint
$v>d$, her revenue curve has slope $v$ up to a positive quantile, followed by a strict
drop in slope. In particular, she has an atom at $v$.
\end{lemma}
\begin{proof}
Retain each indexed bidder's slopes above $d$ and join
the curve to $(1,0)$ by a chord. These slopes have mass less than one
since otherwise the minimum bid would exceed $d$. Bids weakly decrease
and the virtual maximum is unchanged. Slack at $d$ would let us raise
$d$ slightly by continuity and discard lower Poisson caps. Positive no-sale
probability above $d$ makes the gain strict. Hence $\arrev(d)=1$.

By \Cref{lem:limit-finite}, we may treat any
Poisson atom as a triangular bidder.
For an indexed bidder $i$ with finite upper endpoint $v>d$, fix $d<t<c<v$.
Clipping her bids at $c$ creates slack of at least $\kappa L_c$ at every reserve
through $t$,
where $L_c=\expectation[(V_i-c)_+]$ and $\kappa>0$ is the probability that
the unit bid reaches $v$ and all ordinary bidders other than $i$ reject $t$.

Suppose there is no atom at $v$ followed by a strict slope drop. Then
$\beta_c=r'_{i,+}(1-F_i(c))\to v$ as $c\uparrow v$.
If the outside virtual maximum $W\le\beta_c$, a maximizing quantile lies
in the unchanged part $q\ge1-F_i(c)$ by concavity. There is no loss for $W\ge v$ either.
Since $(r_i(q)-cq)_+\le L_c$,
\[
 0\le\expectation[\Pi_i(W)-\widehat\Pi_i(W)]
 \le L_c\probability(\beta_c<W<v)=o(L_c).
\]
Now add a triangular bidder with cap $t$ and odds $a$. Clipping at $c>t$ does not
change the number of acceptances at prices up to $t$, so the bounds in
\Cref{lem:limit-slack} do not depend on $c$. If $a$ is $L_c$ times a small enough
constant, the slack $\kappa L_c$ covers the additional reserve revenue. The gain is
then proportional to $L_c$ and exceeds the loss $o(L_c)$ for $c$ close to $v$,
contradicting optimality.
\end{proof}

\Cref{lem:limit-exists,lem:limit-finite,lem:limit-endpoints} prove \Cref{lem:attain}.

\begin{lemma}
\label{lem:limit-clip}
Consider any group of ordinary bidders in a limiting market with deterministic bid
$d$, possibly including the Poisson component. \Cref{lem:cap} holds for this group at
every cap level $c>d$ and outside option $d\le w\le c$, and \cref{eq:survival-bound}
holds above $d$.
\end{lemma}
\begin{proof}
For indexed bidders, \Cref{lem:cap} follows by monotone convergence
of both payoffs along finite prefixes. It remains to treat the Poisson component, whose payoff
function we denote by $\Pi_{\poisslabel}$. Send each Poisson point $(v,u)$ with $v>c$ to
$(c,cu/v)$. This clips its bid at $c$ and adds
$\poissloss=\int(v/c-1)_+\diff\Lambda(v)$ to the mean number of virtual hits for $d<p\le c$. For $d\le w\le c$,
\[
 c-\widehat\Pi_{\poisslabel}(w)
 =\int_w^c e^{-\Lambda([p,\infty))-\poissloss}\diff p
 =e^{-\poissloss}\bigl[\Pi_{\poisslabel}(c)-\Pi_{\poisslabel}(w)\bigr].
\]
Summing excesses gives $\Pi_{\poisslabel}(c)\le c(1+\poissloss)\le ce^{\poissloss}$.
Thus \cref{eq:shortfall} holds for the Poisson component with the factor
$c/\Pi_{\poisslabel}(c)$. The product argument of \Cref{lem:cap} now applies to the whole group.

Clip at $p>d$. Almost surely only finitely many bids exceed $(p+d)/2$,
so a supremum of $p$ among clipped virtual values must be attained.
This happens exactly when some bid reaches $p$, also for Poisson points.
Hence $\widehat\Pi'_-(p)=1-S_1(p)$, and \cref{eq:survival-bound} follows
as in \Cref{cor:survival}.
\end{proof}

\section{Local Optimality at the Highest Remaining Cap}
\label{app:variations}
We use the notation of \Cref{sec:local} and assume
$\remmean\ge1$ and $\normexcess>0$. Recall the ratio
$\clipratio=A\normreject(B)/K(1)$ from \cref{eq:clip-nontri}. Throughout this
appendix, $\xi=1/B$ and $\eta=1-\xi$, and $F_{-i}(p)$ is the probability that all
remaining bidders other than $i$, including the deterministic bid $d$, reject $p$.
Some letters are used locally: $b$ is a price at which we compare bidder $i$ with the
other remaining bidders, $\alpha$ is a quantile, and $s$ and $t$ are prices unless
stated otherwise.

\subsection{Ruling out ties}
\label{app:ties}

No two triangular bidders share a cap. Suppose instead that two of them have
cap $\capval>\certainbid$ and odds $\odds_1,\odds_2$, counting a Poisson atom as
a triangular bidder (\Cref{lem:limit-finite}). Replace them by one triangular
bidder with cap $\capval$ and odds
$\widehat\odds\deq\odds_1+\odds_2+\odds_1\cdot\odds_2/\capval$. Since
$1+\widehat\odds/\capval=(1+\odds_1/\capval)\cdot(1+\odds_2/\capval)$, she hits
$\capval$ with the probability that at least one of the two hits it, so the
objective is unchanged.

The probability that both reject $\price\le\capval$ has reciprocal
$(1+\odds_1/\price)\cdot(1+\odds_2/\price)
=1+(\odds_1+\odds_2+\odds_1\cdot\odds_2/\price)/\price
\ge1+\widehat\odds/\price$, so the new bidder rejects $\price$ with at least this
probability. Hence the number of acceptances falls stochastically at every
price, and no reserve revenue increases. Moreover, the competition between the
two disappears. For a fixed $\intprice\in(\certainbid,\capval)$, this lowers the
revenue at every reserve through $\intprice$ by at least
\begin{align*}
 \int_{\intprice}^{\capval}
 \frac{\odds_1\cdot\odds_2}{(\price+\odds_1)\cdot(\price+\odds_2)}\cdot
 \probability(\text{all other bidders reject }\price)\diff\price>0,
\end{align*}
because the probability of no sale is positive above $\certainbid$
(\Cref{lem:attain}). By \Cref{lem:limit-slack}, a triangular bidder with cap
$\intprice$ and small odds then increases the objective without violating a reserve
constraint. This contradicts optimality.

\subsection{Splitting off the lowest positive slopes}
\label{app:split}

Let $i$ be a nontriangular bidder with cap $B$. Her slopes above $d$
end at quantile $\alpha$, where the bid is $v_\alpha=b_i(\alpha)$ and
the final chord has slope $-a_\alpha=-\alpha v_\alpha/(1-\alpha)$.
The left slope $\beta_\alpha$ there satisfies
$d\le\beta_\alpha\le\beta$ and $\beta_\alpha<v_\alpha$.
For fixed $0\le b<B$, write
$\underline a(p)=(p-b)/(1-p/B)$ for $b\le p<B$ and $t_c=b+c(1-b/B)$.

\paragraph{How often the other bidders reject.}
The outside odds $p(1-F_{-i}(p))/F_{-i}(p)$ are nonincreasing in $p$.
To see this, expand the reciprocal product and the Poisson exponential
and apply the final-chord bound to each bidder.
For $0<b\le\beta$, \cref{eq:clip-nontri} gives
$\expectation[\max\{b,W\}]\ge t_\gamma$, because $(W-b)_+/(B-b)$ is nonincreasing in
$b$.
For $b<p_0\le\expectation[\max\{b,W\}]$, \cref{eq:survival-bound} gives the first
inequality in
\begin{equation}\label{eq:outside-odds}
 F_{-i}(b+)\le\frac{b}{p_0}\probability(W\le b)
 \le\frac{b(B-p_0)}{p_0(B-b)}=\frac{b}{b+\underline a(p_0)},
\end{equation}
and the second uses
$p_0\le b\,\probability(W\le b)+B\,\probability(W>b)$.

\begin{lemma}
\label{lem:split}
Let $b=\beta_\alpha$. Then $b>0$, $q(B-b)\le\alpha(v_\alpha-b)$, and
\begin{equation}\label{eq:split-bound}
 \max\{\alpha,b/v_\alpha\}(v_\alpha-b)
 \le\frac{b^2}{A+\min\{b,A\}\log(1+\underline a(t_\gamma)/b)}.
\end{equation}
\end{lemma}

The left side of \cref{eq:split-bound} is at least
$\alpha(v_\alpha-b)=\expectation[(\phi_i-b)_+]$, the contribution of bidder $i$'s
virtual values above $b$. The lemma thus says that this contribution is small when her
lowest positive slope is small. To prove it, we move a small part of her lowest
positive slopes to a new bidder.

\paragraph{The split.}
Fix $\beta_\alpha<s<v_\alpha$. Retain $i$'s curve up to $\alpha'<\alpha$
close to $\alpha$ and redraw the chord to $(1,0)$. Give a new independent
bidder the curve
\[
 \frac{r_i(\alpha'+(1-\alpha')t)-r_i(\alpha')}{1-\alpha'}
 \qquad\left(0\le t\le\frac{\alpha-\alpha'}{1-\alpha'}\right)
\]
followed by her final chord (\Cref{fig:moves}(c)). Conditional on a miss of the retained
part, the new bidder restores exactly the removed distribution of slopes
above $d$. Thus the maximum virtual value has the same law. Since the
removed slopes are at most $s$, the new bid is stochastically dominated by
a triangular bid with cap $s$ and odds
$a=[r_i(\alpha)-r_i(\alpha')]/(1-\alpha)$.

\paragraph{The change in reserve revenue.}
The probability that all bidders except $i$ reject $p$ is $F(p)F_{-i}(p)$.
For $d\le r\le s$, adding the dominating bidder raises normalized revenue by
$a\bigl[r\rho_0(r)/(r+a)+\int_r^s\rho_1(p)\diff p/(p+a)\bigr]
\le a\bigl[\sigma(r)/(r+a)+C(s)/(s+a)\bigr]$,
since $(C(p)/(p+a))'=\rho_1(p)/(p+a)+(\sigma(p)+a\rho_0(p))/(p+a)^2$.

With $a_{\alpha'}=r_i(\alpha')/(1-\alpha')$, the drop in odds is
$a_\alpha-a_{\alpha'}=a+a_{\alpha'}(\alpha-\alpha')/(1-\alpha)\ge a(1+a_{\alpha'}/s)$
since $(1-\alpha)a\le s(\alpha-\alpha')$. On $[s,v_\alpha]$ this saves competition
when exactly one other bidder accepts, with probability $\singprob_{1,-i}(p)$.
Let $\alpha'\uparrow\alpha$.
Using $C(s)/s\le\rho_0(s)=\widetilde F(s)F_{-i}(s)s/(s+a_\alpha)$
and the acceptance derivative $p/(p+a_\alpha)^2$, we compare the revenue added by the
new bidder with the competition saved. After division by common factors, optimality
requires
\begin{align*}
  \splitprice^2
  \ge \int_{\splitprice}^{\joinprice}
      \frac{\price \singprob_{1,-\bidderidx}(\price)}{\rejectfunc(\splitprice) \outsiderej(\splitprice)}
      \, \frac{(\splitprice + \odds_{\rightquantile})^2}{(\price + \odds_{\rightquantile})^2} \diff\price .
\end{align*}
Otherwise the split creates uniform slack through $s$ without raising
revenue at higher reserves, so by \Cref{lem:limit-slack} a small triangular bidder
at $s$ improves the objective.

\paragraph{Letting $s$ tend to $\beta_\alpha$.}
Let $b=\beta_\alpha$. Applying $r^{-1}-1\ge-\log r$ to the individual
rejection probabilities (the Poisson contribution is exact) gives
$p\singprob_{1,-i}(p)\ge F(p)F_{-i}(p)(A-p\log F_{-i}(p))$.
Since $p\ge s>b$ and $r(A-\min\{b,A\}\log r)$ increases on $(0,1]$,
monotonicity of $F$ and $F_{-i}$ bounds the first fraction below by $A-\min\{b,A\}\log F_{-i}(s)$.
As $s\downarrow b$, the integral of the second fraction tends to
$(b+a_\alpha)(v_\alpha-b)/(v_\alpha+a_\alpha)
=[\alpha+(1-\alpha)b/v_\alpha](v_\alpha-b)$, which is at least the left side of
\cref{eq:split-bound}.
Thus $b>0$, since otherwise the integral stays positive as $s\downarrow0$.
Now \cref{eq:outside-odds} with $p_0=t_\gamma$ yields \cref{eq:split-bound}. Finally,
integrating bidder $i$'s slopes minus $b$ gives $q(B-b)\le\alpha(v_\alpha-b)$, which
completes the proof of \Cref{lem:split}.

\subsection{Reducing the cap-hit probability}
\label{app:delete}

Reducing the mass at the highest cap lowers virtual surplus but also removes
competition at lower reserves. \Cref{lem:delete} compares the two effects.

\paragraph{Weights for the removed acceptances.}
Delete the first $\varepsilon<q$ quantiles of a nontriangular top bidder $i$
(\Cref{fig:moves}(d)).
For $\varepsilon\le z\le\alpha$ replace $(z,r_i(z))$ by
$((z-\varepsilon)/(1-\varepsilon),(r_i(z)-\varepsilon B)/(1-\varepsilon))$
and redraw the final chord. The remaining mean falls to
$(\mu-\varepsilon B)/(1-\varepsilon)$.

Fix $0<b\le\beta$ and $b\le t<B$. We measure the removed acceptances by a weight
$\omega$: the probability that bidder $i$ accepts $p\le B$ drops by at least
$\varepsilon B F_i(p)\omega(p)$. There are two choices of $\omega$. Both are constant
below $t$, and on $[t,B]$ they are given by
\[
 p\omega(p)=
 \begin{cases}
  [1+\kappa(1/p-\xi)]^{-1} & \text{(chord)},\\
  1+\kappa(1/p-\xi) & \text{(slope)}.
 \end{cases}
\]
The chord weight uses only the final chord of bidder $i$'s revenue curve. The slope
weight also uses that her positive slopes are at least $b$. It is larger, but it is
available only for $b\le\beta_\alpha$ and under further conditions, and we use it when
$b$ is small.
For the chord weight take $0\le\kappa\le B$ and
$\alpha(v_\alpha-p)_+\le\kappa(1-p\xi)$ throughout $[t,B]$.
For the slope weight take $b\le\beta_\alpha$, $t\ge v_\alpha$,
$\omega(t)\le1/v_\alpha$ and $0\le\kappa\le\min\{b,A,\eta t a_0(1-t^2/(t+a_0)^2)\}$.
Up to $v_\alpha$, the final chord (extrapolated if necessary) gives weight
$1/[p+\alpha(v_\alpha-p)]$, enough for either choice.
Above $v_\alpha$, the cutoff $z$ in the original quantiles solves
$r_i(z)-pz=\varepsilon(B-p)$. If the intervening slopes are at least $b$,
then $1-F_i(p)-z\ge\varepsilon(B-p)/(p-b)$,
so the drop
$[1 - \rejectfunc_{\bidderidx}(\price) - \delquantile + \smalltol \rejectfunc_{\bidderidx}(\price)] / (1 - \smalltol)$
provides weight at least
$1/B+(B-p)/[B(p-b)]\ge1/p+b(1/p-\xi)/p$.
This gives the slope weight, including its constant part. For the chord
weight take $b=0$ in this estimate, since $\omega(p)\le1/p$.

\begin{lemma}
\label{lem:delete}
Suppose that bidder $i$ attains $B$. If she is nontriangular, let $\omega$ be one of
the two weights above and $\eta_i=\eta$. If she is triangular with odds $a$, let
$\omega(p)=1/(p+a)$ and $\eta_i=(1-q)\eta$. For $\testres\in[\certainbid,\topcap]$,
define
\begin{align}
  \delsaving_{\testres}
  \deq \testres \fullzero(\testres) \delweight(\testres)
       + \int_{\testres}^{\topcap}
         \bigl[\excessfunc'(\price) - \normreject(\price) \outsiderej(\price)\bigr]
          \delweight(\price) \diff\price .
  \label{eq:delete-saving}
\end{align}
Then
\begin{align}
  \delsaving_{\certainbid} \le \relmeanloss \scaleder_{\certainbid} .
  \label{eq:delete-bound}
\end{align}
The same bound holds if $\topcap$ is finite but not attained, with $\eta_i=\eta$,
$F_{-i}=1-\survfunc$, and $\omega(p)=1/\max\{p,t\}$ for any $0<t<B$.
\end{lemma}

\paragraph{Proof for an attained cap.}
For a triangular bidder, reduce the odds $a$ at fixed $B$ instead of deleting
quantiles. We measure all effects per unit of $\varepsilon B$ or of odds reduction.
The normalized saving at reserve $\testres\in[\certainbid,\topcap]$ is at least
$\delsaving_{\testres}$, because the bracket in \cref{eq:delete-saving} is $F_i(p)$
times the normalized probability of exactly
one outside acceptance. The first-order relative loss in $\mu$ is at most
$\eta_i$. For a nontriangular bidder, this holds because the mean falls by
$\varepsilon(B-\mu)$ to first order and $\mu\ge1$. For a triangular bidder, it follows
from \cref{eq:miss-mean}.

The bound now follows as in \Cref{subsec:trading}, by comparing the saving with
upward rescaling. First, the comparison is tightest at the floor bid. Integration by parts together with $\excessfunc \le \price \fullzero$
and \cref{eq:scale-id} gives
\begin{align*}
  \delsaving_{\testres} - \relmeanloss \scaleder_{\testres}
  - (\delsaving_{\certainbid} - \relmeanloss \scaleder_{\certainbid})
  \ge \int_{\certainbid}^{\testres} \fullzero(\price) \,
      \left[\delweight(\price) + \price \delweight'(\price)
            + \relmeanloss \, \left(\frac{\totalodds}{\price} + \price \expcount'(\price)\right)\right]
      \diff\price
  \ge 0 .
\end{align*}
Only the slope weight can give $(p\omega)'<0$, namely $-\kappa/p^2$ above
$t$. The last restriction on $\kappa$ lets the unit bidder offset this
term since $p(1-p^2/(p+a_0)^2)$ increases. Since $B$ is attained, a small upward rescaling crosses no fixed cap
(\Cref{subsec:trading}). If \cref{eq:delete-bound}
failed, the savings would fund upward rescaling at a rate above $\eta_i$,
uniformly by the scale expansion (\Cref{app:scale-identity}) and continuity of the
fixed probabilities on the affected interval. This would increase $\mu$.

\paragraph{Proof for an unattained supremum.}
We delete mass from bidders whose caps approach $B$.
Since $\lambda(p)\ge A/(p+A)$, $\slackfunc+A\widetilde F$ is nondecreasing
on $[1,B]$. Thus \cref{eq:clip-lower} gives
$\slackfunc(B)\ge1-\Delta+A-K(1)=\lambda\Delta>0$,
leaving uniform slack just below $B$ by left continuity.

Take bidders with caps $v_i\uparrow B$ and top masses $q_i$, using the
triangular replacements of Poisson bins $[v_i,B]$ from \Cref{lem:limit-finite}
if needed. Each replacement preserves feasibility and lowers $\mu$ by at most
$q_i(B-v_i)=o(q_i)$. For $p>d$, $F_i(p)\to1$ by summability for indexed
bidders or vanishing bin mass for Poisson bids, so $q_i\to0$.

Deleting the first $\varepsilon_i=q_i/2$ quantiles leaves a mean of at least
$(\mu-\varepsilon_i B-o(q_i))/(1-\varepsilon_i)$,
so the relative loss per unit $\varepsilon_i v_i$ is at most $\eta+o(1)$.
For $p\ge d$, $\alpha(v_\alpha-p)_+\le e_i\deq\int_d^B(1-F_i(x))\diff x\to0$
(with $\alpha=q_i$ for a triangular bidder), so weight $1/(\max\{p,t\}+e_i)$
suffices through $v_i$. Replacing a bin cannot lower $\rho_0$. As $F_{-i}\to1-\survfunc$,
the integrals in \cref{eq:delete-saving} converge uniformly by bounded convergence.
If scaling crosses a fixed cap, first clip at $B$ divided by the scale factor.
This lowers $\mu$ by $o(\varepsilon_i)$ by \cref{eq:clip}, since $\survfunc(p)\to0$ as
$p\uparrow B$. The comparison with rescaling is then the same as for an attained cap.

\subsection{Consequences for the next bidder}
\label{subsec:other-bidders}

Clipping and splitting imply that the other remaining bidders bid high often. We now
combine this with the deletion bound \cref{eq:delete-bound}.

\paragraph{A comparison under increasing weights.}
Suppose that $p_0$ is a lower bound on $\expectation[\max\{b,W\}]$. Under every
nondecreasing weight, the other bidders accept prices at least as much as a single
bid of $p_0$ would. That is, for $0<b\le p_0\le\expectation[\max\{b,W\}]$ and
nondecreasing $g\ge0$,
\[
 \int_b^B g(p)\bigl(\indicator_{\{p>p_0\}}-F_{-i}(p)\bigr)\frac{\diff p}{p}
 \ge g(p_0)\left[\int_b^B(1-F_{-i}(p))\frac{\diff p}{p}-\log\frac{p_0}{b}\right]\ge0
\]
by monotonicity and \cref{eq:survival-bound}. For $b=0<p_0$ take limits. The case $p_0=0$ is immediate.

\paragraph{The triangularity test.}
To prove that the top bidder is triangular, we suppose the contrary and derive a
contradiction from \cref{eq:other-bound} below. This inequality has free parameters,
so it suffices to find admissible parameters for which its right side is positive.

We first need a price $p_0\le\expectation[\max\{b,W\}]$.
Take $0<b\le\min\{1,A,\beta_\alpha\}$ and $0<c\le\gamma$ for a nontriangular
top bidder. Clipping gives $\expectation[\max\{b,W\}]\ge t_c=b+c(1-b\xi)$.
Let $\ell=1/c-\xi$, so $\underline a(t_c)=c/(1-c/B)=1/\ell$. Define
\begin{equation}\label{eq:outside-price}
 e_b=\frac{b^2}{A+2b/(1+2b\ell)},\quad
 m_b=\min\left\{1,\frac{e_b}{1-b\xi}\right\},\quad
 p_0=\max\left\{t_c,\frac{1-m_b}{1-\xi m_b}\right\}.
\end{equation}
Alternatively, we may set $m_b=1$, and we must do so unless $b=\beta_\alpha$. The two
terms in $p_0$ come from clipping and from splitting. For small $b$, the bound $m_b$ is
small and the second term is close to one. For large $b$, the first term is large.

To justify $m_b$, note that at $b=\beta_\alpha$, \cref{eq:split-bound} bounds both
$\alpha(v_\alpha-b)$ and $b(1-b/v_\alpha)$ by $e_b$, since
$\underline a(t_\gamma)\ge\underline a(t_c)=1/\ell$ and $\log(1+t)\ge2t/(2+t)$.
Also $\alpha v_\alpha\le1$ by feasibility, as $v_\alpha>1$ implies
$\alpha v_\alpha\widetilde F(v_\alpha)\le\slackfunc(v_\alpha)\le\slackfunc(1)<1$.
Thus $\alpha(v_\alpha-p)_+/(1-p\xi)$ is nonincreasing and at most $m_b$
on $[b,B)$, allowing $\kappa=m_b$ in the chord weight.

For either choice of $m_b$, bidder $i$'s contribution above $t$ satisfies
$\expectation[(\phi_i-t)_+]\le m_b(1-t\xi)$ on $[b,B]$
by convexity and the endpoint bounds. Evaluating at $\max\{b,W\}$ and averaging gives
$1\le\mu\le m_b+(1-\xi m_b)\expectation[\max\{b,W\}]$,
so $p_0\le\expectation[\max\{b,W\}]$.
For an unattained cap set $b=m_b=0$, $p_0=1$ and $F_{-i}=1-S_1$.

\begin{lemma}\label{lem:triangularity}
Suppose that the cap is unattained or the top bidder is nontriangular. Let $b$ and
$p_0$ be as in \cref{eq:outside-price}, or $b=0$ and $p_0=1$ for an unattained cap. Let
$b\le t\le p_0\le p_1\le B$, $t>0$, and $0\le\theta\le\eta$.
For a weight $\omega$ admissible in \Cref{lem:delete}, set
$\omega_\theta(p)=\omega(p)+\theta\lambda(p)$ and
\begin{align*}
 h(p)&=\widetilde F(p)\bigl[p\omega(p)+\theta A+
 A\bigl(\omega_\theta(t)-\omega_\theta(\max\{p,t\})\bigr)\bigr],\\
 s(t)&=t-\frac{C_{\mathrm f}(p_0)-\int_t^{p_0}\widetilde F(v)\diff v}{\widetilde F(t)}.
\end{align*}
Optimality requires
\begin{align}
0\ge{}&\omega(t)C_{\mathrm f}(t)-\theta K(t)-(\eta-\theta)K(1)
 +A\int_t^B\widetilde F(p)\omega(p)\frac{\diff p}{p}
 +h(p_1)\log\frac{p_0}{t}\notag\\
 &-s(t)\int_t^{p_1}\frac{h(p_1)-h(p)}{p^2}\diff p
 -\left[\int_0^t\frac{h(p)}{p+\underline a(p_0)}\diff p
       -h(p_1)\log\frac{t+\underline a(p_0)}{b+\underline a(p_0)}\right]_+ .
 \label{eq:other-bound}
\end{align}
\end{lemma}
\begin{proof}
We first derive \cref{eq:deletion-comparison} below, which also holds for triangular
top bidders, and then use that the other bidders bid high often. Let
$g(p)=\widetilde F(p)(p\omega(p)+\theta A)$ and extend $C,\rho_0$ by zero below $d$.
Integrate \cref{eq:delete-saving} by parts and use \cref{eq:scale-id} with
$\rho_0\le\widetilde F F_{-i}$. Drop $-\omega_\theta'C$ below $t$.
Above $t$, competition with one fixed bidder gives
$C(p)-C_{\mathrm f}(p)\ge A\int_p^B\widetilde F(v)S_1(v)\diff v/v$.
Exchanging integrals and using $K'=-A\widetilde F/p-\lambda'C_{\mathrm f}$ gives
\begin{align}
 J_d-\theta D_d\ge{}&\omega(t)C_{\mathrm f}(t)-\theta K(t)
      +A\int_t^B\widetilde F(p)\omega(p)\frac{\diff p}{p}\notag\\
 &+\int_0^B\bigl[g(p)(\indicator_{\{p>t\}}-F_{-i}(p))
             +(h(p)-g(p))S_1(p)\bigr]\frac{\diff p}{p}.\label{eq:deletion-comparison}
\end{align}
Here $J_d-\theta D_d\le(\eta-\theta)K(1)$ by \cref{eq:delete-bound,eq:scale-bound}.
Since $S_1\ge1-F_{-i}$ and $h\ge g$ with equality below $t$, the last integral is at least
$\int_0^B h(p)(\indicator_{\{p>t\}}-F_{-i}(p))\diff p/p$.
For the slope weight $-A\omega'\ge A/p^2$ offsets $(p\omega)'=-\kappa/p^2$
above $t$, so $h$ is nondecreasing for either weight.

For $p\ge t$ we need an upper bound on $1-F_{-i}(p)$. The same competition estimate gives
\[
 M(p)=\frac{C_{\mathrm f}(p)+A\int_p^B\widetilde F(v)(1-F_{-i}(v))\diff v/v}
 {\widetilde F(p)}\le\frac{C(p)}{\widetilde F(p)}\le pF_{-i}(p).
\]
Since $p\lambda(p)\le A$, $M'(p)=1+[AF_{-i}(p)-\lambda(p)M(p)]/p\ge1$ almost everywhere.
The comparison with $\widetilde F$ gives $M(t)\ge t-s(t)$, so
$p(1-F_{-i}(p))\le p-M(p)\le s(t)$ for $p\ge t$.

Subtract $h(p_1)$ on $[b,B]$. The constant contributes at least
$h(p_1)\log(p_0/t)$ by comparison with a constant weight. Apply the bound above
on $[t,p_1]$ and drop the nonnegative remainder above $p_1$.
For $b>0$ set $k=(b+\underline a(p_0))F_{-i}(b+)/b\le1$ by \cref{eq:outside-odds}.
Monotone odds give $F_{-i}(p)/p\le k/(p+\underline a(p_0))$ below $b$ and the
reverse above. Multiplying by $h(p_1)\indicator_{\{p>b\}}-h(p)$ gives a lower
bound throughout $(0,t)$. Integrating and minimizing over $k\in[0,1]$
gives the positive part in \cref{eq:other-bound}. For $b=0$ the remainder
below $t$ is nonnegative.
\end{proof}

\begin{lemma}
\label{lem:triangular-top}
Suppose that a triangular bidder with odds $a$ and cap-hit probability $q$ attains
$B$. Let $\bar q=1-q$, $u=qB$, and $y=1-a\eta$ as in \cref{eq:target}.
\begin{enumerate}[label=(\alph*)]
\item The reserve excess satisfies
\begin{equation}\label{eq:tri-delta}
 \Delta\le 1-y+\eta\left(1-(1+\lambda)\Delta-\frac{A\lambda\eta}{2}\right).
\end{equation}
\item Let $\bar q_*=1-u_*/B=C_{\mathrm f}(B)/(B\widetilde F(B))$ be the miss
probability at which a cap at $B$ binds. If her cap is slack, then
\begin{equation}\label{eq:slack-bound}
 \bar q>\bar q_*>\frac1{1+\lambda(B)},\qquad
 (1+\lambda(B))\bar q_*-1\ge\tau\xi\bar q(\bar q_*-A\eta)
\end{equation}
whenever $0\le\tau\le A$ and
$\tau(1-p^2/(p+a)^2)\le A+p^2\lambda'(p)$ on $[d,B]$.
\end{enumerate}
\end{lemma}

\paragraph{Proof of part (a).}
We have $a=u/\bar q$, $u\le u_*\le1-\Delta$ and $0<y\le\expectation[W]$
by \cref{eq:allow,eq:target}. Take $\theta=0$, $t=y$, $\omega(p)=1/(p+a)$
in \cref{eq:deletion-comparison}. The $g$ term is nonnegative by comparison
at $b=0$, $p_0=y$ since $g(p)=p\widetilde F(p)/(p+a)$ increases. Using $S_1(p)\ge a/(p+a)$ and $\bar q=1/(y+a)$ gives
\begin{align*}
 \frac{J_d}{\bar q}
 &\ge C_{\mathrm f}(y)+A\int_y^B\widetilde F(p)
       \left(\frac1p-\frac{p-y}{(p+a)^2}\right)\diff p\\
 &\ge\Delta-\int_y^1\widetilde F(p)\diff p+A\int_1^B\widetilde F(t)\frac{\diff t}{t^2}
 \ge\Delta-(1-y)+A\eta(1+\lambda\eta/2).
\end{align*}
Indeed $C_{\mathrm f}'=(1+A/p)\widetilde F$ and $t=(p+a)/(y+a)$ maps
$[y,B]$ to $[1,B]$ with $p\le t$ in the subtracted term. Finally,
$\widetilde F(t)\ge1+\lambda\frac{t-1}{t}$ for $t\ge1$.
Since $J_d\le\bar q\eta K(1)$ by \cref{eq:delete-bound,eq:scale-bound}, this gives
\cref{eq:tri-delta}.

\paragraph{Proof of part (b).}
A slack cap can be raised. We offset the added competition at lower reserves by
reducing the odds $a$ and by scaling down all remaining bids. The next identity
compares these savings across reserves.
Integrate \cref{eq:delete-saving} by parts with $\widetilde F F_{-i}=(1+a/p)\rho_0$.
Then \cref{eq:scale-id} and the bounds on $\tau$ give
\[
 \begin{aligned}
 &D_r+\tau J_r-K(B)-\frac{\tau C_{\mathrm f}(B)}{B+a}
 +\left(1+\lambda(r)-\frac{\tau}{r+a}\right)\sigma(r)\\
 &\quad=\int_r^B\Bigl\{(A-\tau)\sigma(p)
 +\bigl[A+p^2\lambda'(p)-\tau(1-p^2/(p+a)^2)\bigr]C(p)\Bigr\}\frac{\diff p}{p^2}\ge0.
 \end{aligned}
\]

Reduce $a$ at rate $\tau$ and raise $B$ at rate $s$ before scaling
remaining bids down at unit rate. Taking $sq/B$ just above $1+\tau\bar q\eta$
increases $\mu$ by \cref{eq:miss-mean}. At lower reserves the normalized
payment derivative is $(sq/B)A\widetilde F(B)-D_r-\tau J_r$, since extra
competition requires exactly one fixed bidder to accept. 
Under common quantiles, a step of size $\varepsilon$ raises each of
the two highest bids by at most $s\varepsilon$. Comparing payments
pointwise gives
\[
 \arrev_\varepsilon(r)\le\arrev(r-s\varepsilon)+s\varepsilon<a_0
 \qquad\text{for } (1-\varepsilon)B<r\le(1-\varepsilon)(B+s\varepsilon).
\]
The strict inequality holds for small $\varepsilon$ by slack and left
continuity at $B$, since $r-s\varepsilon$ approaches $B$ uniformly from
below. Only fixed bidders can meet higher reserves.
Optimality forces
$K(B)+\tau C_{\mathrm f}(B)/(B+a)\le A\widetilde F(B)(1+\tau\bar q\eta)$,
or all near-binding reserves would have uniformly negative derivatives.
Dividing by $B\widetilde F(B)$ and using $B/(B+a)=\bar q$ gives the weak inequality in
\cref{eq:slack-bound}. At $\tau=0$
the comparison is strict since reserves near $B$ retain slack,
leaving a uniformly positive integral in \cref{eq:scale-id}.

\subsection{The identity for the scale derivative}
\label{app:scale-identity}

We derive \cref{eq:scale-id} in \Cref{lem:scale} from \cref{eq:scaled-revenue}. At
$\scalefactor=1$, the integral in \cref{eq:scaled-revenue} is the normalized
competition that the remaining bidders add, so
\begin{align}
  \excessfunc(\testres) - \excessfunc_{\fixedsub}(\testres)
  &= \int_{\testres}^{\topcap} \normreject(\price) \cdot
     \left[\frac{\totalodds \cdot \survfunc(\price)}{\price}
           + \survtwo(\price)\right] \diff\price, \notag \\
  \slackfunc(\testres) - \reserveslack(\testres)
  &= \testres \cdot \normreject(\testres) \cdot \survfunc(\testres)
     + \excessfunc(\testres) - \excessfunc_{\fixedsub}(\testres) .
  \label{eq:remaining-effect}
\end{align}

Now differentiate \cref{eq:scaled-revenue} at $\scalefactor = 1$, using
$\price \cdot \normreject'(\price) = \expcount(\price) \cdot \normreject(\price)$.
The first two terms contribute
$-\testres\cdot\slackfunc'(\testres)
+(1+\expcount(\testres))\cdot\testres\cdot\normreject(\testres)\cdot\survfunc(\testres)$.
The third contributes
\begin{align*}
  &\int_{\testres}^{\topcap} \bigl(1+\expcount(\price)\bigr) \cdot
    \normreject(\price) \cdot
    \left[\frac{\totalodds \cdot \survfunc(\price)}{\price}
          + \survtwo(\price)\right] \diff\price
  - \totalodds \int_{\testres}^{\topcap}
    \frac{\normreject(\price) \cdot \survfunc(\price)}{\price} \diff\price \\
  &\quad= \bigl(1+\expcount(\testres)\bigr) \cdot
  \bigl[\excessfunc(\testres) - \excessfunc_{\fixedsub}(\testres)\bigr]
  + \int_{\testres}^{\topcap} \left[\expcount'(\price) \cdot
    \bigl(\excessfunc(\price) - \excessfunc_{\fixedsub}(\price)\bigr)
    - \frac{\totalodds \cdot \normreject(\price) \cdot \survfunc(\price)}{\price}
    \right]\diff\price ,
\end{align*}
where we substitute
$\expcount(\price) = \expcount(\testres) + \int_{\testres}^{\price} \expcount'(\intprice) \diff\intprice$,
interchange the order of integration, and use the first line of
\cref{eq:remaining-effect}. By its second line and the first identity in
\cref{eq:scale-coeff}, all terms evaluated at $\testres$ add up to
$\scalecoeff(\testres)-(1+\expcount(\testres))\cdot\reserveslack(\testres)$.
Finally, write $\scalecoeff(\testres)$ as $\scalecoeff(\topcap)$ plus the
integral of $-\scalecoeff'$ from \cref{eq:scale-coeff}. The terms with
$\excessfunc_{\fixedsub}$ cancel, and
$\fullzero = \normreject \cdot (1 - \survfunc)$ gives \cref{eq:scale-id}.

\paragraph{Uniformity.}
The first-order expansion in $\scalefactor$ is uniform over $\testres$ while the
scaled interval stays
below every fixed cap (by smooth extension to $0$). When $\topcap = \infty$,
only the unit bidder is fixed, so the first two derivatives of the integrand in
$\scalefactor$ are $\bigO(\price^{-2})$ by \cref{eq:tail} and those of the fixed
posted-price term are uniformly bounded.

\section{Induction over the Bidders}
\label{app:inductive-proof}
\Cref{app:uniform,app:first-two,app:induction} complete the proofs of
\Cref{lem:uniform,lem:first-two,lem:force}, respectively. As in \Cref{sec:repeat},
$\delta=A\Delta$ and $+$ denotes the update
after a miss. As in \Cref{app:variations}, $\xi=1/B$ and $\eta=1-\xi$. The same
update underlies both threshold comparisons. In this appendix, $w$ denotes
$1/\lambda$, not the seller's outside option.

\subsection{The upper threshold}
\label{app:uniform}

\subsubsection{The cap constraint and the update}
\label{subsec:cap-update}

Let $s_k=a_k/(1+a_k)$ be the probability that fixed bidder $k$ accepts price one, so
$\lambda=\sum_k s_k$.
For $t<1$, $U(t)=\prod_k(1-s_kt)^{-1}$ equals $\widetilde F(1/(1-t))$
up to the lowest fixed cap. Integrating $-\slackfunc'$ from $1$ to $B$ gives
\begin{align}
 \topcontrib\le \topcontrib_*=
 \frac{1-\normexcess-\int_0^\invcapgap \invreject(\intprice)\sum_k \odds_k \fixedsurv_k/(1-\fixedsurv_k \intprice)\diff \intprice}{\invreject(\invcapgap)} .
 \label{eq:cap-test}
\end{align}
Here $u=qB$ ($0$ for an unattained cap), with equality in \cref{eq:cap-test}
at a binding cap. The formula for $u_*$ also applies to trial caps.

\paragraph{Parameters.}
We describe one step of the induction by four parameters that range over bounded
sets. Two describe the fixed bidders: $\rho=\lambda/A$, the average probability,
weighted by odds, that a fixed bidder rejects price one, and $w=1/\lambda$. Two
describe the next bidder: $x=A\lambda\eta$, the scaled distance of her cap from the
target, and, if she is triangular, $z=A(1/y-1)$, the scaled drop of the target after
she misses.

Let $\delta_*$ be $\upperthresh$ in \Cref{lem:uniform} and $\lowerthresh$ in
\Cref{lem:force}, and define $x_*\deq1-\rho\cdot(1+w)\cdot\delta_*$.
Since $(1+\lambda)/A=\rho(1+w)$ and
$U(t)\ge1+\lambda t+(\lambda t)^2/2$ for $0\le t\le\eta$,
\cref{eq:clip-lower} gives $x(1+\lambda\eta/2)\le1-\rho(1+w)\delta$, which is
less than one if $\delta>0$ and at most $x_*$ if $\delta\ge\delta_*$.
For a triangular bidder, $y=1-a\eta=(1-u)/(1-q)$
by \cref{eq:target}. The intervals $[1/B,1]$ and
$[1,1/y]$ have lengths $wx$ and $z$ in units of $1/A$, so
\begin{align}
 u=\frac{z}{z+wx},\qquad
 \bar q=\frac{wx}{y(z+wx)},\qquad
 \frac1{z+wx}\ge\frac{1+\lambda\eta/2+\rho\delta/x}
                         {1+\lambda\eta+(\lambda\eta)^2/2}.
 \label{eq:tri-params}
\end{align}
The identities hold also for trials. In \cref{eq:cap-test}, bounding the integrand
below by $(A-\lambda)(1+\lambda t)$ gives
$(1-u)(1+\lambda\eta+(\lambda\eta)^2/2)\ge\Delta+A\eta(1+\lambda\eta/2)$.
Divide by $A\eta=wx$. Even the linear and constant bounds give
$z+(1-\rho)wx<1$ for $\delta>0$.

In \cref{eq:next} substitute $p=1-a\eta t$ below one and $1-1/p=\eta t$
above one. Both denominators become $1+a(1-\eta t)$. With
$r_A=A^+/A=1/y+\rho z/x$ we get
\begin{align}
 \frac{\delta}{y}
 &=z(1-L)+(1-u)\normreject(y)\frac{\delta^+}{r_A},\notag\\
 \lossint
 &=\int_0^1\left[1-\normreject(1-a\eta t)
    +A\,\frac{U(\eta t)-\normreject(1-a\eta t)}{1+a(1-\eta t)}\right]\diff t .
 \label{eq:update}
\end{align}
The numerator in \cref{eq:next} is $\Delta-(1-y)(1-L)$, the excess
after a miss and before renormalization. Thus the lower target relaxes the constraint
by $1-y$, and the added competition takes back the share $L$ of this relief.

\paragraph{A common bound for the two thresholds.}
Under weights $a_k/A$ the mean of $s_k$ is $1-\rho$. For $t<1$,
$s\mapsto t(1-s)/(1-st)$ is concave, so Jensen gives
\begin{align}
 t\cdot(\log U)'(t)=\sum_k a_k\cdot\frac{t\cdot(1-s_k)}{1-s_kt}
 \le\frac{\lambda t}{1-(1-\rho)t} .
 \label{eq:count-bound}
\end{align}
Define $r\deq(1-\rho)\cdot w=1/\lambda-1/A$. Then $r\le1$ by
$\lambda\ge A/(1+A)$, so the right side is at most $\lambda t/(1-\lambda t)$ for
$\lambda t<1$. Integrating from zero gives $U(t)\le(1-\lambda t)^{-1}$ on either
side of zero.
At $t=-z/A$ the two bounds give
\begin{align*}
 \normreject(y)\le\frac{1}{1+\rho z},\qquad
 \frac{\lambda^+}{\lambda}\ge\countgrowth
 \deq\frac{1}{1-\rho(1-y)}+wu ,
\end{align*}
since $\lambda(y)=(\log U)'(-z/A)/y$ and the new bidder accepts $y$
with probability $u$.

To bound $L$ from below, define $Q\deq1+(1+r)\cdot s/2+s^2/12$ for $s\ge0$. Then
$Q>s$, and \cref{eq:count-bound} gives
\[
 \frac{\diff}{\diff s}\log\frac{Q\,U(-s/\lambda)}{Q-s}
 \le \frac{1-s^2/12}{Q(Q-s)}-\frac1{1+rs}
 =-\frac{s^2(r^2/4+rs/6+s^2/144)}{(1+rs)Q(Q-s)}\le0.
\]
As $U(0)=1$, we get $1-U(-s/\lambda)\ge s/Q$. Taking $s=\lambda a\eta t/(1-a\eta t)\le\rho z$ gives
\[
 1-\normreject(1-a\eta t)\ge
 \frac{\rho zt}{1+(1-t)z/A+\rho zt\left(\frac{1+r}2+\frac{\rho z}{12}\right)}.
\]
Use this bound and $U(\eta t)\ge1+\lambda\eta t+(\lambda\eta t)^2/2$ in
\cref{eq:update}. After factoring out $t$, the bounds are convex
(products of reciprocals of positive affine functions, or an increasing
affine function over a decreasing positive one). Apply Jensen with density
$2t$ and mean $2/3$. With
$f(z)=1+[1+(2-\rho)w]\rho z/3+(\rho z)^2/18$, we get
\begin{align}
 L\ge\underline L
 &\deq\frac{1}{2f(z)}\left[\rho z
   +A\cdot\frac{\rho z+\lambda\eta(1+\lambda\eta/3)f(z)}{1+a(1-2\eta/3)}\right]
 \notag\\
 &=\frac{1}{2f(z)}\left[\rho z
   +\frac{x}{y}\cdot\frac{z+wx(1+\lambda\eta/3)f(z)}{z+wx(1+z/(3A))}\right],
 \label{eq:average}
\end{align}
where the second line uses $[1+a(1-2\eta/3)]/y=1+z/(wx)+z/(3A)$.

\paragraph{The threshold comparison.}
In both cases, we use \Cref{lem:uniform} to bound the excess after the miss by
$\excessbound=\upperthresh/A$. Write
\[
 \invupper(r,s)=\frac{1}{\totalodds\excessbound(Ar,\expcount s)}
       =r+\frac{4.5\rho rs}{r+1.8\rho s}+1.7\rho w .
\]
Thus $H(1,1)=1/\upperthresh$ and
$A\excessbound(A^+,\lambda^+)\le1/H(r_A,\countgrowth)$.
At $\delta^+=\upperthresh(A^+,\lambda^+)$, the right side of \cref{eq:update}
is below $\delta_*/y$ if
\begin{align}
 \scaleddrop(1-\underline{\lossint})
 +\frac{1-\topcontrib}{(1+\ratioeA \scaleddrop) \invupper(\oddsgrowth,\countgrowth)}
 < \delta_*/y .
 \label{eq:propagate-test}
\end{align}
Subtracting this comparison from \cref{eq:update} and using $r_A=A^+/A$ gives
\[
 \Delta-\frac{\delta_*}{A}
 < y(1-u)\normreject(y)\bigl[\Delta^+-\excessbound(A^+,\lambda^+)\bigr].
\]
This is \cref{eq:propagate} for $\delta_*=\upperthresh$. For
$\delta_*=\lowerthresh$ the right side is negative by \Cref{lem:uniform}, so
$\delta<\lowerthresh$. It therefore remains to verify \cref{eq:propagate-test}, which
\Cref{app:propagate} does for $\delta_*=\upperthresh$ and \Cref{app:binding} for
$\delta_*=\lowerthresh$.

\subsubsection{Triangularity of the top bidder}
\label{app:second-slope}

\begin{lemma}
\label{lem:second-slope}
Let $\delta_*=\upperthresh$ under the hypotheses of \Cref{lem:uniform}, or
$\delta_*=\lowerthresh$ under those of \Cref{lem:force}. If $\delta\ge\delta_*$, then
the highest remaining cap is attained, and every bidder attaining it is triangular.
\end{lemma}

The proof applies the triangularity test of \Cref{lem:triangularity}.
For $\delta_*=\upperthresh$, the hypotheses of \Cref{lem:uniform} and $1-\rho \le\lambda$ give
$0<\rho \le1$, $0<w\le5/4$, $\rho w\le5/7$, $1-\rho \ge0.6\rho w$ and $w(1-\rho )\le1$.
For $\delta_*=\lowerthresh$, we use
\begin{align}
 \lowerthresh=\frac{1}{1.2+\sqrt{2\rho }+0.5\rho +1.6\rho w}
 \qquad\text{if}\quad \ratioeA\le1/2,\quad \inve\le2/3,\quad \inve(1-\ratioeA)\le1/2 .
 \label{eq:lower-threshold}
\end{align}
Suppose $\delta\ge\delta_*$ and the highest remaining cap is unattained or
belongs to a nontriangular bidder. Since $K(1)\le A+x_*$, the definition of $\gamma$ in
\cref{eq:clip-nontri} gives
$c=(1+\lambda\eta+(\lambda\eta)^2/2)/(1+x_*/A)\le\gamma$.
Use \cref{eq:outside-price} with this $c$ and $b=\min\{1,\beta_\alpha\}$, where $m_b=1$
if $b=1$, or with $b=0$ for an unattained cap. For both thresholds $A\ge1.4$.

\paragraph{An upper bound on $b$.}

For $b>0$, use $t_c$ as the price in the weighted comparison of
\Cref{subsec:other-bidders} and in \cref{eq:outside-odds} to obtain
\[
 \Delta-(1-b)+A(1-1/t_c)
 \le\Delta-\int_b^1\widetilde F(p)\diff p
       +A\int_1^{t_c}\widetilde F(p)\frac{\diff p}{p}
 \le C(b)\le\frac{b^2\ell}{1+b\ell}.
\]
The first inequality follows from monotonicity and $\widetilde F(1)=1$.
Using $\Delta\ge\delta_*/A$ gives
\[
 b\le b_+\deq\min\left\{1,\frac{1-\delta_*/A+A(\ell-\eta)}
                                    {1+(A-1+\delta_*/A)\ell}\right\}.
\]

\paragraph{One comparison price.}
With $p_0$ from \cref{eq:outside-price}, take $t=p_0=p_1$, $\theta=0$
and the chord weight with $\kappa=m_b$ in
\cref{eq:other-bound}. The positive part is at most
$\int_0^b h(p)\diff p/(p+\underline a(p_0))\le\omega(t)\ell b^2/(2+\lambda)$,
since $\underline a(p_0)\ge\underline a(t_c)=1/\ell$ and $\widetilde F(p)\le p^\lambda$ below one.
Let $v=A(t-1)$ and multiply \cref{eq:other-bound} by $A/\omega(t)$.
Since $p\omega(p)\ge t\omega(t)$ for $p\ge t$, the combined integral
terms from $C_{\mathrm f}(t)$ and the tail are at least
\[
 A^2t\int_1^B\widetilde F(p)\frac{\diff p}{p^2}
 +A\int_1^t\widetilde F(p)\left(1+\frac{A(p-t)}{p^2}\right)\diff p
 \ge twx(A+x/2)+v-\frac{v^2}{2\min\{1,t\}}.
\]
Indeed $\widetilde F(p)\ge1+\lambda\frac{p-1}{p}$ above one. In the second
integral replace $\widetilde F$ by one, directly for $t\le1$ and by
Chebyshev's integral inequality for $t>1$, since both factors increase
and the second averages at least $1-v/2>0$ by $v\le wx\le5/4$.
Now use $\log t\ge t-1-(t-1)^2/(2\min\{1,t\})$.
As $K(1)\le A+x_*$ and $1/\omega(t)=t+m_b(1-t\xi)$, we obtain
\begin{equation}\label{eq:second-slope-test}
 0\ge\delta_*+v-\frac{v^2}{2\min\{1,t\}}
 -wx\left[t(x_*-x/2)+(A+x_*)m_b(1-t\xi)\right]
 -\frac{A\ell b^2}{2+\lambda}.
\end{equation}

By \cref{eq:outside-price}, the right side is an explicit function of
$\rho,w,x$ and $b$, and $b=0$ covers an unattained cap. For each threshold, it is
positive and bounded away from zero for all
$(\rho,w)$ satisfying the bounds above, $0\le x(1+\lambda\eta/2)\le x_*$ and
$0\le b\le b_+$. This is verified by computer (see the code repository). It contradicts
\cref{eq:second-slope-test} and proves \Cref{lem:second-slope}.

\subsubsection{Propagation of an excess}
\label{app:propagate}

\begin{proof}[Proof of \cref{eq:propagate}]
Suppose $\delta\ge\upperthresh$ and take $\delta_*=\upperthresh$.
The top bidder is triangular by \Cref{lem:second-slope}, so
\cref{eq:tri-delta}, multiplied by $A$, gives $z\ge zy\ge\upperthresh-wx(x_*-x/2)$.
The last expression is the right side of \cref{eq:second-slope-test}
at $b=0$, strictly positive even on the closed domain.
Thus $z$ and $u=z/(z+wx)$ are uniformly bounded away from zero.

For fixed $\rho ,w,x$, define
\[
 z_{\max}=\frac{1+\lambda \eta +(\lambda \eta )^2/2}{1+\lambda \eta /2+\rho \upperthresh/x}-wx,
 \qquad
 G(z)=\frac{1}{(1+\rho z)\invupper(1+(\rho w+\rho/x)z,\,1+wz/(z+wx))}.
\]
Then $z\le z_{\max}$ by \cref{eq:tri-params}. Since $\countgrowth\ge1+wu$,
the continuation term in \cref{eq:propagate-test} is at most $(1-u)G(z)$.
By concavity of the weighted harmonic mean, $\invupper$ is increasing and
concave. Hence $G$ is convex as a product of positive decreasing convex
functions. Since $G(0)=\upperthresh$, its chord on $[0,z_{\max}]$ gives
$(\upperthresh-G(z))/z\ge(\upperthresh-G(z_{\max}))/z_{\max}$.

Likewise $f(z)\le1+(f(1)-1)z$ since $z<1$, and \cref{eq:average} with
$f(z)\ge1+z/(3A)$ gives $2f(z)\underline L\ge\rho z+x/y=x+\rho(1+wx)z$.
After multiplying \cref{eq:propagate-test}
by $1/u$ and rearranging, it suffices to show
\[
 \upperthresh+wx\frac{\upperthresh-G(z_{\max})}{z_{\max}}>
 (z+wx)\left(1-\rho w\upperthresh-\frac{x+\rho (1+wx)z}{2[1+(f(1)-1)z]}\right).
\]
Set $z=s z_{\max}$ and clear positive denominators. The left side minus
the right becomes a polynomial in $(\rho,w,x,s)$. It is positive for $0<\rho\le1$,
$0<w\le5/4$, $0<x\le1$ and $0<s\le1$, which is verified by computer (see the code
repository).
\end{proof}
\subsection{The first two bidders and the numerical upper bound}
\label{app:first-two}

This subsection proves \Cref{lem:first-two} in three steps.
\Cref{subsec:common-shape} shows that the first two bidders are triangular and
restricts the first cap to the ranges in \cref{eq:first-ranges}.
\Cref{subsec:mean-two-misses} bounds the second bidder's contribution from below and
applies \Cref{lem:uniform} after two misses. This shows that both caps bind and that
$\Gamma<2.164$. \Cref{subsec:shape-proof} proves the triangularity used in the
first step.

\subsubsection{Triangularity of the first two bidders}
\label{subsec:common-shape}

By \Cref{ex:six}, we may start with target $y_0=1.1636$ for the ordinary bidders.
For a triangular bidder $i$, write $\xi_i=1/v_i$, $u_i=q_iv_i$ and $a_i=u_i/(1-q_i)$
in original units. A miss leaves the target $y_i=(y_{i-1}-u_i)/(1-q_i)$.
Measuring prices in units of $y_{i-1}$ gives
\[
 B=\frac{v_i}{y_{i-1}},\qquad \xi=y_{i-1}\xi_i,\qquad
 u=\frac{u_i}{y_{i-1}},\qquad y=\frac{y_i}{y_{i-1}}.
\]
For bidders $0,\ldots,j$ write $I_{\le j}(p)$ for competition revenue and
$F_{\le j}(p)$ for joint rejection as in \Cref{subsec:recovering}.
We have $a_0=1$ and $I_{\le0}=0$. Bidder $j$ adds competition when she
and exactly one predecessor qualify. For $j=1,2$ and $0<p\le v_j$,
\begin{subequations}
\begin{align}
  \compexcess_{\le\otheridx}(\price)
  =\compexcess_{\le\otheridx-1}(\price)
    +\odds_\otheridx\Bigl(\sum_{\bidderidx<\otheridx}\odds_\bidderidx\Bigr)
     \int_{\invcap_\otheridx}^{1/\price}
       \frac{\diff\intprice}{\prod_{\bidderidx=0}^{\otheridx}(1+\odds_\bidderidx\intprice)} .
  \label{eq:cf-formula}
\end{align}
For $\xi_1\le1/y_0$, $y_1\le y_0$ and $y_1+a_1=y_0(1+a_1\xi_1)$.
Partial fractions and Jensen's inequality give
\begin{align}
  \compexcess_{\le1}(y_1)
  &=(y_0-y_1)\int_0^1
    \frac{\diff t}{(1-t)(1+y_1)+t(1+\xi_1)y_0}
  \ge \frac{2(y_0-y_1)}{1+y_1+(1+\xi_1)y_0}.
  \label{eq:competition-lower}
\end{align}
\end{subequations}
In units of $y_1$ write $\widehat a_i=a_i/y_1$ for $i=0,1,2$,
so $A=\widehat a_0+\widehat a_1$ and $\lambda=1/(1+y_1)+u_1/y_0$.
By \Cref{subsec:shape-proof}, $\Delta>0$ and a triangular bidder attains
the highest remaining cap whenever
\begin{align}
  0\le\topcontrib_1\le\invcap_1\le0.34
  \qquad\text{or}\qquad
  0.38\le\invcap_1=\topcontrib_1\le0.65 .
  \label{eq:first-ranges}
\end{align}
With only the unit bidder fixed, set $\xi_1=u_1=a_1=0$ to see that
bidder $1$ is triangular. At her actual cap, $A=1/y_0$ and feasibility
gives $u_1\le\xi_1$, with equality at binding.
Positive no-sale probability and \cref{eq:clip-lower} give
$0.0818=(y_0-1)/2\le\xi_1<1/y_0$.

\paragraph{The possible first caps.}
Bidder $2$ is triangular as well if bidder $1$ satisfies \cref{eq:first-ranges}. We
therefore exclude $\xi_1\ge0.34$ for a slack first cap, and the two intervals
$[0.34,0.38]$ and $[0.65,1/y_0]$ for a binding one.

If the cap is slack, \cref{eq:slack-bound} gives $\xi_1<1/2$, so $a_1<1$.
Taking $\tau=A$ and $\bar q_*=1-\xi_1^2$ yields
$1-2\xi_1\ge(1-u_1\xi_1)(1-\xi_1^2+\xi_1-1/y_0)$.
Even at $u_1=\xi_1$ the right side exceeds the left at $0.34$ and
the gap increases up to $1/2$. Hence $\xi_1<0.34$.

If the cap binds, $u_1=\xi_1$. For $\xi_1\in[0.34,0.38]\cup[0.65,1/y_0]$, the
three hypotheses of \Cref{lem:uniform} hold after one miss, but
\cref{eq:competition-lower} gives $\delta>\upperthresh(A,\lambda)$, a contradiction.
After clearing positive denominators, these are four polynomial inequalities in
$\xi_1$, which are verified by computer (see the code repository).
Thus \cref{eq:first-ranges} holds and bidder~$2$ is triangular.

\subsubsection{Bounds after two misses}
\label{subsec:mean-two-misses}

Write $\paircontrib=u_1+(1-q_1)u_2$ for the total contribution of the first two bidders and
$s=u_1(\xi_2-\xi_1)$, where
$\xi_1<\xi_2<1/y_1$. The target after two misses is
$y_2=(y_0-\paircontrib)/P_2$ with $P_2=(1-q_1)(1-q_2)=1+s-\xi_2\paircontrib$.
At $v_2$ the probability of no sale is $P_2/[(1+\xi_2)(1+s)]$
and competition revenue is $I_{\le1}(v_2)$. Feasibility therefore gives
\begin{equation}\label{eq:second-cap-test}
 \paircontrib\le(1+s)\bigl[\xi_2-(1+\xi_2)I_{\le1}(v_2)\bigr].
\end{equation}
The two contributions cannot both be small. Varying $u_1$ at fixed $\paircontrib$ and
$P_2$ shows that
\begin{equation}\label{eq:second-contribution}
 u_1\le1/4\quad\Longrightarrow\quad
 \xi_2>0.60\quad\text{and}\quad
 u_2\ge\frac{\xi_2-u_1}{1+u_1(\xi_2-u_1)}.
\end{equation}
Suppose $u_1\le1/4$. The roots of $t(\xi_2-t)=s$ bracket $u_1$ since
$u_1(\xi_2-u_1)-s=u_1(\xi_1-u_1)\ge0$. The larger root $t_+$ strictly exceeds
$u_1$ even if $u_1=\xi_1$. In that case the roots are $u_1$ and $\xi_2-u_1$, so we need
$\xi_2>2u_1$. At $\xi_2=2u_1$, \cref{eq:competition-lower} gives
$A\normreject(B)>K(1)$ for $0.0818\le u_1\le1/4$, a polynomial inequality in $u_1$ that
is verified by computer (see the code repository). By monotonicity in
$B=1/(y_1\xi_2)$, \cref{eq:clip-lower} therefore forces $\xi_2>2u_1$.

We claim $(1+s)u_2\ge t_+$. Otherwise $\paircontrib-(1+s)u_2=u_1(1-q_2)>0$ lets us
raise $u_1$ to some $t\in(\max\{u_1,(1+s)u_2\},\min\{\paircontrib,t_+\})$ at fixed $\xi_2,s,\paircontrib$.
This preserves $P_2$, $y_2$ and the objective. The first cap becomes slack
since $\xi_1(t)=\xi_2-s/t>t$, and
\[
 u_2(t)=\frac{\paircontrib-t}{1+s-\xi_2t},\qquad
 u_1u_2-t\,u_2(t)=\frac{(t-u_1)(t-(1+s)u_2)}{1+s-\xi_2t}>0 .
\]
For $z=1/p\ge\xi_2$, the pair's probabilities of zero and two acceptances are
$(P_2,z^2u_1u_2)/[P_2+\paircontrib z+z(z-\xi_2)u_1u_2]$.
The former weakly increases and the latter strictly decreases. Competition
above $v_2$ falls strictly as $\xi_1$ increases, since \cref{eq:cf-formula} gives
\[
 I_{\le1}(v_2)=s\int_0^1\frac{\diff z}{[1+(1-z)\xi_1+z\xi_2](1+sz)}.
\]
This leaves uniform slack through $v_2$. By \cref{eq:derivative} we can now
raise the first cap slightly at fixed odds, strictly improving the objective.

Thus $(1+s)u_2\ge t_+\ge\xi_2-u_1$, giving the bound on $u_2$ since
$s\le u_1(\xi_2-u_1)$. If $\xi_2\le3/5$, then $s=t_+(\xi_2-t_+)$ gives
\[
 (1+s)\paircontrib-\xi_2\ge (1-t_+^2)(t_++u_1-\xi_2)\ge s(\xi_1-u_1),
\]
where the last step uses $(t_+-u_1)(t_++u_1-\xi_2)=u_1(\xi_1-u_1)$
and $(\xi_2-\xi_1)(t_+-u_1)\le\xi_2^2\le1-t_+^2$. By Jensen's inequality and
$\xi_1+\xi_2\le1$ from \cref{eq:first-ranges},
\[
 \frac{(1+\xi_2)(1+s)^2}{s}I_{\le1}(v_2)
 \ge \left(1+\frac{\xi_2-\xi_1}{3}\right)\left(1+\frac{3s}{2}\right)
 \ge 1+\frac{\xi_2-\xi_1}{3}+(1+\xi_2)s .
\]
Substituting in \cref{eq:second-cap-test} gives $2\xi_2\ge1+(\xi_2-\xi_1)/3+s+\xi_1-u_1$,
or equivalently
\[
 0\ge (5/3-u_1)(3/5-\xi_2)+u_1(4/15-u_1)+(2/3-u_1)(\xi_1-u_1)>0.
\]

\paragraph{Both caps bind.}
With $y_0=1.1636$ and prices in units of $y_1$, \cref{eq:clip-lower,eq:tri-delta} give
\begin{equation}\label{eq:second-local}
 A(\normreject(B)-1)\le 1-(1+\lambda)\Delta,\qquad
 \Delta\le\eta\left(\widehat a_2+1-(1+\lambda)\Delta-\frac{A\lambda\eta}{2}\right).
\end{equation}
For a slack second cap, use $\bar q=1-q_2$ in \cref{eq:slack-bound}.
Here $\bar q_*$ is the miss probability at equality in \cref{eq:second-cap-test}
with $(\xi_1,u_1,\xi_2)$ fixed. We may take $\tau=(A-1/(2\xi))_+$ since
$\widehat a_i p^2/(p+\widehat a_i)^2\le p/4$ for each fixed bidder.

With $A_2(t)=\sum_{i=0}^2 a_i/t$ and $\lambda_2(t)=\sum_{i=0}^2 a_i/(t+a_i)$,
\Cref{lem:uniform} in original units requires
\begin{equation}\label{eq:second-uniform}
 y_2+I_{\le2}(y_2)-1<y_2 F_{\le2}(y_2)\excessbound(A_2(y_2),\lambda_2(y_2)).
\end{equation}
Consider all $(\xi_1,u_1,\xi_2,u_2)$ that satisfy
\cref{eq:second-cap-test,eq:second-contribution,eq:second-local}. On the first range of
\cref{eq:first-ranges}, the hypotheses of \Cref{lem:uniform} hold but
\cref{eq:second-uniform} fails. On the second range, the first cap
binds. If the second cap were slack, \cref{eq:slack-bound} would hold in addition, and
the hypotheses again hold but \cref{eq:second-uniform} fails. Both statements are
verified by computer (see the code repository). Hence both caps bind, and $\xi_1$ lies
in the second range.

\paragraph{The upper bound on $\Gamma$.}
With both caps binding, $\xi_1$ and $\xi_2$ determine the odds. Consider the pairs
$(\xi_1,\xi_2)$ that satisfy all conditions above, including \cref{eq:second-uniform},
at the target $y_0=1.1636$. For each of them, keep the caps and odds and recompute
$y_1$ and $y_2$ at the higher target $y_0=1.164$. Then
\begin{align*}
 q_1>\frac15,\qquad q_2>\frac13,\qquad \lambda_2(y_2)>\frac32,\qquad
 \frac1{\lambda_2(y_2)}-\frac1{A_2(y_2)}<\frac12,
\end{align*}
and either $y_1>v_2$ or \cref{eq:second-uniform} fails at $y_0=1.164$. These
statements, for all such pairs, are verified by computer (see the code repository).

Suppose that the ordinary expected maximum virtual value were at least $1.164$. Then
$1.164$ would be an admissible target, and we would need $y_1\le v_2$, because after
the first miss no remaining virtual value exceeds $v_2$. Moreover, $\lambda_2(y_2)>3/2$
implies
$A_2(y_2)-\lambda_2(y_2)\ge\lambda_2(y_2)$ by concavity as in \Cref{subsec:subsequent},
so \Cref{lem:uniform} would apply after two misses and give \cref{eq:second-uniform}.
Both requirements cannot hold together. Hence $\tightratio<2.164$.

It remains to state the bounds in the monetary unit of \Cref{lem:first-two}, the true
mean after two misses. This mean is some $t\le y_2$, where $y_2=(y_0-\paircontrib)/P_2$ is
computed at $y_0=1.164$. The bounds extend to all
$0<t\le y_2$, since $\lambda_2(t)$ decreases and $1/\lambda_2(t)-1/A_2(t)$ is
nondecreasing. The latter holds because
Cauchy--Schwarz gives $-\lambda_2'(t)/\lambda_2(t)^2\ge1/(\sum_{i=0}^2 a_i)
=(1/A_2(t))'$. This proves \Cref{lem:first-two}, given the triangularity shown next.

\subsubsection{Proof of triangularity}
\label{subsec:shape-proof}

We prove that $\Delta>0$ and that a triangular bidder attains the highest remaining cap
whenever \cref{eq:first-ranges} holds. In units of $\nextmean_1$,
$\excessfunc_{\fixedsub}(\price)
=[\nextmean_1\price+\compexcess_{\le1}(\nextmean_1\price)-1]/
[\nextmean_1\rejectfunc_{\le1}(\nextmean_1)]$.
For $y_1>1$ we have $\Delta=C_{\fixedsub}(1)>0$ immediately. Otherwise,
\cref{eq:first-ranges} gives $y_1\ge(y_0-\xi_1)/(1-\xi_1^2)>7/8$ since
$\xi_1-7\xi_1^2/8\le2/7<y_0-7/8$. As $1+y_1+(1+\xi_1)y_0<4$,
\cref{eq:competition-lower} gives $y_1+I_{\le1}(y_1)\ge(y_0+y_1)/2>1$,
so again $\Delta>0$.

Suppose the cap is unattained or the top bidder is nontriangular.
Apply \Cref{lem:triangularity} with $c=\gamma$, $\theta=\eta$ and
$b=\min\{0.65,\beta_\alpha\}$, taking $b=0$ for an unattained cap.
At $b=0.65$ set $m_b=1$ and use only clipping.
Here $b\le0.65<6/7<\widehat a_0\le A$, and $\ell\le1/A$ since
$\widetilde F(B)\ge(1+A)/(1+A\xi)$ and $K(1)\le1+A$.

For $p_0$ in \cref{eq:outside-price}, we retain the positive term $h(p_1)\log(p_0/t)$
in \cref{eq:other-bound} by taking
\begin{align*}
 t=p_0-\frac{2(1-b)}{7+2b},\qquad
 p_1=p_0+(p_0-t)^2(1/p_0-\xi).
\end{align*}
Then $b<t<p_0\le p_1\le B$ since $\gamma\ge A/(1+A)>2/7$.

For $b<1/2$ use the slope weight with $\kappa=\min\{b,1/2-b,0.4\eta\}$,
which gives $1/\max\{p,t\}$ at $b=0$.
Here $e_b\le b^2/[A+2bA/(1+A)]\le7b^2/[6(1+b)]$.
Thus $b+e_b<1$ and $p_0\ge1-e_b$. By concavity in $b$,
\[
 t\ge 1-\frac{7b^2}{6(1+b)}-\frac{2(1-b)}{7+2b}>\frac23 .
\]
Hence $t\widehat a_0(1-t^2/(t+\widehat a_0)^2)>0.4$.
For $0<b<1/2$, \cref{eq:split-bound} gives
$v_\alpha\le b/(1-e_b/b)$, and $b/(1-e_b/b)\le1/\omega(t)\le t$ is verified by computer
(see the code repository).

For $b\ge1/2$ use the chord weight with
$\kappa=\min\{m_b,\widehat a_0^2\max\{\xi,1/(2t)\}\}$.
Indeed, \cref{eq:tail} gives $\alpha v_\alpha^2\le\widehat a_0^2$, and
the maximum of $(v-t)/[v^2(1-t\xi)]$ on $[t,B]$ occurs at $\min\{2t,B\}$
and is at most $\max\{\xi,1/(2t)\}$.

For each weight, the right side of \cref{eq:other-bound} is positive throughout
\cref{eq:first-ranges} for
$y_1\xi_1\le\xi<1$, $0\le b\le0.65$ and $\gamma\le1$, which is verified by computer (see
the code repository). This contradiction proves triangularity.

\subsection{The induction step}
\label{app:induction}

As in \Cref{subsec:subsequent}, at step $i\ge3$ we have $\mu=1$ and
$i$ fixed bidders. The hypotheses of \Cref{lem:force} give \cref{eq:lower-threshold},
so we use $\delta_*=\lowerthresh$ in \Cref{subsec:cap-update}. Since
$r=1/\lambda-1/A\le1/2$, integrating \cref{eq:count-bound} also gives
$U(t)\le(1-\lambda t/2)^{-2}$ for $\lambda t<2$. \Cref{app:trial} proves
\cref{eq:trial-body}, and \Cref{app:binding} completes Step~2 in the proof of
\Cref{lem:force}. Both use the bounds in \Cref{subsec:cap-allowance}.

\subsubsection{Bounds on the cap allowance}
\label{subsec:cap-allowance}

For $0<x\le1$ we have $\lambda \eta =\rho wx\le1/3$.
Call a cap \emph{affordable} if $\sigma_{\mathrm f}$ is positive there, so that some
positive cap-hit probability is feasible.
The following bounds on $u_*$ hold for either sign of $\delta$
at any affordable cap.
\begin{align}
 \allowlower(\delta)
 &\deq (1-\rho w\delta)(1-\lambda \eta /2)^2
    -(1-\rho )wx\left(1-\frac{\lambda \eta }{2}+\frac{\eta }{2\xi}\right)
    \le u_* ,\notag\\
 \allowupper(\delta)
 &\deq \frac{1-\rho w\delta-(1-\rho )wx[1+(\lambda+1-\rho )\eta /2]}
                  {1+\lambda \eta +(\lambda \eta )^2/2}\ge u_* .
 \label{eq:allowance-bounds}
\end{align}
Indeed, the sum inside \cref{eq:cap-test} satisfies
\[
 (\totalodds-\expcount)[1+(1-\ratioeA)\intprice]\le\sum_k\frac{\odds_k \fixedsurv_k}{1-\fixedsurv_k \intprice}
 \le(\totalodds-\expcount)(1+\intprice/\invcap),\qquad 0\le \intprice\le \invcapgap.
\]
The lower estimate uses $\sum_k \odds_k \fixedsurv_k^2\ge \totalodds(1-\ratioeA)^2$ and the upper
uses $1-\fixedsurv_k \intprice\ge\invcap$. For $\allowupper$, keep the constant and linear
terms in the integrand and the quadratic lower bound on $\invreject(\invcapgap)$.
For $\allowlower$, integrate $\invreject(\intprice)\le(1-\expcount \intprice/2)^{-2}$ and use
$\int_0^\invcapgap tU(\intprice)\diff \intprice\le \invcapgap^2/[2(1-\lambda \eta /2)^2]$.
In fact $\invreject(\invcapgap)\topcontrib_*\ge\allowlower(\scaledexcess)/(1-\lambda \eta /2)^2$, so a positive
lower bound itself shows that the cap is affordable. For the first trial we can
extend the fixed-odds formulas past the last fixed cap. Since
$\slackfunc$ decreases and vanishes at that cap, positive slack places
the trial strictly below it.

\subsubsection{A trial offer after each miss}
\label{app:trial}

Suppose $\scaledexcess\le\lowerthresh$. Choose $x=(1+\sqrt{2\rho })/7$ and
$u=\allowlower(\lowerthresh)$. Since $\eta =\rho w^2x$, $w\le\xi$ and $\rho \lowerthresh<x$,
\cref{eq:allowance-bounds} gives
\[
 wx(1-\lambda \eta /2)\le1-u\le w(x+\rho \lowerthresh)<2wx.
\]
Thus $1/2<u<1$ and $1/4<z=wxu/(1-u)<2$ by \cref{eq:tri-params}.
The trial is affordable because $\allowlower$ decreases in $\scaledexcess$.

To bound $\lossint$ from above, we use the tangent to $\normreject$ at
one. Indeed, for $0<\price\le1$, logarithmic differentiation gives
\[
 \frac{\price^2\normreject''(\price)}{\normreject(\price)}
 =\expcount(\price)^2-2\expcount(\price)
   +\sum_k\left(\frac{\odds_k}{\price+\odds_k}\right)^2
 \ge \expcount(\price)
 \left[\left(1+\frac1{i}\right)\expcount(\price)-2\right]
 \ge0 ,
\]
since $\expcount(\price)\ge\expcount\ge i/2$ and
$i\ge3$. The tangent at one therefore gives
$\normreject(1- v)\ge1-\expcount v$.
In \cref{eq:update}, use $1/[1+a(1-\eta t)]\le\bar q$ and integrate
$U(\eta t)\le(1-\lambda\eta t/2)^{-2}$ to obtain
\[
 2L\le\lambda\eta\left[a+A\bar q
 \left(a+\frac{1}{1-\lambda\eta/2}\right)\right]
 = \ratioeA \scaleddrop \nextmean+\scaledgap\left[1+(1-\topcontrib)\frac{z/A+\lambda \eta /2}{1-\lambda \eta /2}\right]\deq2\overline{\lossint} .
\]
Since $1-\rho zy>0$, \cref{eq:trial-body} follows if
\begin{align*}
 \frac{\lowerthresh}{y}
 < \scaleddrop(1-\overline{\lossint})+\frac{(1-\topcontrib)(1-\ratioeA \scaleddrop \nextmean)}{3\oddsgrowth}.
\end{align*}
Substitute $x,u$ and cancel $w$ in $z=wxu/(1-u)$. After clearing
positive denominators, this is a polynomial inequality in $(\sqrt{2\rho},w)$. It holds
for $0\le\sqrt{2\rho}\le1$ and $0\le w\le2/3$, which is verified by computer (see the
code repository).

Thus at $\scaledexcess^+=1/3$ the right side of \cref{eq:update}
exceeds $\lowerthresh/y$. Subtracting the actual update yields
\[
 \frac13-\scaledexcess^+>
 \frac{\oddsgrowth}{y(1-\topcontrib)\normreject(\nextmean)}(\lowerthresh-\scaledexcess)
 \ge2(\lowerthresh-\scaledexcess).
\]
For the next trial, $x^+=(1+\sqrt{2\lambda^+/A^+})/7\le2/7$.
Since $\lambda^+>2$, $A^+\ge A/y$ and $z>1/4$, we have
$\eta^+=x^+/(A^+\lambda^+)\le y/(7A)<zy/A=1-y$.
Hence the next cap $y/(1-\eta^+)$ lies below one.

\subsubsection{Binding and the miss probability}
\label{app:binding}

Step~1 in the proof of \Cref{lem:force} and \Cref{lem:uniform} give
$\lowerthresh<\delta<\upperthresh$,
so the top bidder is triangular by \Cref{lem:second-slope}. Suppose that the cap
is slack or $\missprob\ge\min\{w,1/2\}$. We show that \cref{eq:propagate-test}
then holds with $(1+\rho z/2)^2$ in place of $1+\rho z$. Since
$\normreject(y)\le(1+\rho z/2)^{-2}$, this forces $\delta<\lowerthresh$ as in
\Cref{subsec:cap-update}, a contradiction.

In both cases, \cref{eq:clip-lower,eq:allowance-bounds,eq:tri-delta} give
\begin{align}
 x\cdot\left(1+\frac{\lambda\eta}{2}\right)\le x_*,\qquad
 u\le\allowupper(\lowerthresh),\qquad
 \lowerthresh\le zy+wx\cdot\left(x_*-\frac{x}{2}\right).
 \label{eq:ind-tests}
\end{align}

\paragraph{A slack cap.}
Since $\missprob_*=1-\xi u_*$, \cref{eq:allowance-bounds} gives
\begin{align}
 1-\xi\cdot\allowupper(\lowerthresh)\le\missprob_*\le
 1-\xi\cdot\allowlower(\upperthresh).
 \label{eq:miss-range}
\end{align}
Take $\tau=A-\lambda B/2$ in \cref{eq:slack-bound}. Then $0\le\tau\le A$, since
$A\ge2\lambda$ and $\eta=\rho w^2x\le2/9$ gives $B\le9/7$. For $p\le B$, each of
the $i\le2\lambda$ fixed bidders contributes at most $p/4$ to
$-p^2\lambda'(p)=\sum_k a_kp^2/(p+a_k)^2$, so
$A+p^2\lambda'(p)\ge A-ip/4\ge\tau$ as required. By \cref{eq:count-bound} at
$t=\eta$, $\lambda(B)\le\overline\lambda_B\deq\lambda\xi/[1-(1-\rho)\eta]$. Hence
\begin{align}
 \missprob>\missprob_*>\frac{1}{1+\overline\lambda_B},\qquad
 (1+\overline\lambda_B)\cdot\missprob_*-1\ge
 \left(A\xi-\frac\lambda2\right)\cdot\missprob\cdot(\missprob_*-wx).
 \label{eq:slack-test}
\end{align}
The last inequality is affine in $\missprob_*$. If it holds at some
$\missprob_*$ allowed by the other conditions, it therefore holds at an end of
the interval that they define.

\paragraph{Conclusion.}
By \cref{eq:tri-params}, $u,y$ and $\missprob$ are explicit in $(\rho,w,x,z)$,
and hence so are all conditions above. For $(\rho,w)$ as in
\cref{eq:lower-threshold}, $0<x\le1$ and $0\le z\le1$, \cref{eq:propagate-test} holds
with $(1+\rho z/2)^2$ in place of $1+\rho z$
whenever \cref{eq:ind-tests} holds together with either
$\missprob\ge\min\{w,1/2\}$ or, for some $\missprob_*$,
\cref{eq:miss-range,eq:slack-test}. This is verified by computer (see the code
repository). Hence the cap binds and
$\missprob<\min\{w,1/2\}$.

\end{document}